\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[american]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=14cm,vmargin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage[prevent-all]{widows-and-orphans}
\usepackage{needspace,etoolbox}
\pretocmd{\section}{\needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{7\baselineskip}}{}{}
\usepackage{booktabs,array,graphicx}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\definecolor{clascol}{HTML}{E69F00}\definecolor{quancol}{HTML}{0072B2}
\graphicspath{{figures/}}
\usepackage[section]{placeins}
\usepackage{etoolbox}\AtBeginEnvironment{table}{\setlength{\abovecaptionskip}{0pt}\setlength{\belowcaptionskip}{7pt}}
\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={When a positive uncertainty bound distinguishes classical from quantum dynamics},pdfauthor={Benoit Vignali},pdfsubject={MSC 2020: 81P05; 81P16, 81S07, 81S30, 70H05},pdfkeywords={foundations of quantum mechanics, phase space, uncertainty relations, hybrid classical-quantum systems, Moyal bracket, Wigner functions, characteristic functions, Planck's constant, field quantization, Bell inequalities},pdflang={en-US}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\renewcommand{\labelenumi}{\textup{(\theenumi)}}

\newcommand{\R}{\mathbb{R}}\newcommand{\Z}{\mathbb{Z}}\newcommand{\C}{\mathbb{C}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}\newcommand{\ii}{\mathrm{i}}\newcommand{\ee}{\mathrm{e}}
\newcommand{\cP}{\mathcal P}\newcommand{\cPt}{\mathcal P_2}\newcommand{\cQ}{\mathcal Q}\newcommand{\cC}{\mathcal C}
\newcommand{\cG}{\mathcal G}\newcommand{\cW}{\mathcal W}\newcommand{\cV}{\mathcal V}
\newcommand{\h}{\hbar}\newcommand{\hx}{\hbar\!\cdot\! x}
\newcommand{\that}{\hat\theta}\newcommand{\sd}{\mathrm{sd}}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\supp}{supp}\DeclareMathOperator{\SL}{SL}\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\re}{Re}\DeclareMathOperator{\im}{Im}\DeclareMathOperator{\sgn}{sgn}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\newcommand{\hyp}[1]{\textup{(#1)}}
\newcommand{\Prob}{\hyp{Prob}}\newcommand{\Local}{\hyp{Local}}\newcommand{\Int}{\hyp{Int}}\newcommand{\Mix}{\hyp{Mix}}
\newcommand{\Norm}{\hyp{Norm}}\newcommand{\Reg}{\hyp{Reg}}\newcommand{\Mom}{\hyp{Moments}}\newcommand{\Same}{\hyp{Same}}
\newcommand{\Four}{\hyp{Fourier}}\newcommand{\Field}{\hyp{Field}}
\newcommand{\ix}[1]{\phantomsection\label{ix:#1}}

\title{When a positive uncertainty bound distinguishes classical from quantum dynamics}
\author{Benoit Vignali\\ Independent researcher, France\\ ORCID: \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}\\
  \href{mailto:b.vignali.research@gmail.com}{\texttt{b.vignali.research@gmail.com}}}
\date{December 31, 2026 (version 1.0)\\ \href{https://doi.org/10.5281/zenodo.25840174}{https://doi.org/10.5281/zenodo.25840174}}
\begin{document}
\maketitle
\begin{abstract}
Quantum mechanics is often recognized by its uncertainty relation: the widths of position and momentum cannot both be small. But does such a bound distinguish a quantum system from a classical one? We assume no Hilbert space, no Hamiltonian, and no uncertainty relation. We require that position, momentum, and their linear combinations, measured one at a time, always have genuine probabilities. Systems admit all translations and area-preserving linear maps. Their interactions respect probabilistic mixtures, are reversible and noiseless, and depend regularly on a single linear combination of positions and momenta. We prove that, singular preparations aside, only two laws of evolution remain: the classical one and the quantum one, with a constant $\hbar$ for each quantum degree of freedom. Through these interactions, a classical system can drive a quantum one, but never the reverse. An uncertainty bound tells the two laws apart when the influence of a system can return to it through others; harmonic couplings alone do not count. The spread of a classical system can then be moved into the others, and its bound is zero; the bound of a quantum system is a known multiple of $\hbar$. Without such a return, a system that is acted on keeps a positive bound under both laws, singular preparations again aside. Having an uncertainty bound is therefore not in itself quantum; keeping it when influence returns is. With all linear sources and quadratic evolutions available, one such interaction gives a whole field a single constant. With noise, a classical system can keep its bound despite a return.
\end{abstract}

{\small\noindent\emph{2020 Mathematics Subject Classification.} Primary 81P05; Secondary 81P16, 81S07, 81S30, 70H05.\par\smallskip
\par}
\clearpage
\section{Introduction}\label{sec:intro}
Must a field be quantized because it interacts with quantum matter? DeWitt argued that it must, since uncertainty extends from one system to every system coupled to it~\cite{DeWittGeometry}. Such an argument takes an uncertainty bound as the mark of the quantum law. Yet classical mechanics, with an uncertainty relation and a rule of maximal entropy imposed at the start, already reproduces Gaussian quantum mechanics~\cite{BartlettRudolphSpekkens}. Before a bound can count as evidence, one must know when it distinguishes the two laws.

To find out, we should not start from either law. We therefore ask two questions. If every measurement must have genuine probabilities, which laws of evolution remain possible? And when does an uncertainty bound tell them apart?

\paragraph{What we assume.}
A system is described by positions and momenta. We do not assume that they can be measured together. One linear combination of them is measured at a time, and it must have an ordinary probability distribution. This must remain true after any sequence of allowed operations.

These operations are of two kinds. First, each position with its momentum, which we call a \emph{degree of freedom}, can be translated, and transformed by the linear maps that preserve areas. Free motion is such a map, and so is the motion of a harmonic oscillator. They act in the same way in classical and in quantum mechanics, so they favor neither. Second, degrees of freedom can interact. An interaction depends on the system through a single linear combination, such as the sum of two positions. It can be undone, it adds no noise, and it respects probabilistic mixtures. We also ask that it be \emph{regular}, that is, built from plane waves of finite total strength. The force of an ideal spring grows without limit, so a purely harmonic coupling between two particles is not regular.

We assume no Hilbert space, no Hamiltonian, no equation of motion, and no uncertainty bound. Section~\ref{sec:main} gives the assumptions and the results in precise form.

\paragraph{Only two laws remain.}
One might expect many laws between the classical and the quantum one, or beyond them. Under our assumptions there are none. Every interaction acts either as a classical force, or as a potential does in quantum mechanics, with a constant $\h_j$ that belongs to each quantum degree of freedom (Theorem~\ref{main:laws}).

A brief interaction through a single sine wave shows the difference. Translate the system at random beforehand, so that it meets the wave at any phase. The momentum then changes continuously under the classical law, and by multiples of $\h$, times the wave number, under the quantum law. One could try a law in between, for instance by averaging the two functions that describe the responses under quantum laws with different constants. Some change of the momentum then receives a negative weight (Figure~\ref{fig:profiles}), and a negative probability appears when the initial momentum is sharp enough. Choosing one of the two laws at random is another matter: it keeps genuine probabilities, but it adds noise.

Both laws can hold in the same system, for different degrees of freedom. Influence then passes one way only: through these interactions, a classical degree of freedom can drive a quantum one, but never the reverse. Between two quantum ones that share an interaction, influence always passes both ways.

\paragraph{When a bound tells them apart.}
We measure a width by the infimum of the lengths of the intervals that contain more than a fixed fraction of the probability. For one degree of freedom, consider the product of the widths of position and momentum, and ask how small finite sequences of operations can make it, from a given preparation. There is a positive uncertainty bound if they cannot bring it arbitrarily close to zero.

Consider two particles on a line that interact only through the sum of their positions, and observe the first. If the interaction changes only the momentum of the first, then the second influences the first, and nothing comes back. We allow this, since we do not require action and reaction to balance; it describes a source whose recoil is neglected. If the interaction changes both momenta, by more than constant forces, the influence of the first can return to it. This is always so when both forces derive from one regular potential. Figure~\ref{fig:return} shows every combination of the two laws, and that this difference decides everything.

\begin{figure}[htb]
\centering
\definecolor{no}{RGB}{176,32,32}%
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,lab/.style={align=center,font=\footnotesize},
 inf/.style={-{Latex[length=2.4mm]},line width=1.3pt,black!80},bad/.style={-{Latex[length=2mm]},line width=1pt,black!45}]
\useasboundingbox (0,-1.35) rectangle (13.8,10.35);
\newcommand{\bc}[3]{\shade[inner color=clascol!35!white,outer color=clascol,draw=clascol!70!black](#1,#2) circle(#3);\node[text=black,font=\sffamily\bfseries\footnotesize] at (#1,#2){C};}
\newcommand{\bq}[3]{\shade[inner color=quancol!55!white,outer color=quancol,draw=quancol!70!black](#1,#2) circle(#3);\node[text=white,font=\sffamily\bfseries\footnotesize] at (#1,#2){Q};}
\newcommand{\st}[2]{\draw[densely dashed,line width=.8pt,black!70](#1,#2) circle(.8);}
\newcommand{\names}[4]{\node[lab] at (#1,#2-.88){#3};\node[lab] at (#1+1.75,#2-.88){#4};}
\newcommand{\one}[2]{\draw[inf](#1+.46,#2)--(#1+1.29,#2);}
\newcommand{\two}[2]{\draw[inf](#1+.3,#2+.36) to[bend left=38](#1+1.45,#2+.36);\draw[inf](#1+1.45,#2-.36) to[bend left=38](#1+.3,#2-.36);}
\newcommand{\cross}[2]{\draw[no,line width=1.6pt](#1-.17,#2-.17)--(#1+.17,#2+.17)(#1-.17,#2+.17)--(#1+.17,#2-.17);}
\newcommand{\imp}[2]{\node[anchor=west,text=no] at (#1+2.35,#2){\textbf{impossible}};}
\newcommand{\onebad}[2]{\draw[bad](#1+.32,#2)--(#1+1.43,#2);\cross{#1+.82}{#2}}
\newcommand{\twobad}[2]{\draw[bad](#1+.2,#2+.24) to[bend left=20](#1+1.55,#2+.24);\draw[bad](#1+1.55,#2-.24) to[bend left=20](#1+.2,#2-.24);\cross{#1+.875}{#2}}
\fill[clascol!60,rounded corners=3pt](2.5,9.6) rectangle (8.0,10.3);\node at (5.25,9.95){\textbf{Observed particle: classical}};
\fill[quancol!55,rounded corners=3pt](8.3,9.6) rectangle (13.8,10.3);\node at (11.05,9.95){\textbf{Observed particle: quantum}};
\foreach \x in {2.5,8.3}{\foreach \y in {7.1,2.3}{\draw[black!30,rounded corners=3pt](\x,\y) rectangle (\x+5.5,\y+2.3);}
 \foreach \y in {5.5,.7}{\fill[black!5,rounded corners=3pt](\x,\y) rectangle (\x+5.5,\y+.9);}}
\node[align=left,anchor=west] at (0,8.25){\textbf{One way}\\{\footnotesize only the other}\\{\footnotesize acts on the}\\{\footnotesize observed one}\\{\footnotesize (on the right)}};
\bc{3.3}{8.45}{.38}\bc{5.05}{8.45}{.38}\one{3.3}{8.45}
\fill[clascol!60](7.0,8.45) circle(.8);\st{7.0}{8.45}\node at (7.0,7.38){$s^2$};
\bc{9.1}{8.45}{.38}\bq{10.85}{8.45}{.38}\one{9.1}{8.45}
\fill[quancol!60](12.8,8.45) circle(.8);\st{12.8}{8.45}\node at (12.8,7.38){$s^2$};
\node at (8.15,6.75){\textbf{Same} smallest spread: it does not show the law.};
\bq{3.3}{5.95}{.25}\bc{5.05}{5.95}{.25}\onebad{3.3}{5.95}\imp{3.3}{5.95}
\bq{9.1}{5.95}{.25}\bq{10.85}{5.95}{.25}\onebad{9.1}{5.95}\imp{9.1}{5.95}
\node[align=left,anchor=west] at (0,3.45){\textbf{Both ways}\\{\footnotesize each acts on}\\{\footnotesize the other}};
\bc{3.3}{3.65}{.38}\bc{5.05}{3.65}{.38}\two{3.3}{3.65}
\fill[clascol!85!black](7.0,3.65) circle(.08);\st{7.0}{3.65}\node at (7.0,2.58){close to $0$};
\bq{9.1}{3.65}{.38}\bq{10.85}{3.65}{.38}\two{9.1}{3.65}
\fill[quancol!60](12.8,3.65) circle(.4);\st{12.8}{3.65}\node at (12.8,2.58){$\h/2$};
\node at (8.15,1.95){\textbf{Different} smallest spreads: they show the law.};
\bq{3.3}{1.15}{.25}\bc{5.05}{1.15}{.25}\twobad{3.3}{1.15}\imp{3.3}{1.15}
\bc{9.1}{1.15}{.25}\bq{10.85}{1.15}{.25}\twobad{9.1}{1.15}\imp{9.1}{1.15}
\draw[black!30](0,.35)--(13.8,.35);
\bc{1.7}{-.15}{.2}\node[lab,anchor=west] at (2.1,-.15){classical particle};
\bq{6.1}{-.15}{.2}\node[lab,anchor=west] at (6.4,-.15){quantum particle};
\draw[densely dashed,line width=.8pt,black!70](1.7,-.8) circle(.27);\node[lab,anchor=west] at (2.1,-.8){spread at the start};
\fill[black!30](6.1,-.8) circle(.2);\node[lab,anchor=west] at (6.4,-.8){smallest spread that operations can approach};
\end{tikzpicture}
\caption{\textbf{For a particle that is acted on, an uncertainty bound tells the two laws apart only if its influence can return.} In each pair the observed particle is on the right; arrows show which particle influences which. The area of each disc is proportional to $\Delta q\,\Delta p$ for the observed particle. Dashed circles: the initial preparation, a product of two round Gaussians of variance $s^2$. Colored discs: the infimum over finite sequences of operations, to scale for $s^2=2\h$, except the dot, which stands for the value $0$. The figure uses standard deviations, for these Gaussians; the general criterion uses lengths of intervals (Theorem~\ref{main:bound}). The value $\h/2$ assumes that the interaction keeps second moments finite (Theorem~\ref{thm:sd}). Crossed pairs are excluded by Lemma~\ref{lem:back} and Corollary~\ref{cor:cycle}.}\label{fig:return}
\end{figure}

Suppose first that influence returns. If the particles are classical, one can record the position and the momentum of the first approximately in the second, and use the record to bring the first back near a fixed point. Its initial spread is not destroyed; it is moved into the second particle. The product of its two widths can thus be made as small as we wish. If the particles are quantum, spread can still be moved from one to the other, but not below a limit: the first particle is described by a quantum state, whose two widths cannot both be small. The product of the widths then has a positive lower bound, a known multiple of $\h_j$, the same for every preparation.

Suppose now that nothing comes back. The difference disappears. A classical cloud of points in the plane $(q,p)$ can then be stretched or bent, but, for given initial values of the variables that act on it, it keeps its area, so it inherits a bound from its preparation. A particle that is acted on thus keeps a positive bound under both laws, unless the initial preparation is singular, such as a particle placed exactly at one point (Theorem~\ref{main:bound}). Having an uncertainty bound is therefore not in itself a sign of quantum behavior. Keeping it when influence returns is.

The return must pass through regular interactions. Two classical particles joined only by a spring influence each other in the ordinary sense, yet a round Gaussian cloud keeps a positive bound: the linear maps that a spring produces can move spread around, but they cannot make such a cloud tighter (Section~\ref{sec:discussion}). Add a regular force on one of them, however weak, and the classical bound falls to zero (Appendix~\ref{app:bound}).

Two other tests, the absence of a joint distribution of position and momentum, and Bell correlations, also reveal the quantum law, in other situations (Section~\ref{sec:tests}).

\paragraph{What follows from the interactions.}
We did not assume that a preparation is described by a quantum state, or by a joint distribution of positions and momenta. The interactions impose a quantum state on quantum degrees of freedom that they connect, and a joint distribution on classical ones that are acted on. The reason is that a negative weight, given to a quantum state or to a region of the space of positions and momenta, could be moved to a place where a single measurement would reveal it. They also force the further evolutions of such systems to follow the same law (Theorem~\ref{main:states}).

Nothing so far makes the constants $\h_j$ equal. Conservation of momentum does: the recoils of two particles are proportional to their constants, and they compensate each other only if the constants are equal. A field does too, if its variables are all mixed by linear evolutions, which carry one interaction, and its constant, to every part of the field (Theorem~\ref{main:constant}). This brings us back to the opening question. Suppose that all quadratic evolutions of matter and of field are available, that one more links the two, and that at least one regular interaction is present (Theorem~\ref{thm:particle} gives the exact assumptions). If a single pair of matter variables keeps a positive bound under all sequences of operations, then the whole field is quantum, with the same constant.

\paragraph{The idea of the proof.}
How strongly a system responds to a brief interaction by a plane wave is measured by a function that can be positive or negative. The difficulty is that a single such interaction, seen through its probabilities, hides the sign of this function. Weak ones with nearby wave vectors interfere, and relative signs appear. Requiring nonnegative probabilities then leaves only a linear response, which is the classical law, or a single sine, which is the quantum one. Section~\ref{sec:intro-proofs} outlines the other proofs.

\paragraph{What was known, and what is added.}
Classifications of invariant Lie brackets, under various algebraic or analytic assumptions, lead to the Poisson bracket of classical mechanics and to a family that contains the Moyal bracket of quantum mechanics, for one system~\cite{Arveson} and for two~\cite{CaroSalcedo}. Huber and Kleinmann~\cite{HuberKleinmann} replace the Jacobi identity by positivity, for generalized Moyal brackets, with a quantum state and $\h$ given. We require positivity too, but give no bracket and no quantum state.

Albers, Kiefer and Reginatto~\cite{AlbersKieferReginatto} object to DeWitt's argument that it transfers an uncertainty relation, not a quantum structure. Theorem~\ref{main:bound} says when a bound does determine the law. For widths measured by intervals, as here, the value of the quantum bound follows from Landau and Pollak~\cite{LandauPollak}; what is shown is that finite sequences of operations approach it from every initial preparation.

That a quantum system cannot act on a classical one without noise is known in other frameworks, each with its own assumptions: evolutions that preserve an algebra of observables~\cite{SalcedoMixing}, reversible evolutions of hybrid systems that are completely positive~\cite{DammeierWerner}, and reversible interactions in finite-dimensional general probabilistic theories~\cite{GalleyGiacominiSelby}. Here it is derived from the positivity of probabilities for single linear combinations, with the assumptions of Section~\ref{sec:setting} on the operations.

This paper adds two things to these works. The first is a criterion. Under our assumptions, and apart from singular preparations, a positive uncertainty bound distinguishes the two laws, for a degree of freedom that is acted on, exactly when its influence can return to it. We have not found this criterion in the literature. The second is a way to reach the two laws without assuming either of them: no bracket, no state, no equation of motion and no value of $\h$ is given, and any number of degrees of freedom can interact. Section~\ref{sec:related} compares each result with its closest sources.

\paragraph{What the results do not say.}
They do not tell which law a given system obeys. They concern noiseless interactions: with noise, a classical system can keep its bound although influence returns (Proposition~\ref{prop:noise}), and a quantum charge can coexist with a classical field. Section~\ref{sec:discussion} says what is known when assumptions are dropped, and what remains open.

\paragraph{How to read this paper.}
Appendix~\ref{app:index} lists the terms and the notation, with the page where each is defined.

\emph{For the answer and its meaning.} Read this introduction, Theorems~\ref{main:laws} and~\ref{main:bound} with the example $q_1+q_2$, the beginning of Section~\ref{sec:bound} with Figure~\ref{fig:record}, and Section~\ref{sec:discussion}, which says what each assumption excludes and gives the answer. Skip the proofs.

\emph{For the foundations of quantum mechanics.} Read Section~\ref{sec:setting}, the proof of Theorem~\ref{thm:profiles}, which takes about a page once two lemmas of Appendix~\ref{app:phase} are granted, and Lemma~\ref{lem:back}. Then go to Section~\ref{sec:bound} and compare the tests in Section~\ref{sec:tests}. Fields can wait.

\emph{For couplings of classical and quantum systems.} Corollary~\ref{cor:cycle} and the case without a return in Theorem~\ref{thm:criterion} contain the noiseless picture. The noisy example of Appendix~\ref{app:complements} shows where it stops. Sections~\ref{sec:evolutions} and~\ref{sec:fields} can be skipped.

\emph{To check the mathematics.} Follow Section~\ref{sec:setting}, Lemma~\ref{lem:phase}, Theorem~\ref{thm:profiles}, and Appendices~\ref{app:phase} and~\ref{app:classification} in this order; everything else depends on them. One step of Appendix~\ref{app:classification}, on constant forces, uses Theorem~\ref{thm:preparations}(ii), which is proved independently of it. Sections~\ref{sec:preparations} and~\ref{sec:bound}, with Appendices~\ref{app:preparations} and~\ref{app:bound}, come next.

\emph{For fields.} The statements of Theorems~\ref{thm:classification} and~\ref{thm:criterion} are enough to start Section~\ref{sec:fields}; Appendix~\ref{app:fields} has the proofs.

\clearpage
\begingroup\setcounter{tocdepth}{1}\makeatletter\patchcmd{\l@section}{1.0em}{0.35em}{}{}\makeatother\tableofcontents\endgroup
\bigskip

\section{Assumptions and main results}\label{sec:main}
The introduction gave the results in words. We now state them precisely, each with its simplest case, what is surprising in it, and what it does not say. The later sections contain the complete statements, and the appendices most of the proofs.

\subsection{The assumptions, and what a return of influence means}\label{sec:intro-setting}
\ix{dof}A \emph{degree of freedom} is a position--momentum pair $X_j=(q_j,p_j)$, $j=1,\dots,N$; a particle in space has three. Write $X=(X_1,\dots,X_N)$. \ix{prep}A \emph{preparation} $\omega$ gives the distribution of each linear combination $k\cdot X$, one at a time. No joint distribution of positions and momenta is assumed to exist. The \emph{characteristic function} of $\omega$ is $\chi_\omega(k)=\langle\ee^{\ii k\cdot X}\rangle_\omega$, and $\omega$ is \emph{square-integrable} if $\int\abs{\chi_\omega}^2<\infty$; \ix{singular}the other preparations are the \emph{singular} ones of the abstract. A random Gaussian translation, however small, makes any preparation square-integrable. The set of preparations is stable under mixtures and under the operations below. We assume the following; Section~\ref{sec:setting} gives the precise form.
\begin{description}\setlength{\itemsep}{2pt}
\item[\Prob] For every preparation, $\chi_\omega$ is continuous and each $k\cdot X$ has a probability distribution.
\item[\Local] Each degree of freedom can be translated, and transformed by every linear map of determinant one, independently of the others.
\item[\Int] An \emph{interaction} is a continuous group of transformations $\Phi_t$, $t\in\R$. It involves the variables through a single combination $Q=\sum_{j\in S}\ell_j\cdot X_j$, with $\ell_j\neq0$ for $j\in S$, and commutes with the maps in \Local\ that leave $Q$ unchanged. Its conjugates by the maps in \Local\ are available.
\item[\Mix] Interactions respect probabilistic mixtures.
\item[\Norm] Interactions preserve $\int\abs{\chi_\omega}^2$ when it is finite.
\item[\Reg] Each interaction is \emph{regular}: a superposition of plane waves $\ee^{\ii\xi Q}$ of finite total strength that does not reduce to constant forces (Definition~\ref{def:regular}). A quadratic coupling such as $(q_1-q_2)^2$ is not regular.
\end{description}
\ix{ops}The \emph{operations} are the maps in \Local\ and the interactions. An interaction \emph{involves} the degrees of freedom $j\in S$. It \emph{acts on} $j$ if it changes $X_j$ by more than a constant force (Definition~\ref{def:acts}). It can involve a degree of freedom without acting on it: the force $p_1\mapsto p_1+tF(q_1+q_2)$ involves both and acts on the first alone. We say that $i$ \emph{influences} $j$, and write $i\to j$, if $i\neq j$ and some interaction involves $i$ and acts on $j$. \ix{return}\emph{Influence returns to} $j$ when $j$ lies on a directed cycle $j\to\dots\to j$. The return may use several interactions, each acting one way only.

\subsection{Two laws remain, and they can coexist only one way}\label{sec:intro-laws}
The first result says that each interaction acts either as a potential does in quantum mechanics, or as classical forces do, and that the choice belongs to the degrees of freedom, not to the interaction. A degree of freedom is \emph{quantum} if some interaction acts on it in the first way, and \emph{classical} if interactions involve it but none acts on it in the first way. We state it for an interaction that involves positions only, $Q=\sum_{j\in S}c_jq_j$. The maps in \Local\ bring every single interaction to this form.
\begin{maintheorem}[two laws; Theorem~\ref{thm:classification} and Corollary~\ref{cor:cycle}]\label{main:laws}
Assume \Prob, \Local, \Int, \Mix, \Norm\ and \Reg. Each degree of freedom that some interaction involves is either \emph{classical} or \emph{quantum}, and each quantum one has a constant $\h_j>0$, such that, after reversing the sign of some momenta and up to constant forces, every interaction acts on square-integrable preparations in one of two ways.
\begin{enumerate}
\item \emph{Quantum law.} If the interaction involves at least one quantum degree of freedom, it is conjugation by $\ee^{-\ii tV(\hat Q)}$, where $V$ is real and continuous, $[\hat q_j,\hat p_j]=\ii\h_j$ for the quantum degrees of freedom, and the classical variables in $Q$ enter as numbers. It acts on all the quantum degrees of freedom that it involves, and on no classical one.
\item \emph{Classical law.} If the interaction involves only classical degrees of freedom, it is $p_j\mapsto p_j+t\,c_jF_j(Q)$, $j\in S$, where the $F_j$ are real, bounded and uniformly continuous. No relation between the $F_j$ is imposed.
\end{enumerate}
In particular, a quantum degree of freedom never influences a classical one through these interactions. Conversely, both laws are realized, together, by a joint probability distribution of the variables that are not quantum and, given their values, a density operator for the quantum degrees of freedom.
\end{maintheorem}
The function $V$ has the units of a frequency; with equal constants, the usual potential is $\h V$. Reversing a momentum only fixes a sign: a commutator $-\ii\h_j$ describes the same law with $p_j$ replaced by $-p_j$.

\emph{The simplest case.} Let $Q=q_1+q_2$. If both degrees of freedom are quantum with the same constant $\h$, and $V(u)=\h^{-1}\sin u$, the momenta change by multiples of $\h$, once averaged over translations. If both are classical, with $F_1(u)=F_2(u)=-\cos u$, the momenta change continuously. In this example the second law is the limit of the first as $\h\to0$.

\emph{What is surprising.} The two laws are not symmetric. The classical one allows one-sided forces, for instance $F_2=0$: then 2 influences 1, and 1 does not influence 2. Its forces need not derive from a Hamiltonian. The quantum law leaves no such freedom, because an interaction that involves a quantum degree of freedom always acts on it (Lemma~\ref{lem:back}). This is why coexistence is one-way.

\emph{What the theorem does not say.} It does not tell which law a given degree of freedom follows, or that the constants $\h_j$ are equal. It does not cover noisy couplings, or interactions that depend on several combinations at once; Theorem~\ref{main:states} returns to the latter, for a system whose law is already fixed. Section~\ref{sec:discussion} describes what is known when assumptions are dropped. Whether all linear maps in \Local\ are needed is open.

\subsection{When an uncertainty bound tells the two laws apart}\label{sec:intro-bound}
Fix $1/2<\alpha<1$. \ix{width1}The \emph{overall width} $w_\alpha(Y)$ of a random variable $Y$ is the infimum of the lengths of the open intervals that contain $Y$ with probability greater than $\alpha$. Fix an initial preparation. \ix{b1}Let $b_j(\alpha)$ be the infimum of $w_\alpha(q_j)\,w_\alpha(p_j)$ over all preparations that finite sequences of operations reach from it, and $b_j^{\sd}$ the infimum of the product $\Delta q_j\,\Delta p_j$ of standard deviations over those for which both are finite. We say that $j$ has a \emph{positive uncertainty bound} if $b_j(\alpha)>0$. The bound thus concerns everything that the operations can do, not a single preparation.
\begin{maintheorem}[when the bound tells the laws apart; Theorems~\ref{thm:criterion} and~\ref{thm:sd}]\label{main:bound}
Under the assumptions of Theorem~\ref{main:laws}, let at least one interaction act on $j$.
\begin{enumerate}
\item \emph{With a return.} If influence returns to $j$, then, for every initial preparation, $b_j(\alpha)=\kappa_\alpha\h_j$ if $j$ is quantum and $b_j(\alpha)=0$ if $j$ is classical. The number $\kappa_\alpha>0$ depends only on $\alpha$.
\item \emph{Without a return.} If influence does not return to $j$, then $b_j(\alpha)>0$ under either law, for every square-integrable initial preparation.
\item \emph{Standard deviations.} Let influence return to $j$, and let the second moments of the initial preparation be finite. Then $b_j^{\sd}=0$ if $j$ is classical and $b_j^{\sd}\ge\h_j/2$ if $j$ is quantum. The last bound is an equality if some interaction that involves $j$ and another quantum degree of freedom keeps finite second moments finite for at least one $t\neq0$.
\end{enumerate}
Hence, when influence returns to $j$, a positive bound is equivalent to the quantum law, and its value gives the constant: $\h_j=b_j(\alpha)/\kappa_\alpha$.
\end{maintheorem}
\emph{The simplest case.} Let the only interaction, up to maps in \Local, involve $q_1+q_2$, and consider the bound of the first degree of freedom. Figure~\ref{fig:return} shows the possible cases. If both degrees of freedom are quantum, or both classical with two forces that are not constant, influence returns to 1, and the bound is $\kappa_\alpha\h_1$ in the first case and $0$ in the second. If 1 is driven by a classical 2 on which nothing acts, the bound is positive for every square-integrable initial preparation, whether 1 is classical or quantum. For a product of round Gaussians of variance $s^2$, with $s^2\ge\h_1/2$ if 1 is quantum, both laws even give $b_1^{\sd}=s^2$ (Theorem~\ref{thm:sd}).

Why is the classical bound lost? One records $X_1$ approximately in 2, then uses the record to recenter $X_1$. The initial spread is not destroyed; it is moved into 2 (Figure~\ref{fig:record}). Under the quantum law $X_1$ is described by a density operator, by Theorem~\ref{main:states}, and no sequence brings the product of its widths below $\kappa_\alpha\h_1$. Section~\ref{sec:bound} explains why the classical record can be made almost without disturbing $X_1$, even when the interaction acts on both.

The two bounds do not have the same origin. With a return, the quantum bound is the same for every preparation. Without a return, a classical bound is inherited from the initial preparation and changes with it.

\emph{What the theorem does not say.} The return must pass through regular interactions, the only ones that count as influences here. Quadratic Hamiltonians alone do not provide it, although they act both ways. They produce symplectic linear maps, and the two rows $v_1,v_2$ of such a matrix that give the new $q_1$ and $p_1$ satisfy $\abs{v_1}\abs{v_2}\ge1$. From a classical round Gaussian of variance $s^2$, the product $\Delta q_1\,\Delta p_1$ thus never falls below $s^2$ (Section~\ref{sec:discussion}). This is why classical mechanics, with an uncertainty relation and a rule of maximal entropy imposed at the start, can reproduce Gaussian quantum mechanics~\cite{BartlettRudolphSpekkens}. The number $b_j(\alpha)$ is an infimum over sequences of any length, so a finite list of trials bounds it only from above. With noise, the equivalence fails (Proposition~\ref{prop:noise}).

\emph{Two other tests.} If $j$ is classical and acted on, $X_j$ always has a joint distribution that reproduces the distribution of every combination of $q_j$ and $p_j$. If $j$ is quantum and acted on, finite sequences lead from every square-integrable preparation to one that has none (Corollary~\ref{cor:joint}). Let two degrees of freedom of the same kind share an interaction, and form the Bell--CHSH combination from the signs of their positions and momenta. It never exceeds $2$ in absolute value if both are classical. If both are quantum, it comes arbitrarily close to $2\sqrt2$ from every square-integrable preparation, and never exceeds it (Corollary~\ref{cor:bell}). Neither test mentions a return of influence, although two quantum degrees of freedom that share an interaction always influence each other.

\subsection{The states and the further evolutions that follow}\label{sec:intro-states}
A \emph{quantum component} is a set of quantum degrees of freedom connected by interactions that each involve at least two of them, and as large as possible. A quantum degree of freedom that shares no interaction with another is a component by itself.
\begin{maintheorem}[states and further evolutions; Theorems~\ref{thm:preparations} and~\ref{thm:evolutions}]\label{main:states}
Make the assumptions of Theorem~\ref{main:laws}.
\begin{enumerate}
\item The restriction of every preparation to a quantum component is given by a density operator, with $[\hat q_j,\hat p_j]=\ii\h_j$.
\item The classical degrees of freedom that are acted on have a joint probability distribution of all their positions and momenta, which reproduces the distribution of every linear combination of them.
\item Let $(T_t)_{t\in\R}$ be a one-parameter group of transformations of the square-integrable preparations of a set $I$ of degrees of freedom. Suppose that it respects probabilistic mixtures and preserves the $L^2$ norm of the characteristic functions, which are continuous in $t$. If $I$ is a quantum component, then $T_t\rho=\ee^{-\ii t\hat H}\rho\,\ee^{\ii t\hat H}$ for a self-adjoint $\hat H$, unique up to an additive constant. If $I$ consists of classical degrees of freedom, each acted on by an interaction that involves only members of $I$, then each $T_t$ is composition with a volume-preserving bijection, defined up to null sets.
\end{enumerate}
\end{maintheorem}
\emph{The simplest case.} Take one degree of freedom and one interaction, through $q$ alone. The distributions of all the combinations $aq+bp$ then come from a single density operator, or from a single joint distribution of $q$ and $p$.

Suppose that one then adds an evolution of another kind, for instance one that depends on $q$ and $p$ together. In the quantum case it is given by a Hamiltonian; in the classical case it moves the points of the plane and preserves areas.

\emph{What is surprising.} Only one combination is described at a time, and neither a quantum state nor a joint distribution is assumed. The interactions make one or the other compulsory. In (iii), regularity is not required: once regular interactions have fixed the law, every other evolution of this kind obeys it.

\emph{What the theorem does not say.} It says nothing about the joint state of two distinct quantum components. The volume-preserving maps need not be Hamiltonian. Part (iii) does not cover classical degrees of freedom that are acted on only from outside $I$: if 1 is acted on only by an interaction through $q_1+q_2$, part (ii) applies to it, but part (iii) does not apply to $I=\{1\}$.

\subsection{When all the constants are equal}\label{sec:intro-constant}
In Theorem~\ref{main:laws} each quantum degree of freedom has its own constant. Two situations impose a common one: conservation of momentum, and fields. A field is a family of variables $\phi(f)$, linear in the test function $f$, which runs over a real vector space $\cV$ with a non-degenerate alternating form $\sigma$. For a scalar field $\varphi(x)$ with momentum $\pi(x)$ at one time, $f=(a,b)$ is a pair of functions, $\phi(f)=\int(a\varphi+b\pi)$ and $\sigma(f,f')=\int(ab'-ba')$. \ix{linear}\emph{Linear sources} translate the field. \ix{quad}\emph{Quadratic evolutions} are the linear maps $h\mapsto h+s\,\sigma(h,f)f$ of the test functions, that is, the evolutions generated by $\frac12\phi(f)^2$ during a time $s$. The bound of a pair $(f,h)$ with $\sigma(f,h)=1$ is the infimum of $w_\alpha(\phi(f))\,w_\alpha(\phi(h))$ over the preparations reachable from the initial one.
\begin{maintheorem}[one constant; Corollary~\ref{cor:momentum}, Theorems~\ref{thm:field} and~\ref{thm:particle}]\label{main:constant}\leavevmode
\begin{enumerate}
\item \emph{Conservation of momentum.} Under the assumptions of Theorem~\ref{main:laws}, suppose that every interaction is the conjugate, by a map in \Local, of one that involves two degrees of freedom through $q_i-q_j$ and preserves the distribution of $p_i+p_j$ at all times, for all square-integrable preparations. Then degrees of freedom connected by interactions are either all classical, with equal and opposite forces in the interactions through $q_i-q_j$, or all quantum, with a single constant.
\item \emph{Fields.} Let all linear sources and all quadratic evolutions of a field be available, together with at least one interaction. Assume \Prob\ and, for interactions through a single $\phi(f_0)$, the analogues of \Int, \Mix, \Norm\ and \Reg\ stated in Section~\ref{sec:fields}. Then there is one number $\h\ge0$, the same for all test functions and all regular interactions. The theory is classical if $\h=0$, and quantum with $[\phi(f),\phi(h)]=\ii\h\,\sigma(f,h)$ if $\h>0$. If $\dim\cV\ge4$, every pair with $\sigma(f,h)=1$ has the bound $\kappa_\alpha\h$.
\item \emph{Matter and field.} Let $\cV$ be the sum of two nonzero parts, matter and field, orthogonal for $\sigma$. In \textup{(ii)}, it is enough to have the quadratic evolutions of each part and one that mixes them. If one pair of matter variables then has a positive bound over all sequences of operations, mixed ones included, the whole field is quantum with the same constant.
\end{enumerate}
\end{maintheorem}
\emph{The simplest case.} A quantum interaction through $q_1-q_2$ conserves $p_1/\h_1+p_2/\h_2$, up to constant forces: the recoils are in the ratio of the constants. It conserves $p_1+p_2$ only if $\h_1=\h_2$. Here a constant counts as negative if the momentum was reversed in Theorem~\ref{main:laws}.

\emph{What is surprising.} In (i) no return of influence has to be assumed. An interaction through $q_1-q_2$ between a quantum and a classical degree of freedom never conserves their total momentum.

\emph{What the theorem does not say.} These conditions are sufficient; constants may be equal without them. In (iii) fewer operations are available, but the interaction must still have all the symmetries asked in (ii) (Section~\ref{sec:fields}). In (ii) and (iii), a quadratic evolution along an extended test function links distant points at once, and whether local operations in causal order suffice is open. With noise, a quantum charge and a classical field can coexist. Pointlike interactions, fermions, and nonlinear gauge fields are outside this framework.

\subsection{How the proofs work}\label{sec:intro-proofs}
\emph{Two laws.} An interaction multiplies the characteristic function, after a partial Fourier transform, by a phase (Lemma~\ref{lem:phase}). Limits of finite sequences of operations include kicks by a single plane wave, whose strength is an odd function $g$, the profile. The difficulty is that one kick, seen through probabilities, hides the sign of $g$. Two weak kicks with nearby wave vectors interfere, and the sign appears at second order. Positivity then leaves only linear profiles, the classical law, and multiples of a single sine, the quantum law (Theorem~\ref{thm:profiles} and Figure~\ref{fig:profiles}). This step uses only \Prob, \Local, \Mix, the fact that operations act as bounded linear operators, which \Mix\ and \Norm\ provide here, and the availability of the kicks. It requires neither differentiability nor strong kicks, and can be reused wherever such kicks are available.

\emph{One-way coexistence.} If an interaction involved a quantum degree of freedom without acting on it, four kicks would produce a distribution of zero variance that is not a point, which is impossible (Lemma~\ref{lem:back}).

\emph{The bound.} In the classical case one records $X_j$ approximately, relays the record along the cycle, and uses it to recenter $X_j$. For standard deviations, the difficulty lies on the quantum side, where $V$ need not be differentiable. If one interaction keeps second moments finite for some duration, one can replace $V$ by an average over translations drawn at random; second moments then remain under control, and one draw is good enough. Without a return, a classical $X_j$ undergoes an area-preserving map once the variables that drive it are given, and a density cannot be squeezed into an arbitrarily small area.

\emph{States and evolutions.} If a preparation gave a negative weight to a quantum state, or to a region of phase space, an available evolution would move this weight far away, where a position would show a negative probability. A further evolution must therefore keep states positive. As it also conserves the norm, it is unitary in the quantum case, and preserves volume in the classical one.

\emph{A common constant.} For momentum, one compares the two recoils. For a field, the quadratic evolutions carry one interaction from one test function to another; all these interactions are copies of the first, so they have the same constant.

\section{What is assumed: genuine probabilities, and interactions through one linear combination}\label{sec:setting}
We want to know which laws of evolution are possible, so we must not put a law into the assumptions. We therefore describe a system only by what can be checked on it: the probability distribution of one quantity at a time, and the way operations change these distributions. This section makes the description precise. It first says what the assumptions mean, then states them, and finally defines what it is for one degree of freedom to influence another.

\paragraph{Notation.}
As in Section~\ref{sec:main}, $X=(X_1,\dots,X_N)$ with $X_j=(q_j,p_j)$. We write $k=(k_1,\dots,k_N)$ with $k_j\in\R^2$, and \ix{wedge}$(a,b)\wedge(c,d)=ad-bc$. \ix{chi}The characteristic function of a preparation $\omega$ is
\[
 \chi_\omega(k)=\langle \ee^{\ii k\cdot X}\rangle_\omega ,\qquad k\in\R^{2N}.
\]
It contains the distribution of each linear combination $k\cdot X$, one at a time, and nothing more is known of $\omega$.

\paragraph{What the assumptions mean.}
As a picture to keep in mind, take two particles on a line that interact through a force depending only on $q_1+q_2$. The more familiar difference $q_1-q_2$ is the same case: it becomes the sum when $(q_2,p_2)$ is replaced by $(-q_2,-p_2)$, one of the maps allowed below. We make five assumptions of a general kind.

The first concerns probabilities. One may measure $q_1$, or $p_1$, or $q_1+3p_2$, but we do not assume that two of them can be measured together. Each measurement alone has an ordinary probability distribution, and this must remain true after any sequence of operations. Everything in this paper rests on that requirement.

The second concerns what can be done to one degree of freedom alone. It can be translated, and transformed by the linear maps that preserve areas. Free motion is such a map, and so is the motion of a harmonic oscillator. These maps act in the same way in classical and in quantum mechanics, so they favor neither.

The third says what an interaction is. It takes place continuously in time, it can be undone, and it depends on the system through a single linear combination, here $q_1+q_2$. What does not change this combination does not change the interaction. Free motion is not part of it; it is one of the maps above, applied between interactions.

The last two exclude evolutions that do not respect random mixtures, or that lose information. If a preparation is drawn at random from two, the result of an interaction is drawn in the same way from the two results. And interactions are noiseless. We express this by the conservation of $\int\abs{\chi_\omega}^2$. Up to a constant factor, this quantity is the purity $\tr\rho^2$ of a quantum state, or the integral of the squared density of a classical distribution; random disturbances decrease it.

\paragraph{Preparations.}
\ix{P}Let $\cP\neq\varnothing$ be a set of preparations, stable under the operations described below and under probabilistic mixtures, continuous mixtures included: the characteristic function of a mixture is the average of the characteristic functions.
\begin{description}
\item[\Prob] \ix{prob}For every $\omega\in\cP$, $\chi_\omega$ is continuous and each $k\cdot X$ has a probability distribution.
\item[\Local] \ix{local}Each degree of freedom can be translated, and transformed by $X_j\mapsto RX_j$ with $R\in\SL(2,\R)$, independently of the others.
\item[\Int] \ix{int}An \emph{interaction} $r$ involves a single linear combination
\[
 Q_r=\sum_{j\in S_r}\ell_{rj}\cdot X_j,\qquad \ell_{rj}\neq0\ \text{ for } j\in S_r .
\]
It is a group of transformations $\Phi_{r,t}$, $t\in\R$, with $\Phi_{r,s+t}=\Phi_{r,s}\Phi_{r,t}$, and $t\mapsto\chi_{\Phi_{r,t}\omega}(k)$ is continuous for every $k$. It commutes with all the maps in \Local\ that leave $Q_r$ unchanged. Its conjugates by the maps in \Local\ are also available.
\item[\Mix] \ix{mix}Each $\Phi_{r,t}$ respects probabilistic mixtures.
\item[\Norm] \ix{norm}Each $\Phi_{r,t}$ preserves $\int\abs{\chi_\omega(k)}^2\dd k$ whenever this integral is finite.
\end{description}
These are the only general assumptions. The set $S_r\subset\{1,\dots,N\}$ is arbitrary. \ix{involves}We say that $r$ \emph{involves} $j$ when $j\in S_r$. An interaction may involve a single degree of freedom; it then plays the part of an external potential. No measurement is made, and no outcome is produced.

It is worth listing what is absent. We postulate no equation of motion, no Hamiltonian, no energy, no Hilbert space, no bracket and no uncertainty bound. No quadratic coupling between degrees of freedom is assumed to be available.

\paragraph{Square-integrable preparations.}
Interactions are easiest to describe on preparations that are not too concentrated. \ix{P2}Let $\cPt$ be the set of $\omega\in\cP$ with $\int\abs{\chi_\omega}^2<\infty$. It is not empty: a random translation with distribution $\mathcal N(0,\eta\,\mathrm{Id})$ multiplies $\chi_\omega$ by $\ee^{-\eta\abs{k}^2/2}$. \ix{smooth}We call the result \emph{Gaussian-smoothed}. Statements on how an interaction acts concern $\cPt$. This restriction is needed: in the classical case, the force $\sin q+\mathbf 1_{\{q=0\}}$ acts on $\cPt$ as $\sin q$ does, and differently on a point mass.

\paragraph{The phase function.}
Without an equation of motion, how can we compare two interactions? The assumptions already restrict their form so much that each interaction is described by one real function. \ix{theta}Fix an interaction $r$ and set $x_j=k_j\wedge\ell_{rj}$ for $j\in S_r$. Lemma~\ref{lem:phase} shows that, after a Fourier transform in the directions $\ell_{rj}$, $\Phi_{r,t}$ is multiplication by $\ee^{\ii t\theta_r(u,x)}$, where $u\in\R$ is the variable that corresponds to $Q_r$, and $\theta_r$ is real and odd in $x$. Only the sum of the variables dual to the $\ell_{rj}$ appears, because translations that leave $Q_r$ unchanged leave the interaction unchanged. The transformed characteristic function may still depend on each of these variables; only the multiplier does not. The function $\theta_r$ plays the part of a law of evolution. It is a consequence of the assumptions above; Lemma~\ref{lem:phase} does not use the assumption stated next, which concerns $\theta_r$.

What are $u$ and $x$? Take one degree of freedom and $Q=q$. Then $u$ is the position, and $x$ is minus the coefficient of $p$ in the combination that is measured. In quantum mechanics, the characteristic function after this Fourier transform is the matrix element $\langle u-\frac12\h x|\rho|u+\frac12\h x\rangle$. In classical mechanics it is the density in position and momentum, Fourier transformed in $p$ alone. These two readings are not used in the proofs, but they help to follow the next two sections.

We need one more property, so that an interaction can be decomposed into simple pieces and each piece studied separately. The pieces are plane waves $\ee^{\ii\xi u}$ in the combination $Q_r$, and the total strength must be finite.
\begin{definition}[regular interaction]\label{def:regular}
The interaction $r$ is \emph{regular}, in short \Reg, if
\begin{equation}\label{eq:regular}
 \theta_r(u,x)=\int_\R \ee^{\ii\xi u}\,\that_r(\xi,x)\,\nu_r(\dd\xi),
\end{equation}
where $\nu_r$ is a finite, positive, symmetric measure on $\R$, $\that_r(\cdot,x)$ is measurable for every $x$, $\that_r(\xi,\cdot)$ is continuous for every $\xi$, $\int\sup_{x\in B}\abs{\that_r(\xi,x)}\,\nu_r(\dd\xi)<\infty$ for every compact set $B$, and $\that_r(\xi,\cdot)\neq0$ for a set of $\xi\neq0$ of positive $\nu_r$-measure.
\end{definition}
Interactions of period $T$ in $u$ correspond to measures that can be taken carried by $(2\pi/T)\Z$. The strength is finite for $x$ in any bounded set, but it may grow with $x$, as it does for a classical force. The definition does not say how $\theta_r$ depends on $x$, and this dependence is what separates the two laws. Under both laws found below, a Gaussian well and the softened Coulomb potential $(u^2+a^2)^{-1/2}$, $a>0$, are regular. The coupling $(q_1-q_2)^2$ is not, since its phase function is unbounded in $u$; neither is the potential $1/\abs u$, for the same reason. Except where we say otherwise, \emph{interactions are regular}; Theorem~\ref{thm:evolutions} removes the condition for an interaction that stays inside a set of degrees of freedom whose law is already fixed.

It remains to say when one degree of freedom influences another. The point that needs care is that an interaction may depend on a variable without changing it.
\begin{definition}[acting, influence]\label{def:acts}
\ix{acts}A regular interaction $r$ \emph{acts on} $j\in S_r$ if the part of $\theta_r$ with frequencies $\xi\neq0$ depends on $x_j$. In words, it acts on $j$ beyond a constant force. \ix{infl}We say that $i$ \emph{influences} $j$, and write $i\to j$, if $i\neq j$ and some interaction involves $i$ and acts on $j$. \ix{cycle}A \emph{directed cycle} through $j$ is a sequence of influences $j\to\dots\to j$; it visits at least one other degree of freedom.
\end{definition}
An interaction can involve $i$ without acting on it. For instance, a classical interaction can involve $q_1+q_2$ and change only $p_1$. It gives $2\to1$, and no influence of $1$ on $2$. This possibility is what makes the question behind the title delicate.

The phase function $\theta_r$ is so far almost arbitrary. The next section shows how little of this freedom survives when all probabilities must remain nonnegative.

\section{Two nearby kicks leave only two profiles}\label{sec:profiles}
The assumptions leave a great deal of freedom in the phase function of an interaction. One might expect many laws of evolution between the classical and the quantum one, or beyond them. This section shows that the requirement of genuine probabilities leaves only two possibilities. This is where the two laws come from; the rest of the paper draws the consequences.

We proceed in three steps. We first describe an interaction by its phase function. We then isolate its elementary pieces, which we call kicks. Finally we ask which kicks keep all probabilities nonnegative.

\paragraph{From an interaction to a phase.}
The following lemma says that, in suitable variables, an interaction does nothing but multiply by a phase.
\begin{lemma}\label{lem:phase}
Assume \Prob, \Local, \Int, \Mix\ and \Norm. There is a strongly continuous unitary group $\mathcal U_{r,t}$ on $L^2(\R^{2N})$ with $\chi_{\Phi_{r,t}\omega}=\mathcal U_{r,t}\chi_\omega$ for $\omega\in\cPt$. Write $k_j=k_j^0+w_j\ell_{rj}$ for $j\in S_r$. After Fourier transform in $(w_j)_{j\in S_r}$, with dual variables $(u_j)$, $\mathcal U_{r,t}$ is multiplication by $\ee^{\ii t\theta_r(u,x)}$, where $u=\sum_j u_j$, $x_j=k_j\wedge\ell_{rj}$, and $\theta_r$ is real, measurable and odd in $x$.
\end{lemma}

Here $k_j^0$ is the component of $k_j$ orthogonal to $\ell_{rj}$, which $x_j$ determines. The reason for the lemma is one of symmetry. By \Norm\ and \Mix, the real scalar product of two characteristic functions is conserved. Their complex combinations are dense in $L^2$ (Appendix~\ref{app:phase}), so the evolution is unitary there; by \Local, it commutes with enough translations and shears to be a multiplication. In this representation an interaction multiplies by a phase in which the system enters through $u$, the variable of $Q_r$, and through the $x_j$, which no translation changes. Interactions translated along $Q_r$ therefore commute, and their actions add up.

\paragraph{From a phase to kicks.}
Because translated copies of an interaction add up, they can be combined so that all frequencies cancel but one. What remains is a brief action by a single plane wave, a \emph{kick}. How strongly a kick acts depends on a function of $x$, the profile, and this function is the only unknown.

\ix{G}For a regular interaction let $\cG_r$ be the real vector space spanned by the functions $x\mapsto\re\that_r(\xi,x/\xi)$ and $x\mapsto\im\that_r(\xi,x/\xi)$, for almost all the frequencies $\xi\neq0$ of the interaction.\footnote{Precisely, $\xi$ runs over a fixed symmetric set that contains $\nu_r$-almost every $\xi\neq0$, chosen in the proof of Lemma~\ref{lem:kicks}. A single frequency is isolated as the limit of narrow bands around it.} The argument $x/\xi$ appears because a plane wave of frequency $\xi$ has the wave vectors $L_j=\xi\ell_{rj}$, so that $k_j\wedge L_j=\xi x_j$. \ix{profile}We call the elements of $\cG_r$ the \emph{profiles} of $r$. A profile $g$ measures how strongly a kick by a plane wave acts: for every wave vector $L=(L_j)_{j\in S_r}$ with $L_j\neq0$ and every $z=\abs z\ee^{\ii\varphi}$, \ix{kick}the \emph{sinusoidal kick}
\begin{equation}\label{eq:kick}
 \chi(k)\longmapsto\sum_{m\in\Z}J_m\bigl(\abs z\,g(k\wedge L)\bigr)\,\ee^{\ii m\varphi}\,\chi(k+mL),\qquad k\wedge L=(k_j\wedge L_j)_{j\in S_r},
\end{equation}
is a strong limit of finite sequences of operations (Lemma~\ref{lem:kicks} in Appendix~\ref{app:phase}). Here $J_m$ is the Bessel function; these functions come from the expansion of $\ee^{\ii\abs z g\sin(\cdot)}$ in a Fourier series, and each term shifts $k$ by a multiple of $L$. A strong limit in $L^2$ does not by itself give the value at a point. Lemmas~\ref{lem:limits} and~\ref{lem:sequences} supply what is missing: for the preparations that we use, the limit has a continuous version, and this version still gives a genuine probability distribution to every linear combination.

\paragraph{Only two profiles.}
If $g$ is linear, the kick is a classical one: a force that varies as a sine wave. If $g$ is a sine, it is the kick given by a sinusoidal potential in quantum mechanics. The theorem says that there is nothing else. In it, the integer $p$ is the number of components of $x$, not a momentum.

\begin{theorem}[two profiles]\label{thm:profiles}
Assume \Prob, \Local\ and \Mix, with $\cPt$ as above, and suppose that every operation acts on the characteristic functions of $\cPt$ as a bounded linear operator on $L^2(\R^{2N})$. Let $\cG$ be a real vector space of continuous odd functions $g\colon\R^p\to\R$ such that all the kicks \eqref{eq:kick} with $g\in\cG$ are strong limits of finite sequences of operations. Then either every $g\in\cG$ is linear, or $\cG=\R\sin(c\cdot x)$ for a single $c\neq0$, unique up to sign.
\end{theorem}

\begin{figure}[htb]
\centering
\includegraphics{fig2}
\caption{\textbf{A line or a single sine gives probabilities; the average of two sines gives a negative one.} Top: three profiles with the same slope at $0$. Bottom: the weights of the changes of $p_1$ that each of them produces, averaged over translations of $q_1$; the final distribution of $p_1$ is the initial one convolved with these weights. The change is continuous under the classical law (density, cut at the top of the frame) and a multiple of $\h$ under the quantum law. With the average of two sines, the change $0$ receives the weight $-0.18$ (black bar). Computed for one kick, of strength $t/\h=5$.}\label{fig:profiles}
\end{figure}

Figure~\ref{fig:profiles} shows what happens with a third profile. The average of two quantum profiles looks harmless, but it gives a negative weight to one value of the change of momentum. This is not a random choice between two quantum evolutions, which would only average two probability distributions; such a choice is excluded by \Norm, not by \Prob. In the figure, an interaction that involves $q_1+q_2$ has the phase function $\theta=g(x_1+x_2)\cos u$. It is drawn at $x_2=0$, which amounts to looking at the change of $p_1$ alone. The third profile is $\h g(x)=\sin\frac{\h x}2+\frac13\sin\frac{3\h x}2$, the average of the quantum profiles with constants $\h$ and $3\h$. The distributions are computed from the characteristic function $J_0(t\,g(x))$, where $t$ has the units of $\h$ and positions are measured in units of the inverse wave number. The figure uses a single kick, which is enough to exclude this profile. One example does not exclude all the others; the theorem does, with weak kicks that interfere in pairs.

\paragraph{Why two kicks are needed.}
The obvious attempt is to apply one kick and require nonnegative probabilities. After averaging over translations, one kick multiplies the characteristic function by $J_0(\abs z\,g(k\wedge L))$. Since $J_0$ is even, the sign of $g$ is lost. This is the main difficulty.\footnote{For one degree of freedom, a longer argument shows that single kicks of every strength are enough if $g$ is differentiable at its zeros (Proposition~\ref{prop:single}).}

Two weak kicks with nearby wave vectors do better, because they interfere. At second order their combined effect contains the product of $g$ at two points, and this product keeps the relative sign. The proof uses families of such kicks, of any finite size; at second order they contribute through pairs. Requiring nonnegative probabilities for every choice of the two points gives a condition on the Fourier transform of $g$. Since $g$ is odd, the condition cannot hold if two different frequencies are present. Only one frequency remains. If it is zero, $g$ is linear; if not, $g$ is a sine. The proof follows this path.

\begin{proof}
\emph{Growth.} In this proof $r$ is a real variable, not the label of an interaction. For $v\in\R^p$ and $r\in\R$, let $e(rv)$ be the vector whose component $e(rv)_j$ is orthogonal to $L_j$ and satisfies $e(rv)_j\wedge L_j=rv_j$. Its length is $\abs{rv_j}/\abs{L_j}$. Apply one kick with a random phase to a Gaussian-smoothed preparation, read the result at $k=e(rv)$, and let all $\abs{L_j}\to\infty$. Only $m=0$ survives, so $r\mapsto J_0(\abs z g(rv))$ is a characteristic function. For a characteristic function $\Phi$, $\sqrt{1-\re\Phi}$ is subadditive. Letting $\abs z\to0$ gives $\abs{g(rv+r'v)}\le\abs{g(rv)}+\abs{g(r'v)}$, hence $\abs{g(x)}\le C(1+\abs x)$.

\emph{Interference.} Apply kicks with wave vectors $L^{(i)}=L+e(\delta_i)$, $\delta_i\in\R^p$, $i=1,\dots,s$, and amplitudes $\varepsilon z_i\ee^{\ii\gamma}$, with a random phase $\gamma$ common to all. Only the paths whose indices add up to zero remain. All the vectors $e(\cdot)_j$ are parallel, so that, at $k=e(rv)$,
\[
 k\wedge L^{(i)}=rv,\qquad (k+L^{(i)})\wedge L^{(i')}=rv+\delta_i-\delta_{i'} .
\]
As $\abs{L_j}\to\infty$ the points $k+\sum m_iL^{(i)}$ with $\sum m_i=0$ tend to $0$, where the characteristic function equals $1$. Lemma~\ref{lem:sequences} allows us to exchange limits and sums. The limit is a characteristic function in $r$:
\begin{equation}\label{eq:interference}
 \Phi_\varepsilon(r)=1-\frac{\varepsilon^2}{4}\sum_{i,i'}z_i\bar z_{i'}\,g(rv)\,g(rv+\delta_i-\delta_{i'})+O(\varepsilon^3).
\end{equation}
Indeed the terms of first order have a nonzero total index, $J_1J_{-1}$ gives the cross terms and $J_0$ the diagonal. Each path is stopped as soon as $\sum\abs{m_i}\ge3$; what remains of the sequence is bounded by $1$, whence the error, uniform for $r$ in bounded sets.

\emph{A product with a sign.} The plan is the following. We turn \eqref{eq:interference} into a sign condition on a product of two Fourier transforms, valid away from one forbidden frequency. We then reflect a small region: since $g$ is odd, the product changes sign there, and it must vanish wherever both the region and its reflection are allowed. Let $K(r,\delta)=-g(rv)g(rv+\delta)$. For complex $f_a$ with $\sum f_a=0$, \eqref{eq:interference} gives $\sum f_a\bar f_bz_i\bar z_{i'}K(r_a-r_b,\delta_i-\delta_{i'})\ge0$. Discretize Schwartz functions $\alpha(r)$, $\beta(\delta)$ with $\int\alpha=0$; the error in the mass of $\alpha$ is corrected by a point mass that tends to $0$. This gives $\langle\hat K,\abs{\hat\alpha}^2\abs{\hat\beta}^2\rangle\ge0$. So $\hat K$ is nonnegative when it is tested on products of squares $\abs{\hat\alpha}^2\abs{\hat\beta}^2$ of smooth bumps, one in each frequency, as long as the first vanishes at the frequency zero, since $\hat\alpha(0)=0$. Such products, concentrated near one point, with $\hat\alpha=0$ near $0$, regularize $\hat K$. Hence $\hat K$ is a positive distribution away from the frequency zero of $r$. Write $\ii H$ and $\ii H_v$ for the Fourier transforms of $g$ and of $r\mapsto g(rv)$; $H$ and $H_v$ are real and odd. In $K$, the factor $g(rv+\delta)$ adds $v\cdot\xi$ to the frequency $\lambda$ of $g(rv)$, so the frequency of $r$ is $\lambda+v\cdot\xi$. The change of variables $(r,\delta)\mapsto(r,rv+\delta)$ gives
\begin{equation}\label{eq:sign}
 H_v(\lambda)\otimes H(\xi)\ge0\qquad\text{where }\lambda+v\cdot\xi\neq0 .
\end{equation}

\emph{A single frequency.} Let $\lambda\in\supp H_v$ and $\xi\in\supp H$. If $\abs\lambda\neq\abs{v\cdot\xi}$, a small box around $(\lambda,\xi)$ and its image under $\xi\mapsto-\xi$ both lie in the domain of \eqref{eq:sign}. Since $H$ is odd, the product is then both nonnegative and nonpositive on the box, hence zero, which is a contradiction. So $\abs\lambda=\abs{v\cdot\xi}$. Suppose $g\neq0$. The set of $v$ for which $g$ does not vanish identically on $\R v$ is open and nonempty, and for these $v$ the support of $H_v$ is not empty. Therefore $(v\cdot\xi)^2=(v\cdot\xi')^2$ for all $\xi,\xi'\in\supp H$ and all $v$ in an open set, and $\xi'=\pm\xi$.

If $\supp H=\{0\}$, $g$ is an odd polynomial of linear growth, hence linear. If $\supp H=\{\pm c\}$ with $c\neq0$, choose $v$ in the open set with $v\cdot c\neq0$ and test \eqref{eq:sign} near $\lambda=v\cdot c$: $H$ or $-H$ is positive near $c$, so it is a measure carried by one point, and $g$ is a multiple of $\sin(c\cdot x)$.

\emph{A single $c$.} The sum of two elements of $\cG$ is again of one of the two forms. Two sines with $c\neq\pm c'$, or a sine and a nonzero linear function, cannot both be in $\cG$.
\end{proof}
The proof requires neither that $g$ be differentiable nor that kicks be strong. It uses nothing about interactions except that they act as bounded linear operators and that these kicks are available. In Theorem~\ref{thm:classification} the first property is not an additional assumption: \Mix\ and \Norm\ provide it (Lemma~\ref{lem:phase}).

We now know what each elementary piece of an interaction can be. The next section puts the pieces together.

\section{Every interaction follows the classical or the quantum law}\label{sec:coexist}
The previous section concerned one space of kicks at a time. A real system has several degrees of freedom and several interactions, and new questions arise. Can the same particle be classical in one interaction and quantum in another? Can its constant change from one interaction to the next? And can a classical and a quantum particle interact at all?

The answers are no, no, and yes, but one way only. The first two come from a simple remark: two interactions that act on the same degree of freedom can kick it with the same wave vector. The two profiles then add, and the sum must again be linear or a single sine. So the kind and the constant belong to the degree of freedom, not to the interaction.

\ix{quantum}Call a degree of freedom \emph{quantum} if some interaction with a sinusoidal profile acts on it, and let $\cQ$ be the set of these. \ix{classical}Call it \emph{classical} if it is not quantum and some interaction involves it. With this definition, a degree of freedom that drives others but on which nothing acts is classical: no interaction makes it respond in the quantum way. One that no interaction involves is left unclassified: nothing in its behavior distinguishes the two laws.

The theorem gives the complete form of every interaction. In part (i) the phase is a difference of two values of a potential, taken at points separated by a distance proportional to $\h_j$. In part (ii) it is a force. For a differentiable potential, a difference quotient becomes a derivative when the step tends to zero. In this sense the second law, for forces that derive from one potential, is the limit of the first.

\begin{theorem}[classification]\label{thm:classification}
Assume \Prob, \Local, \Int, \Mix, \Norm, and let all interactions be regular. There are constants $\h_j>0$, $j\in\cQ$, such that, after reversing $p_j\mapsto-p_j$ for some $j$ and up to a constant force on each degree of freedom, every interaction $r$ is of one of the following two kinds.
\begin{enumerate}
\item\label{it:quantum} \emph{Quantum law}, if $S_r\cap\cQ\neq\varnothing$. The interaction acts on all the quantum degrees of freedom that it involves, and on no others, by
\begin{equation}\label{eq:quantum}
 \theta_r(u,x)=V_r\bigl(u+\tfrac12\hx\bigr)-V_r\bigl(u-\tfrac12\hx\bigr),\qquad \hx=\sum_{j\in S_r\cap\cQ}\h_jx_j ,
\end{equation}
with $V_r$ real and continuous. Equivalently, it is conjugation by $\ee^{-\ii tV_r(\hat Q_r)}$ with $[\hat q_j,\hat p_j]=\ii\h_j$, where the classical variables in $Q_r$ enter as numbers.
\item\label{it:classical} \emph{Classical law}, if $S_r\cap\cQ=\varnothing$. Then
\begin{equation}\label{eq:classical}
 \theta_r(u,x)=-\sum_{j\in S_r}x_jF_{rj}(u),
\end{equation}
with $F_{rj}$ real, bounded and uniformly continuous. When $Q_r$ is a combination of positions, $\ell_{rj}=(c_j,0)$, this is $p_j\mapsto p_j+t\,c_jF_{rj}(Q_r)$. No relation between the $F_{rj}$ is imposed.
\end{enumerate}
Conversely, take a joint probability distribution of the variables outside $\cQ$ and, given their values, a density operator for the quantum degrees of freedom. Every choice of $\h_j>0$, $V_r$ and $F_{rj}$ of this form that is regular acts on such preparations and preserves \Prob, \Mix\ and \Norm.
\end{theorem}
The function $V_r$ has the units of a frequency; when all the constants equal $\h$, the usual potential is $\h V_r$. For one degree of freedom and $Q=q$, \eqref{eq:quantum} is the von Neumann equation written for the matrix elements $\langle u-\frac12\h x|\rho|u+\frac12\h x\rangle$: the potential is taken at the two arguments and subtracted. One choice of signs is enough, even when interactions form closed chains, because each new profile is compared with the one that combines all the previous ones (Appendix~\ref{app:classification}). An interaction can also be restricted to some of the degrees of freedom that it involves, by letting the wave vectors of its kicks tend to zero on the others (Lemma~\ref{lem:kicks}).

\paragraph{The example that we follow.}
Take two degrees of freedom and $Q=q_1+q_2$. We shall return to this example in the next sections. With $V(u)=\h^{-1}\sin u$ and equal constants, the quantum law is $\theta=\frac2\h\sin\bigl(\frac\h2(x_1+x_2)\bigr)\cos u$. With $F_1=F_2=-\cos u$, the classical law is $\theta=(x_1+x_2)\cos u$, the limit of the former as $\h\to0$. The two differ in what a momentum can receive. In the first case the change of momentum, averaged over translations of $q_1$, comes in multiples of $\h$; in the second it is continuous. The classical law also allows $F_1=-\cos u$, $F_2=0$, so that $2$ influences $1$ and nothing comes back. Two quantum degrees of freedom cannot do this; a quantum $1$ driven by a classical $2$ can.

Both laws are possible, together: the converse part of the theorem shows that every regular combination of this form is realized. The constants $\h_j$ may differ.

\paragraph{Where the asymmetry comes from.}
The classical law allows an interaction to depend on $q_2$ without changing $X_2$. The quantum law does not, if $2$ is quantum. The next lemma states this difference, on which the rest of the paper depends.
\begin{lemma}\label{lem:back}
If an interaction involves a quantum degree of freedom, it acts on it.
\end{lemma}
The proof imagines the contrary and derives a contradiction from four kicks. Suppose that $q_j$ could be recorded in $i$ while $j$ remains undisturbed. Kick $j$, record, undo the kick on $j$, and erase the record. If nothing had disturbed $j$, what is left would be a distribution of zero variance that is nevertheless not concentrated at one point. The details close this section.

\paragraph{Coexistence, one way only.}
The consequence for systems that contain both kinds is immediate. An interaction that involves a quantum degree of freedom acts on quantum ones only. A classical one can therefore drive a quantum one, but receives nothing from it.
\begin{corollary}\label{cor:cycle}
A quantum degree of freedom never influences a classical one through these interactions. If influences lead from $i$ to $j$ and from $j$ to $i$, then $i$ and $j$ are both classical or both quantum.
\end{corollary}
Figure~\ref{fig:network} shows a system in which both laws coexist. Six degrees of freedom have five interactions, each involving the sum of two positions: $\{1,2\}$, $\{2,3\}$, $\{2,4\}$, $\{4,5\}$ and $\{2,6\}$. The constants $\h_4,\h_5,\h_6$ may differ. The figure also announces the result of Section~\ref{sec:bound} (Theorem~\ref{thm:criterion}), where the cycles of this graph play the main part.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 cl/.style={draw=clascol!75!black,fill=clascol,line width=1.2pt,minimum size=.58cm,inner sep=0pt},
 qu/.style={circle,draw=quancol!75!black,fill=quancol,text=white,line width=1.2pt,minimum size=.6cm,inner sep=0pt},
 clo/.style={cl,fill=white,draw=clascol!85!black,line width=1.6pt},quo/.style={qu,fill=white,text=black,draw=quancol,line width=1.6pt},
 inf/.style={-{Latex[length=2mm]},line width=.9pt}]
\draw[gray!70,line width=.8pt] (6.6,.2)--(6.6,5.9);
\node at (3,5.75) {\textbf{classical}}; \node at (10.3,5.75) {\textbf{quantum}};
\draw[rounded corners=6pt,gray!80,line width=.7pt] (7.5,3.25) rectangle (13.7,5.3);
\node[anchor=north east,gray!50!black,font=\footnotesize] at (13.7,3.22) {quantum component};
\draw[rounded corners=6pt,gray!80,line width=.7pt] (8.0,.75) rectangle (12.2,1.75);
\node[anchor=north east,gray!50!black,font=\footnotesize] at (12.2,.72) {quantum component};
\node[cl] (1) at (1.3,3.95) {1}; \node[cl] (2) at (4.6,3.95) {2}; \node[clo] (3) at (4.6,1.25) {3};
\node[qu] (4) at (8.6,3.95) {4}; \node[qu] (5) at (12.2,3.95) {5}; \node[quo] (6) at (8.6,1.25) {6};
\draw[inf] (1) to[bend left=20] (2); \draw[inf] (2) to[bend left=20] (1);
\draw[inf] (4) to[bend left=20] (5); \draw[inf] (5) to[bend left=20] (4);
\draw[inf] (2)--(3); \draw[inf] (2)--(4); \draw[inf] (2)--(6);
\draw[inf,gray!75] (6)--(3); \draw[line width=1.8pt] (6.43,1.08)--(6.77,1.42) (6.43,1.42)--(6.77,1.08);
\node[fill=white,inner sep=1.5pt] at (6.6,.72) {never};
\node at (1.3,4.72) {$b_1=0$}; \node at (4.6,4.72) {$b_2=0$};
\node at (8.75,4.87) {$b_4=\kappa_\alpha\hbar_4$}; \node at (12.3,4.87) {$b_5=\kappa_\alpha\hbar_5$};
\node[anchor=east] at (4.2,1.25) {no return: $b_3>0$}; \node[anchor=west] at (9.0,1.25) {no return: $b_6>0$};
\end{tikzpicture}
\caption{\textbf{Influence can pass from classical to quantum, never back, and the bound shows the law only on a directed cycle.} An arrow $i\to j$ means that $i$ influences $j$. Orange squares, classical; blue discs, quantum. Filled nodes lie on a directed cycle: their bound $b_j=b_j(\alpha)$ is $0$ or $\kappa_\alpha\h_j$. Open nodes lie on none: their bound is positive under either law, for every initial preparation in $\cPt$. The crossed arrow is excluded by Corollary~\ref{cor:cycle}. Gray outlines: quantum components (Section~\ref{sec:preparations}). Schematic drawing.}\label{fig:network}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{lem:back}]
Suppose that an interaction $r$ involves $j\in\cQ$ without acting on it. It acts on some $i\neq j$. By Lemma~\ref{lem:kicks} we have kicks $A_T$ with wave vector $L$ carried by $j$ and profile $T\sin(c x_j)$, $c>0$, and kicks $B_{T'}$ with wave vector $L'$ carried by $\{i,j\}$ and profile $T'h(x_i)$, where $h\neq0$ does not depend on $x_j$. Apply $A_T$, $B_{T'}$, $A_{-T}$, $B_{-T'}$ in this order, with one random phase for $A$ and one for $B$, and
\[
 L_j=(R,0),\qquad L'_j=(R,-\tau/R),\qquad L'_i=(R,0),\qquad R\to\infty .
\]
Read the result at $k_i=(0,-x_i/R)$, $k_j=(0,-x_j/R)$, the other frequencies being zero, so that $k_i\wedge L'_i=x_i$ and $k_j\wedge L_j=k_j\wedge L'_j=x_j$. A shift by $mL'$ changes $x_j$, the argument of the profile of $A$, into $x_j+m\tau$ and leaves $x_i$ unchanged. Averaging over the two phases keeps only the shifts $m$ and $n$ of $B$ and $A$ that the inverse kicks undo. The net shift is then zero. The two kicks $B$ contribute $J_m(T'h(x_i))^2$. The two kicks $A$, read at $x_j+m\tau$ and at $x_j$, contribute $\sum_nJ_n(a)J_n(b)=J_0(a-b)$ with $a=T\sin(cx_j+cm\tau)$ and $b=T\sin(cx_j)$. As in the proof of Theorem~\ref{thm:profiles}, the limit
\[
 \Phi=\sum_mJ_m\bigl(T'h(x_i)\bigr)^2J_0\bigl(T[\sin(cx_j+cm\tau)-\sin(cx_j)]\bigr)
\]
is a characteristic function along every line. Take $\tau=\pi/c$. The last factor is $1$ for even $m$ and $J_0(2T\sin cx_j)$ for odd $m$. Since $\sum_m(-1)^mJ_m(y)^2=J_0(2y)$,
\begin{equation}\label{eq:record}
 1-\Phi=\tfrac12\bigl[1-J_0(2T'h(x_i))\bigr]\bigl[1-J_0(2T\sin(cx_j))\bigr].
\end{equation}
Along a line $(x_i,x_j)=r(v_i,v_j)$ the first bracket tends to $0$ and the second is $O(r^2)$. Their product is $o(r^2)$, so the distribution has zero variance (Fatou's lemma) and $\Phi=1$ on the line. But choose $v_i$ with $h(v_i)\neq0$ and $v_j=\pi/(2c)$. At $r=1$ and $T=T'=1$ both brackets of \eqref{eq:record} are positive, because $\abs{J_0(y)}<1$ for $y\neq0$. This is a contradiction.
\end{proof}

So far we have described how preparations change. We have not said what they are, and the next section shows that this too is already decided.

\section{Preparations are then density operators or joint probability distributions}\label{sec:preparations}
In quantum mechanics, the distributions of all the quantities $k\cdot X$ come from a single object, a density operator. In classical mechanics they come from a joint distribution of positions and momenta. We have assumed neither: a preparation was only a collection of distributions, one for each combination, with no relation required between them. One could therefore fear strange preparations, compatible with every measurement taken alone but with no global description.

This section shows that interactions exclude them. If a preparation is to give genuine probabilities now and after every sequence of operations, it must be a density operator on quantum degrees of freedom linked by interactions, and a joint distribution on the classical ones that are acted on, together with the classical ones that influence them. The density operator may in turn depend on the classical variables that drive it.

From now on, the coordinates are those of Theorem~\ref{thm:classification}, after the reversals, unless we say otherwise. \ix{comp}A \emph{quantum component} is a connected component of the graph on $\cQ$ in which two degrees of freedom are joined when some interaction involves both. Two quantum degrees of freedom driven by the same classical one are not joined for that reason.

\begin{theorem}[preparations]\label{thm:preparations}
Under the assumptions of Theorem~\ref{thm:classification}, let $\omega\in\cP$.
\begin{enumerate}
\item On a quantum component $K$, $\chi_\omega$ restricted to $K$ is $\tr(\rho D(k))$, where $\rho$ is a density operator, $D(k)=\ee^{\ii k\cdot\hat X}$ and $[\hat q_j,\hat p_j]=\ii\h_j$.
\item Let $\cC_0$ be the set of classical degrees of freedom that are acted on, or that influence a classical one that is acted on. The $X_j$, $j\in\cC_0$, have a joint probability distribution that reproduces the distribution of every linear combination of them, even if no interaction involves them all. They also have one together with each single combination $k'\cdot X$ of the other variables. If $\omega\in\cPt$, the distribution of $X_{\cC_0}$ has a density.
\item Let $K$ be a quantum component and $\cC_K$ the set of classical degrees of freedom involved in the interactions that act on $K$. On $\cC_K\cup K$, $\omega$ is given by a probability distribution of $X_{\cC_K}$ and, given $X_{\cC_K}$, a density operator on $K$.
\end{enumerate}
\end{theorem}
\emph{In the example.} If $1$ and $2$ are quantum and interact through $q_1+q_2$, they form one quantum component, and the pair is described by one density operator. If they are classical with $F_1=-\cos u$ and $F_2=0$, only $1$ is acted on. But $2$ influences it, so both belong to $\cC_0$ and have a joint distribution of $q_1,p_1,q_2,p_2$. If a classical $2$ drives a quantum $1$, part (iii) applies: there is a probability distribution of $(q_2,p_2)$ and, for almost every value of $(q_2,p_2)$, a density operator for $1$.

\emph{What the theorem does not say.} Nothing is said about the joint state of two distinct quantum components. No interaction links them, and the available operations are then too few to test their joint description. Section~\ref{sec:discussion} gives an example where it is not a density operator.

\paragraph{Why no other preparation is possible.}
The argument is the same for both laws: a hidden negative weight can be moved to a place where it becomes visible. Consider first a quantum component. The characteristic function of a smoothed preparation can be written as $\tr(\rho D(k))$, in the sense of Plancherel, with a Hilbert--Schmidt operator $\rho$ whose sign is not yet known. The kicks available on the component approach every unitary conjugation (Lemma~\ref{lem:unitaries}). This is the main step on the quantum side, and the later sections use it again: a kick has a cosine as its Hamiltonian, and finite sums of cosines converge strongly to every Hamiltonian of finite rank with smooth, rapidly decreasing vectors. If $\langle\psi|\rho|\psi\rangle$ were negative, one could exchange $\psi$ with a state far away along $q_1$; the probability of finding $q_1$ far away would then be negative. The smoothing is removed at the end, by a limit that keeps $\rho$ positive.

In the classical case, suppose that a small region of the space of positions and momenta had a negative weight. Area-preserving maps carry the corresponding region of each degree of freedom far away, and we then measure the sum of the positions. Only the simultaneous presence in all these regions gives so large a sum, so the weight of the region becomes, in the limit, the probability of an observable event. It is therefore nonnegative.

We can now use what is known of density operators and of joint distributions for these systems, although we assumed neither. This is what we need to study the uncertainty bound.

\section{When influence returns, an uncertainty bound tells the two laws apart}\label{sec:bound}
We now come to the question behind the title. The previous sections show that a degree of freedom on which some interaction acts obeys one of two laws, but they do not say how one could tell which. The best-known sign of quantum behavior is the uncertainty relation: the widths of position and momentum cannot both be small. Does such a bound reveal the quantum law?

Not by itself. Imagine a classical particle whose initial position and momentum are spread over some region of the plane $(q,p)$. As long as it undergoes only area-preserving maps, this region can be stretched or bent, but its area does not change. The two widths cannot both become small, and the particle has an uncertainty bound although nothing about it is quantum. To remove the spread, one must move it somewhere else, into another degree of freedom. This section shows that this is possible exactly when the influence of the particle can return to it.

\paragraph{How the bound is defined.}
We need a measure of spread that makes sense for every preparation. Standard deviations can be infinite, so we begin with a width that ignores a fixed fraction of the probability; standard deviations come at the end of the section. Fix $1/2<\alpha<1$. \ix{width}The \emph{overall width} $w_\alpha(Y)$ of a real random variable $Y$ is the infimum of the lengths of the open intervals $I$ with $P(Y\in I)>\alpha$. The condition $\alpha>1/2$ matters: for $\alpha\le1/2$ both widths of a quantum state can be arbitrarily small, for instance by superposing a state narrow in $q$ and a state narrow in $p$.

A single preparation tells us little, since its widths may be large merely because it was prepared carelessly. We therefore ask how far the operations can reduce them. \ix{b}Fix an initial preparation, and let
\begin{equation}\label{eq:bound}
 b_j(\alpha)=\inf\,w_\alpha(q_j)\,w_\alpha(p_j)
\end{equation}
over all preparations that finite sequences of operations reach from it. The operations are the maps in \Local\ and the interactions. We say that $j$ has a \emph{positive uncertainty bound} if $b_j(\alpha)>0$. In that case, no combination of interactions, however long, brings the product of the two widths below a certain positive value.

\paragraph{The criterion.}
The answer depends on the network of influences around $j$. If a directed cycle passes through $j$, what $j$ does to the others can come back to it. The classical bound is then zero, whereas the quantum bound is a fixed multiple of $\h_j$. If no cycle passes through $j$, a bound exists under both laws, for every initial preparation in $\cPt$, and its existence teaches us nothing.

In part (i) below, $\lambda_0^{-1}$ is the inverse function of $\lambda_0$, not $1/\lambda_0$.

\begin{theorem}[criterion]\label{thm:criterion}
Under the assumptions of Theorem~\ref{thm:classification}, let $j$ be acted on by at least one interaction.
\begin{enumerate}
\item If $j$ is quantum and lies on a directed cycle, then $b_j(\alpha)=\kappa_\alpha\h_j$, where
\begin{equation}\label{eq:kappa}
 \kappa_\alpha=4\lambda_0^{-1}\bigl((2\alpha-1)^2\bigr)\ \ge\ 2\pi(2\alpha-1)^2>0
\end{equation}
and $\lambda_0(c)$ is the largest eigenvalue of the kernel $\dfrac{\sin c(y-y')}{\pi(y-y')}$ on $[-1,1]$.
\item If $j$ is classical and lies on a directed cycle, then $b_j(\alpha)=0$.
\item If $j$ lies on no directed cycle, then $b_j(\alpha)>0$ under either law, for every initial preparation in $\cPt$.
\end{enumerate}
Parts \textup{(i)} and \textup{(ii)} hold for every initial preparation in $\cP$. They remain true if further operations are allowed, quadratic couplings and non-regular interactions included, as long as $\cP$ is stable under them and satisfies \Prob.
\end{theorem}
On a directed cycle, a positive bound is therefore equivalent to the quantum law, and its value gives the constant: $\h_j=b_j(\alpha)/\kappa_\alpha$. The value \eqref{eq:kappa} is a known property of quantum states; for instance $\kappa_{0.9}\approx4.62$.

\emph{In the example.} Let us return to the interaction of Section~\ref{sec:coexist} that involves $q_1+q_2$. In the classical case with $F_1=F_2=-\cos u$, each degree of freedom influences the other, and $b_1(\alpha)=0$. If the two are quantum with the same constant $\h$, each also influences the other, but $b_1(\alpha)=\kappa_\alpha\h$. Now remove the force on the second one, $F_2=0$, in the classical case. Then $2$ still influences $1$, but nothing comes back, and $b_1(\alpha)$ is positive for every initial preparation in $\cPt$. The first degree of freedom is as classical as before; only the return is missing.

\emph{What is surprising.} With a return, the classical bound is not merely lower than the quantum one: it is zero. The quantum bound is then the same for every initial preparation. Without a return, a classical bound is only the trace of the initial preparation, and changes with it. Neither the strength of the interactions nor the length of the cycle matters, and each interaction of the cycle may act one way only. For a quantum degree of freedom, a return is easy to recognize: it exists exactly when some interaction involves it together with another quantum one, because such an interaction acts on both.

\emph{What the theorem does not say.} The number $b_j(\alpha)$ is an infimum over sequences of any length. A finite number of trials can only bound it from above. If one of them brings the product of the widths below $\kappa_\alpha\h$, it excludes the quantum law with the constant $\h$; no finite number of them establishes that law. And before a positive bound can be taken as a sign of the quantum law, one must know that a return exists, and that it passes through regular interactions: quadratic couplings alone do not count (Section~\ref{sec:discussion}).

\paragraph{Why the classical bound vanishes.}
Let the cycle be $j\to i\to\dots\to j$. The idea is to record where $X_j$ is, and then to bring it back near the origin. It takes three steps, shown in Figure~\ref{fig:record} for two degrees of freedom.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{\arabic{enumi}.}}
\item \emph{Record.} Since $j$ influences $i$, the approximate value of $X_j$, position and momentum together, can be written into $X_i$. Each kick depends on one combination only, but products of kicks approach the motion generated by any smooth, compactly supported function of $X_j$ and $X_i$, as by a Hamiltonian, with one weight for its action on each of the two (Lemma~\ref{lem:classicalmaps}). To record, one takes a function that is linear in $X_i$ in a large disk. Under the classical law this can be done without changing $X_j$, except with small probability, even if the interaction acts on both. Divide the plane of $X_j$ into small squares and record only the center of the square that contains $X_j$. Inside a square the record is constant. The reaction on $X_j$ is given by the derivatives of the record, so it vanishes there; only the thin walls between squares are disturbed.
\item \emph{Relay.} The record is passed along the cycle, if other degrees of freedom are on it.
\item \emph{Recenter.} The last degree of freedom of the cycle influences $j$. It uses the record to subtract from $X_j$ its approximate value. What remains is the error of the record, which can be made as small as we wish.
\end{enumerate}
Each step preserves the total volume. There is no conflict with Gromov's non-squeezing theorem~\cite{Gromov}, because that theorem concerns the image of a whole ball. An overall width ignores a fraction $1-\alpha$ of the probability, and a standard deviation stays small if a very small part of the cloud remains at a bounded distance. The initial spread of $X_j$ has not been destroyed; it is now stored in the other degrees of freedom. Both ends of the cycle are needed. If $j$ influenced nothing, no record could be made. If nothing that holds the record influenced $j$, it could not be used.

\begin{figure}[htb]
\centering
\includegraphics{fig4}
\caption{\textbf{Under the classical law, both widths of $X_1$ can shrink because its spread is moved into $X_2$.} Simulation with $3000$ points, from independent round Gaussians of variance $s^2$; all panels have the same scale. Black points had $q_1>0$ at the start, orange points $q_1<0$; gray circles contain $90\%$ of the points. Middle: $X_1$ is recorded in $X_2$, enlarged, and does not change. Right: the record is used to recenter $X_1$, and $\Delta q_1\,\Delta p_1$ falls to $0.11\,s^2$. The kicks used are given in the script deposited with this paper.}\label{fig:record}
\end{figure}
In Figure~\ref{fig:record}, interactions with sine forces make a record enlarged about three times, then subtract it. The product of the two widths is divided by about nine; a larger enlargement gives a smaller product, and the infimum is $0$. The interactions are one-way for legibility, so that nothing reacts on $X_1$ in the first step. For this reason a harmonic coupling, which acts both ways, could not replace them, although the sine forces are almost linear near the origin: the linear map that they approach is not symplectic. When action and reaction are both present, the record by squares described above plays the same part; the theorem covers every directed cycle.

\paragraph{Why the quantum bound survives.}
The first step is what fails. That the interaction acts on $j$ is not enough to explain it, since a classical interaction may do so too. The difference lies in the form of the action. By \eqref{eq:quantum} it is no longer a derivative but a difference between two points, separated by a distance proportional to $\h_j$. Once the squares have an area small compared with $\h_j$, this difference compares distinct squares and does not vanish: a record that fine disturbs $X_j$. This is only a picture. The bound itself comes from Section~\ref{sec:preparations}: the preparation of $j$ is a density operator, and its two widths obey the inequality for quantum states. It remains to see that $\kappa_\alpha\h_j$ is actually approached. The difficulty is that the initial preparation may be far from any state of small widths, for instance very mixed. The other quantum degree of freedom then helps: the mixture of $j$ is transferred to it, and $j$ is left in a state as close as we wish to one of smallest widths. This is possible even if the other one is very mixed as well. It has infinitely many orthogonal states. Take finitely many states of the pair that carry almost all the probability. One can send them to products that all have the same factor for $j$ and differ only in the factor of the other; what happens to the remaining states hardly matters.

\paragraph{Why a bound remains without a return.}
A quantum $j$ keeps the bound of its density operator in any case. For a classical $j$, consider the degrees of freedom that influence it, directly or through others. Since nothing comes back, their motion does not depend on $X_j$. Once their initial values are given, $X_j$ simply undergoes an area-preserving map, as in the image at the beginning of this section. Suppose that two intervals contain $q_j$ and $p_j$, each with probability greater than $\alpha$. Their rectangle then contains $X_j$ with probability greater than $2\alpha-1>0$. If the initial preparation is in $\cPt$, then by Theorem~\ref{thm:preparations}(ii) $X_j$ and the degrees of freedom that influence it have a joint density at the start. So $X_j$ has a density for almost every value of the others, and on average these densities cannot be squeezed into an arbitrarily small area. So the area of the rectangle, which is the product of the two lengths, cannot be arbitrarily small.

\paragraph{Standard deviations.}
Uncertainty relations are more often written with standard deviations. The criterion remains the same, and the quantum value becomes the familiar $\h_j/2$. The price is that second moments must be finite. To guarantee the exact quantum value, we also ask that some interaction can keep them finite. Suppose therefore that all second moments of the initial preparation are finite. \ix{bsd}Let $b_j^{\sd}$ be the infimum of $\Delta q_j\,\Delta p_j$ over the reachable preparations for which $\langle q_j^2+p_j^2\rangle<\infty$. A quantum interaction whose potential is continuous but has no derivative can make the variance of the momentum infinite. The following condition excludes this for at least one duration.
\begin{description}
\item[\Mom] \ix{mom}For at least one $t\neq0$, $\Phi_{r,t}$ maps every preparation in $\cPt$ with finite second moments to one with finite second moments.
\end{description}
\begin{theorem}[standard deviations]\label{thm:sd}
Under the assumptions of Theorem~\ref{thm:classification}, let $j$ be acted on by at least one interaction, and let the second moments of the initial preparation be finite.
\begin{enumerate}
\item If $j$ is quantum, then $b_j^{\sd}\ge\h_j/2$. If moreover an interaction that satisfies \Mom\ involves $j$ and another quantum degree of freedom, then $b_j^{\sd}=\h_j/2$.
\item If $j$ is classical and lies on a directed cycle, then $b_j^{\sd}=0$.
\item If $j$ lies on no directed cycle and the initial preparation is a product of round Gaussians of variance $s^2$, with $s^2\ge\h_j/2$ when $j$ is quantum, then $b_j^{\sd}=s^2$ under either law.
\end{enumerate}
\end{theorem}
Hence, on a directed cycle, $b_j^{\sd}>0$ is equivalent to the quantum law, without condition \Mom. The exact value does need a condition: for one bounded continuous potential, $b_j^{\sd}$ is larger than $\h_j/2$ for some initial preparations, although influence returns (Proposition~\ref{prop:nomoments}). Part (iii) shows the opposite case at its clearest: without a return, and from a product of round Gaussians, the two laws give exactly the same number, the initial variance $s^2$.

The bound does not have to be known exactly. Trials alone bound it only from above, so a lower estimate must come from elsewhere; suppose that one is available. If $j$ lies on a directed cycle and $\abs{b_j^{\sd}-b}\le d<b$, its law is exactly quantum, and under the condition of Theorem~\ref{thm:sd}(i) its constant is $2b$ up to an error of at most $2d$.

\emph{How the proof differs.} The protocols are those described above; what must be checked is that second moments remain under control. In the classical case this is easy: the points that the walls disturb stay in a disk whose radius does not depend on the walls, so their contribution vanishes as the walls become thin. In the quantum case the potential $V_r$ need not be differentiable, and a protocol could end with infinite moments. We avoid this by applying many translated copies of the interaction, with translations drawn at random: together they act through an average of $V_r$. We then keep one good draw. Without a return, part (iii) follows from a property known as passivity: no area-preserving map, and no unitary, lowers $\langle q_j^2+p_j^2\rangle$ below its value in a round Gaussian. A translation and a dilation $(q_j,p_j)\mapsto(\lambda q_j,p_j/\lambda)$ make this sum equal to $2\Delta q_j\,\Delta p_j$, so the product cannot decrease either.

The criterion of this section requires a return of influence, and an infimum over long sequences. The next section presents two other tests, whose statements do not mention a return.

\section{Two other tests: joint distributions and Bell correlations}\label{sec:tests}
An uncertainty bound is one way to recognize the quantum law. It is not the only one. Quantum mechanics is also known for two other features: position and momentum may have no joint distribution, and two systems may violate a Bell inequality. Both can be examined here, and each needs a different situation.

\paragraph{Joint distributions.}
For a single degree of freedom, one may ask whether the distributions of all the combinations $aq_j+bp_j$ come from one joint distribution of $q_j$ and $p_j$. Under the classical law they always do. Under the quantum law the only candidate is the inverse Fourier transform of $k_j\mapsto\chi_\omega(k_j)$. This is the Wigner function, which can be negative. The following corollary says that some sequence of operations always makes it so, whatever the initial preparation in $\cPt$.
\begin{corollary}[joint distribution]\label{cor:joint}
Under the assumptions of Theorem~\ref{thm:classification}, let $j$ be acted on by at least one interaction.
\begin{enumerate}
\item If $j$ is classical, then after every finite sequence of operations $X_j$ has a joint distribution that reproduces the distribution of every $k\cdot X_j$.
\item If $j$ is quantum, then from every initial preparation in $\cPt$ some finite sequence leads to a preparation for which no such joint distribution exists. More precisely, the infimum over the reachable preparations of $W_j(0)$, the value at the origin of the Wigner function (the inverse Fourier transform of $\chi_\omega$ restricted to $k_j$), is $-1/(\pi\h_j)$.
\end{enumerate}
\end{corollary}
This test does not even require an interaction with another quantum degree of freedom: it is enough that $j$ be acted on. It also gives the constant, through the most negative value of the Wigner function at the origin.

\paragraph{Bell correlations.}
The second test concerns two degrees of freedom that share an interaction. On each of them we observe the sign of the position or the sign of the momentum, and we combine the four correlations as in the inequality of Clauser, Horne, Shimony and Holt. Each of the four pairs has a joint distribution; we do not suppose that the four signs have one together.
\begin{corollary}[Bell correlations]\label{cor:bell}
Under the assumptions of Theorem~\ref{thm:classification}, let some interaction involve both $i$ and $j$, $i\neq j$. Let $A,A'$ be the signs of $q_i,p_i$ and $B,B'$ those of $q_j,p_j$, with the value $+1$ at zero. The four joint distributions $(q_i,q_j)$, $(q_i,p_j)$, $(p_i,q_j)$, $(p_i,p_j)$ are determined by those of the $k\cdot X$. Let $\mathcal B=\langle AB\rangle+\langle AB'\rangle+\langle A'B\rangle-\langle A'B'\rangle$.
\begin{enumerate}
\item If $i$ and $j$ are classical, then $\abs{\mathcal B}\le2$ for every preparation.
\item If $i$ and $j$ are quantum, then from every initial preparation in $\cPt$ finite sequences of operations bring $\mathcal B$ arbitrarily close to $2\sqrt2$, and never beyond.
\end{enumerate}
\end{corollary}
The joint distributions exist by Theorem~\ref{thm:preparations}, and the distributions of all the combinations determine them. If one of the two is classical and the other quantum, $\abs{\mathcal B}\le2$ as well (Appendix~\ref{app:tests}). The value $2\sqrt2$ is approached even from a very mixed initial preparation, but it does not depend on the constant, so this test cannot measure $\h_j$.

\paragraph{Why the quantum values are reached.}
Classical variables have a joint distribution by Theorem~\ref{thm:preparations}, which settles the classical cases. In the quantum case every unitary is approached by finite sequences (Lemma~\ref{lem:uniform}). The mixture present at the start can therefore be moved wherever there is enough room for it. For the first test, one moves it into odd wave functions. Indeed $\pi\h_jW_j(0)$ is the mean value of the parity $q_j\mapsto-q_j$, which is $-1$ for them. For the second, one moves it into the states for which the Bell operator is close to $2\sqrt2$; there are infinitely many orthogonal ones (Appendix~\ref{app:tests}), so any mixture fits. When every unitary is available, that such extreme values are approached from every density operator follows from a theorem of Dirr and vom Ende~\cite[Theorem~3.10]{DirrVomEnde}.

\paragraph{The three tests compared.}
Table~\ref{tab:tests} compares these two tests with the uncertainty bound of Section~\ref{sec:bound}. They answer the same question in different situations. If one can act on a single degree of freedom only, the first is available. The uncertainty bound asks more of the system, a return of influence, but only two widths have to be measured in each preparation.
\begin{table}[htb]
\caption{\textbf{Three ways to read the law: each needs a different situation, and two of them give the constant.} Infima and suprema are over the preparations that finite sequences of operations reach.}\label{tab:tests}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{1.95cm}>{\raggedright\arraybackslash}p{2.75cm}l@{}}
\toprule
Test & Enough that & Classical law & Quantum law & Gives $\h_j$\\\midrule
Joint distribution of $q_j$ and $p_j$ (Cor.~\ref{cor:joint}) & $j$ is acted on & always exists & lost after some sequence; $\inf W_j(0)=-1/(\pi\h_j)$ & yes\\\addlinespace
Bell combination $\mathcal B$ (Cor.~\ref{cor:bell}) & an interaction involves $i$ and $j$, both of the same kind & $\abs{\mathcal B}\le2$ & $\sup\mathcal B=2\sqrt2$ & no\\\addlinespace
Uncertainty bound $b_j(\alpha)$ (Thm.~\ref{thm:criterion}) & $j$ lies on a directed cycle & $0$ & $\kappa_\alpha\h_j$ & yes\\
\bottomrule
\end{tabular}

\smallskip
The quantum entries of the first two rows hold for every initial preparation in $\cPt$. All other entries hold for every initial preparation in $\cP$.
\end{table}

All three tests rely on regular interactions. A system may also evolve in other ways, and we must check that these do not escape the two laws.

\section{Once the law is fixed, further evolutions obey it}\label{sec:evolutions}
Regular interactions are not the only evolutions that one meets. A coupling such as $(q_1-q_2)^2$ is not regular, and an evolution may depend on several combinations at once. Could one of these obey a third law?

This section shows that it could not, as long as it stays inside a quantum component, or inside a set of classical degrees of freedom each acted on from within the set: there the law is already fixed by regular interactions. We begin with linear maps, then consider arbitrary evolutions.

\paragraph{Linear maps.}
A linear map of the variables, such as the one produced by a quadratic coupling, must be compatible with the constants. In quantum mechanics it must preserve the commutators. Here this is a conclusion, up to one overall sign.
\begin{proposition}[linear maps]\label{thm:linear}
Under the assumptions of Theorem~\ref{thm:classification}, let $K$ be a quantum component and $M$ an invertible linear map such that $X_K\mapsto MX_K$ and its inverse, which leave the other variables unchanged, are allowed operations. Set $\sigma_\h(k,L)=\sum_{j\in K}\h_j\,k_j\wedge L_j$. Then $\sigma_\h(M^{\mathsf T}k,M^{\mathsf T}L)=\pm\sigma_\h(k,L)$, with one sign for all $k,L$.
\end{proposition}
If all the constants of $K$ are equal, this says that $M$ is symplectic, or becomes so after all momenta are reversed. If they differ, the form that is preserved is weighted by the constants. The reason is again the theorem on profiles: the kicks already available and those obtained from them by $M$ can be added, and two sines add up to an allowed profile only if they are equal or opposite.

\paragraph{Arbitrary evolutions.}
We now drop every assumption on the form of the evolution. We keep only three general properties: it is reversible and continuous in time, it respects mixtures, and it preserves the norm. For a set $I$ of degrees of freedom, let $\cPt(I)$ be the set of preparations of $I$ alone, the others being ignored, whose characteristic function is square-integrable on $\R^{2I}$.
\begin{theorem}[other evolutions]\label{thm:evolutions}
Under the assumptions of Theorem~\ref{thm:classification}, let $(T_t)_{t\in\R}$ be a one-parameter group of transformations of $\cPt(I)$ that respects probabilistic mixtures and preserves the $L^2$ norm of the characteristic function on $\R^{2I}$, with characteristic functions continuous in $t$.
\begin{enumerate}
\item If $I$ is a quantum component, then $T_t\rho=\ee^{-\ii t\hat H}\rho\,\ee^{\ii t\hat H}$ for a self-adjoint $\hat H$, unique up to an additive constant.
\item If $I$ consists of classical degrees of freedom, each acted on by a regular interaction that involves only degrees of freedom in $I$, then for each $t$, $T_t$ is composition with a volume-preserving bijection of $\R^{2I}$, defined up to null sets.
\item Let $I$ be as in \textup{(i)} or \textup{(ii)}, and let an interaction involve only degrees of freedom in $I$ and satisfy \Int, \Mix\ and \Norm, but not necessarily \Reg. Up to a constant force, it acts on $\cPt$ through a real potential $V(Q_r)$ in case \textup{(i)}, and through forces $F_{rj}(Q_r)$ in case \textup{(ii)}, where $V$ and $F_{rj}$ are only measurable.
\end{enumerate}
\end{theorem}
Part (i) is the Schr\"odinger equation in integrated form, with a Hamiltonian that may couple all the variables of the component in any way. Part (ii) is its classical counterpart. There the bijection preserves the volume; it need not be Hamiltonian. Part (iii) removes the condition of regularity from interactions through one combination, and gives them the same form as in Theorem~\ref{thm:classification}.

\emph{In the example.} Two quantum degrees of freedom with equal constants interact through $q_1+q_2$. If we now add a coupling through $q_1-q_2$ that is not regular, and if this coupling satisfies \Int, \Mix\ and \Norm, it can only act as a quantum evolution whose potential is a function of $q_1-q_2$, up to a constant force.

\paragraph{Why the new evolutions must follow.}
The regular interactions already present supply enough preparations to test the new evolution. In case (i) they can bring the largest component of a mixture to any chosen pure state and send all the others to infinity. In the limit, taken in the weak sense, only a multiple of the pure state remains, because the rest of the probability escapes. The new evolution preserves the norm, so it extends to these limits, and positivity can be tested there. It then maps pure states to pure states and preserves transition probabilities, and Wigner's theorem applies. In case (ii) the same is done with densities restricted to boxes. The new evolution is then an order isomorphism of $L^2$ that preserves the norm and the total mass, hence a composition with a volume-preserving map.

The law of a system is thus fixed as soon as enough regular interactions act on it. What remains free is the value of the constants.

\section{Conservation of momentum imposes a common constant}\label{sec:momentum}
In nature there is, as far as we know, a single Planck constant. Theorem~\ref{thm:classification} does not explain this: it gives each quantum degree of freedom its own $\h_j$, and different values can coexist without any contradiction. Something else must make them equal. We show here that conservation of momentum is enough.

The reason can be seen on two particles that interact through the difference of their positions. Suppose that they are quantum, with a sinusoidal potential of unit wave number. Once averaged over translations, the momentum of the first changes by multiples of $\h_1$, and that of the second by the opposite multiples of $\h_2$. The two changes compensate each other only if $\h_1=\h_2$. The corollary makes this precise for every regular interaction, and treats the classical and mixed cases as well.

\begin{corollary}\label{cor:momentum}
Under the assumptions of Theorem~\ref{thm:classification}, let a regular interaction involve $q_1-q_2$. It preserves the distribution of $p_1+p_2$, for every preparation in $\cPt$ and every $t$, if and only if one of the following holds:
\begin{enumerate}
\item both degrees of freedom are classical, and the forces on them, constant forces included, are opposite;
\item both are quantum, their constants are equal, signs before the reversals of Theorem~\ref{thm:classification} included, and the added constant forces are opposite.
\end{enumerate}
It never does when one is quantum and the other classical.
\end{corollary}
Consequently, suppose that every interaction is the conjugate, by a map in \Local, of one that involves two degrees of freedom through $q_i-q_j$ and preserves their total momentum. Then each connected component of the interaction graph with at least one edge is either classical, with equal and opposite forces in the interactions through $q_i-q_j$, or quantum, with a single constant. Indeed the conjugates involve the same degrees of freedom, so they add no edge, and kind and constant belong to the degrees of freedom. No cycle has to be assumed.

\emph{The mixed case.} A quantum and a classical particle with a regular interaction through $q_1-q_2$ never conserve their total momentum. By Corollary~\ref{cor:cycle}, the interaction acts on the quantum one alone: up to a constant force, the classical one does not recoil.

\paragraph{Why the constants must agree.}
The distribution of $p_1+p_2$ is conserved exactly when $\theta_r(u,(-s,s))=0$ for all $u,s$. Indeed the combination $s(p_1+p_2)$ has $k_1=k_2=(0,s)$, and $q_1-q_2$ has $\ell_1=(1,0)$ and $\ell_2=(-1,0)$, so $x=(-s,s)$. In the quantum case this says that $V_r(u+sb)-V_r(u-sb)$ is constant in $u$, with $2b$ the difference of the signed constants; a regular $V_r$ is not affine, so $b=0$. In general, an interaction through $q_1-q_2$ between two quantum degrees of freedom conserves $p_1/\h_1+p_2/\h_2$, up to constant forces: the ratio of the recoils is the ratio of the constants.

An ordinary spring also links constants: a coupling that is symplectic in the usual sense only links quantum degrees of freedom with equal constants (Appendix~\ref{app:evolutions}).

The second situation that leads to a single constant is that of a field, where linear evolutions mix all the variables.

\section{One regular interaction gives a field a single constant}\label{sec:fields}
The question whether a field must be quantized when it interacts with quantum matter is an old one. DeWitt argued that uncertainty extends from one system to all those with which it interacts (Section~\ref{sec:related}). We can now examine a precise version of this argument, for noiseless interactions.

A field has infinitely many degrees of freedom, but any experiment involves finitely many of them, and to these the previous sections apply. What changes is the role of linear evolutions. They mix the variables of the field, and this mixing carries the law and the constant from one part of the field to every other. Free propagation alone would not be enough, since it moves each normal mode separately and links it to no other: we ask below for all the quadratic evolutions, one for each test function. This is a strong requirement.

\paragraph{The setting.}
We follow the same plan as in Section~\ref{sec:setting}. A test function $f$ plays the part of the vector $k$, and the form $\sigma$ that of $k\wedge L$.
\ix{V}Let $\cV$ be a real vector space of \emph{test functions}, of dimension at least two and infinite for a field, with a non-degenerate alternating form $\sigma$. To each $f\in\cV$ corresponds the smeared field $\phi(f)$, linear in $f$. The characteristic function of a preparation is $\chi_\omega(f)=\langle\ee^{\ii\phi(f)}\rangle_\omega$. Finite-dimensional subspaces $E\subset\cV$ on which $\sigma$ is non-degenerate replace the space $\R^{2N}$. 

The example to keep in mind is a scalar field $\varphi(x)$ with momentum $\pi(x)$, at one time. A test function is a pair $f=(a,b)$ of functions on space, and
\[
 \phi(f)=\int(a\varphi+b\pi)\,\dd x,\qquad \sigma(f,f')=\int(ab'-ba')\,\dd x .
\]
The pair $f=(a,0)$, $h=(0,b)$ with $\int ab=1$ gives a local average of the field and one of its momentum, with $\sigma(f,h)=1$: they play the parts of $q$ and $p$. The quadratic evolution $\tau_{f,s}$ below is generated by $\frac12\phi(f)^2$ during a time $s$. An interaction through $\phi(f_0)$ is, for instance, one with the potential $\cos\phi(f_0)$.

The set $\cP$ is stable under probabilistic mixtures and under the operations below, and
\begin{description}
\item[\Prob] on each $E$, $\chi_\omega$ is continuous, and each $\phi(f)$ has a probability distribution;
\item[\Field] \ix{field}linear sources $\chi(h)\mapsto\ee^{\ii\sigma(h,f)}\chi(h)$ and quadratic evolutions $\chi\mapsto\chi\circ\tau_{f,s}$, $\tau_{f,s}h=h+s\,\sigma(h,f)f$, are available for all $f\in\cV$ and $s\in\R$;
\item[\Int] there is at least one interaction. It involves a single $\phi(f_0)$, $f_0\neq0$, is a group in $t\in\R$ with characteristic functions continuous in $t$, and commutes with every sequence of sources and quadratic evolutions that leaves $\phi(f_0)$ unchanged;
\item[\Mix, \Norm, \Reg] it respects probabilistic mixtures and, on every $E\ni f_0$, preserves $\int_E\abs{\chi_\omega}^2$ when this is finite and is regular.
\end{description}
A pair of test functions with $\sigma(f,h)=1$ is the analogue of a position and its momentum. For $\sigma(f,h)=1$, let $b(\alpha)$ and $b^{\sd}$ be the infima, over the reachable preparations, of $w_\alpha(\phi(f))\,w_\alpha(\phi(h))$ and of $\Delta\phi(f)\,\Delta\phi(h)$, the second over those for which both second moments are finite. They do not depend on the pair, because the quadratic evolutions carry every such pair to every other (Lemma~\ref{lem:transvections}).

\paragraph{One interaction is enough.}
For a system of particles, each degree of freedom had its own constant. For a field with these evolutions, a single regular interaction, through a single test function, fixes the law of the whole field.
\begin{theorem}[one constant for a field]\label{thm:field}
Under these assumptions:
\begin{enumerate}
\item There is one number $\h\ge0$, the same for all test functions and all regular interactions, such that every regular interaction acts, up to a constant source, as a potential $V(\phi(f_0))$: in the classical theory if $\h=0$, and in the quantum theory with $[\phi(f),\phi(h)]=\ii\h\,\sigma(f,h)$ if $\h>0$. The action is described on every $E\ni f_0$, for the preparations with $\int_E\abs{\chi_\omega}^2<\infty$; if $\h>0$ these are all the preparations.
\item If $\dim\cV\ge4$, then $b(\alpha)=\kappa_\alpha\h$ for every initial preparation.
\item If $\dim\cV\ge4$ and the second moments of the initial preparation are finite, then $b^{\sd}>0$ if and only if $\h>0$. If moreover some interaction, through $\phi(f_0)$, preserves for some $E\ni f_0$ with $\dim E\ge4$ and some $t\neq0$ the finiteness of the second moments of all $\phi(f)$, $f\in E$, then $b^{\sd}=\h/2$.
\end{enumerate}
\end{theorem}
In part (ii) no condition on a return of influence appears. The quadratic evolutions provide it: they turn an interaction through one test function into one that involves two pairs at once. There is no contradiction with Section~\ref{sec:main}, where quadratic couplings alone did not provide a return: here they carry a regular interaction to other variables, and it is this interaction that provides the influences.

\emph{Why a single constant.} The law is determined on finitely many modes. On each $E$ the field is a system of degrees of freedom, and the quadratic evolutions turn one interaction into interactions that involve any chosen test function. All these interactions are copies of the first, so they carry the same constant.

\paragraph{From matter to field.}
The next theorem is closer to DeWitt's question. Matter and field are now two separate systems, and quadratic evolutions are available within each. All that links them is one mixed evolution, for one fixed duration. The interaction itself may concern matter alone. For instance, let matter be one oscillator of position $q$. The mixed evolution generated by $\frac12(q+\phi(f_{\mathrm f}))^2$ contains the coupling $q\,\phi(f_{\mathrm f})$ of the oscillator to the field.

Two requirements must be kept apart. The \emph{operations} that are available are few: the sources, the quadratic evolutions of each part, and one mixed evolution. The \emph{symmetry} of the interaction is asked in full: it depends on $\phi(f_0)$ alone, so it commutes with every sequence of sources and quadratic evolutions that leaves $\phi(f_0)$ unchanged, even with those that are not available.
\begin{theorem}[matter imposes its constant]\label{thm:particle}
Let $\cV=\cV_{\mathrm m}\oplus\cV_{\mathrm f}$ with $\sigma(\cV_{\mathrm m},\cV_{\mathrm f})=0$ and both parts nonzero, for matter and field. Keep the assumptions above, but among the quadratic evolutions require only those of $\cV_{\mathrm m}$, those of $\cV_{\mathrm f}$, and one mixed evolution $\tau_{f,s_0}$ with $s_0\neq0$ fixed and $f=f_{\mathrm m}+f_{\mathrm f}$, both components nonzero. The condition in \Int\ still concerns all sequences of sources and quadratic evolutions of $\cV$ that leave $\phi(f_0)$ unchanged, available or not. The interaction may involve matter only. Then all the quadratic evolutions of $\cV$ are generated, and Theorem~\ref{thm:field} holds on $\cV$. In particular, if one pair of matter variables has $b(\alpha)>0$ over all sequences, mixed ones included, then the whole field is quantum, with constant $b(\alpha)/\kappa_\alpha$.
\end{theorem}
The bound of a single pair of matter variables, over all sequences of operations, is therefore enough to conclude that the field is quantum, and with which constant. The proof is short: moving the one mixed evolution around with those of each part generates all the others. For instance, conjugating $\tau_{f,s_0}$ by the evolutions of the two parts replaces $f_{\mathrm m}$ and $f_{\mathrm f}$ by any other nonzero test functions of matter and of field. One sign of $s_0$ is enough (Lemma~\ref{lem:transvections}).

\paragraph{States and evolutions.}
The results of Sections~\ref{sec:preparations} and~\ref{sec:evolutions} have their counterpart for fields. In the next two statements, \emph{regular} has its usual meaning for the Weyl algebra, which is unrelated to regular interactions: the characteristic function is continuous along each line, so that the operators $\phi(f)$ exist.
\begin{corollary}[states of the field]\label{cor:fieldstates}
If $\h>0$, every preparation is a regular state of the Weyl algebra of $(\cV,\h\sigma)$. If $\h=0$, every preparation is a classical random field, with a joint distribution of all the $\phi(f)$.
\end{corollary}
\begin{proposition}[evolutions of the field]\label{prop:fieldevolutions}
Let $\h>0$ and let $\pi$ be an irreducible regular representation. Let $(T_t)$ be a one-parameter group of bijections of the set of density operators of $\pi$ that respects probabilistic mixtures, with $t\mapsto\tr(T_t(\rho)A)$ continuous for every $\rho$ and every bounded $A$. Then $T_t\rho=\ee^{-\ii tH}\rho\,\ee^{\ii tH}$ for a self-adjoint $H$, unique up to an additive constant.
\end{proposition}

\noindent\emph{What is not covered.} Everything above is noiseless. With noise, a quantum charge and a classical field can coexist. A short quadratic evolution along an extended test function links distant points at once; whether local operations, in causal order, suffice is open. Pointlike interactions, fermions and nonlinear gauge fields are outside this framework.

\section{What each assumption excludes, and what remains open}\label{sec:discussion}
We have reached two conclusions: only two laws are possible, and an uncertainty bound tells them apart when influence returns. How much do they depend on what we assumed? We now go back to the assumptions one by one. For most of them an example shows that the conclusion fails without them; for two, we do not know.

Table~\ref{tab:assumptions} says what is known when an assumption, or two of them together, are dropped. The first four rows show what is lost without genuine probabilities, without mixtures, with a hidden constant, or with noise. The fifth shows why an interaction has to involve a single combination. The next two contain what we do not know. The last is not an assumption about the interactions, but the condition under which the bound tells the laws apart.
\begin{table}[htb]
\caption{\textbf{Most assumptions cannot simply be dropped; two questions are open.} Left: what is removed. Right: an example in which the conclusion then fails, or what is known without it.}\label{tab:assumptions}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{9.6cm}@{}}
\toprule
Assumption & Without it\\\midrule
\Prob & A third profile becomes possible, such as the average of two sines in Figure~\ref{fig:profiles}, which gives a negative weight.\\\addlinespace
\Mix & $p\mapsto p+t(1+\abs{\langle\ee^{\ii q}\rangle}^2)\sin q$ is reversible, preserves the volume and gives genuine probabilities, but obeys neither law (see below).\\\addlinespace
\Norm & Each system may carry its own hidden value of $\h$, drawn at the start and conserved. Two preparations that no measurement distinguishes at first then evolve differently, which \Norm\ forbids (Appendix~\ref{app:complements}).\\\addlinespace
\Norm\ and reversibility ($t<0$ in \Int) & A classical model with Gaussian noise keeps an uncertainty bound although influence returns (Proposition~\ref{prop:noise}).\\\addlinespace
Single combination, with its invariance, in \Int & The classical flow of the Hamiltonian $\cos(q)\ee^{-p^2}$ is reversible, but has the form of neither case of Theorem~\ref{thm:classification} (see below).\\\addlinespace
All of $\SL(2,\R)$ in \Local & Open. The proof uses the whole group to obtain all nearby wave vectors.\\\addlinespace
\Reg & The maps in \Local\ alone cannot tell the laws apart: some interaction is needed. Whether irregular interactions alone leave the same two laws is open. Theorem~\ref{thm:evolutions} covers an irregular interaction that stays inside a quantum component, or inside a set of classical degrees of freedom each acted on from within the set by regular ones.\\\addlinespace
A return of influence & If $j$ is acted on, $b_j(\alpha)>0$ under both laws, for every initial preparation in $\cPt$ (Theorem~\ref{thm:criterion}(iii)).\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Two examples of the table.} In the row \Mix, the factor $A=1+\abs{\langle\ee^{\ii q}\rangle}^2$ depends on the preparation. The map does not change the distribution of $q$, so $A$ is conserved, and for a given preparation the evolution is an ordinary classical one, with inverse $-t$. It does not respect mixtures. Take two Gaussians of variance $v$ in $q$ and in $p$, centered at $(\pi/2,0)$ and $(-\pi/2,0)$: each has $A=1+\ee^{-v}$, but their equal mixture has $A=1$. Afterwards $\langle p^2\rangle=v+t^2A^2(1+\ee^{-2v})/2$, so mixing before or after the evolution gives different results. In the row \Int, a flow that involved a single combination, with the invariance required there, would commute with the translations along some direction $d\neq0$. The second derivative of the Hamiltonian at the origin would then vanish on $d$; but it is diagonal, with entries $-1$ and $-2$.

\paragraph{Quadratic couplings alone.} It may seem surprising that a quadratic coupling, although it acts both ways, does not count as a return of influence. The reason is that such couplings can move spread around, but cannot make a round classical cloud tighter. The bound then stays positive under both laws, and does not distinguish them. Two classical degrees of freedom coupled by symplectic linear maps only, from a round Gaussian of variance $s^2$, keep $\Delta q_1\,\Delta p_1\ge s^2$, although the motion of each depends on the other: the first two rows $v_1,v_2$ of a symplectic matrix satisfy $\abs{v_1}\abs{v_2}\ge1$. For any classical preparation with a joint density, the overall widths keep a positive bound as well. Indeed the parallelogram built on $v_1$ and $v_2$ has area at least $1$. If $q_1$ and $p_1$ lie in intervals $I$ and $J$ after the map, the initial point therefore lies in a set whose sections parallel to the plane of $v_1$ and $v_2$ have area at most $\abs I\abs J$. When $\abs I\abs J\to0$, the probability of such a set tends to $0$ uniformly in the map. The situation changes as soon as one regular interaction acts on one of the two: combined with a coupling that neither preserves nor exchanges their planes, and with its inverse, it provides a return, and the classical bound $b_j(\alpha)$ is zero (Appendix~\ref{app:bound}).

\paragraph{Preparations.} Our results differ in what they ask of the initial preparation. Square integrability is needed to describe how an interaction acts, and for Theorem~\ref{thm:criterion}(iii). It is not needed for parts (i) and (ii). A joint description of the initial preparation is not an assumption: it is proved where it is used (Theorem~\ref{thm:preparations}). It can fail for two distinct quantum components: $\frac12(\rho+\rho^\Gamma)$, with $\rho$ pure of Schmidt rank $2$ and $\rho^\Gamma$ its partial transpose, which reverses the momenta of the second component, gives a density operator on each component and probabilities for all linear combinations, but is not itself a density operator. Indeed, if $\rho$ is the projector on $r\,a\otimes b+s\,c\otimes d$, with orthonormal pairs $a,c$ and $b,d$, $r,s>0$ and $r^2+s^2=1$, then the vector $s\,a\otimes\bar d-r\,c\otimes\bar b$ gives the value $-r^2s^2$.

\paragraph{Open questions.} Several questions remain. Is the whole of $\SL(2,\R)$ needed? Do irregular interactions alone, or one that links a quantum component to other degrees of freedom, leave only the same two laws? Condition \Mom\ cannot simply be dropped (Proposition~\ref{prop:nomoments}), but for which potentials is $b_j^{\sd}=\h_j/2$? Interactions whose phase function is a polynomial of degree two or three in $u$, as for potentials of degree three and four, are not regular. They give the same two laws, at least for one degree of freedom (Proposition~\ref{prop:polynomial}); what about higher degrees? For fields, do local operations in causal order suffice? The question is delicate, since not every operation that seems local respects causality: Sorkin~\cite{Sorkin} shows that ideal measurements of most observables of a region would transmit signals faster than light.

\subsection{The answer}\label{sec:answer}
Having an uncertainty bound is not in itself quantum; keeping it when influence returns is. More precisely, under the assumptions of Theorem~\ref{thm:classification}, a degree of freedom that is acted on obeys one of two laws, classical or quantum. Neither law is assumed: under these assumptions, they are all that remains once probabilities must be genuine. An uncertainty bound tells them apart exactly when influence can return to this degree of freedom through regular interactions. The classical bound is then zero, and the quantum bound is a fixed multiple of $\h_j$. Otherwise both laws leave a positive bound, apart from singular preparations. We have not found this criterion in the literature.

What does this say about the field of the opening question? An uncertainty bound on matter is not enough by itself to conclude that the field is quantum. It is enough if the bound persists under all sequences of operations, under all the assumptions of Theorem~\ref{thm:particle}: at least one regular interaction is present, interactions are noiseless, linear sources and all the quadratic evolutions of matter and of field are available, and one more evolution mixes the two. With noise, or if only local operations in causal order are allowed, we do not have this conclusion.

\subsection{Relation to earlier work}\label{sec:related}
\paragraph{Two structures.}
If a Lie bracket is assumed, the alternative between classical and quantum is known, under various further assumptions. Mehta~\cite{Mehta} shows that, among brackets obtained by applying a function to the Poisson operator, only a scaled sine gives a Lie bracket; the Poisson bracket is its limit. Arveson~\cite[Theorem~2.11]{Arveson} proves that a Lie bracket on polynomials that is invariant under the affine symplectic maps is a multiple of the Poisson bracket or of a Moyal bracket, whose parameter may be complex. An imaginary parameter turns the sine into a hyperbolic sine, which is real as well; Tzanakis and Dimakis~\cite[Appendix]{TzanakisDimakis} give a short proof that includes it. Caro and Salcedo~\cite[Appendix~A]{CaroSalcedo}, for a system made of two parts, solve the equation given by the Jacobi identity in any number of variables, and find a linear function or a sine of their sum, with the same remark on the parameter. Here no bracket is assumed. Positivity of probabilities replaces the Jacobi identity; it also bounds the growth, which excludes the hyperbolic sine.

Pl\'avala and Kleinmann~\cite{PlavalaKleinmann} study brackets whose coefficients are free, and ask for operational postulates which exclude their toy model. Huber and Kleinmann~\cite{HuberKleinmann} start from a given quantum state. For generalized Moyal brackets, whose first term is the Poisson bracket, and a known $\h$, they show that nonnegative marginals force the Moyal bracket if the theory contains a certain superposition of three eigenstates of the oscillator and all odd powers of $q$ as potentials, and force its first coefficient if it contains the first excited state. We assume neither a state, nor a bracket, nor $\h$, and both laws remain. For polynomial forces, their bounds on the first coefficient~\cite[Eqs.~(9) and~(10)]{HuberKleinmann} are the closest precedent of Proposition~\ref{prop:polynomial}.

Jiang, Terno and Dahlsten~\cite[Theorem~4]{JiangTernoDahlsten} derive an evolution equation from phase-space symmetries, conservation of the scalar product, and requirements on stationary states, among them a condition of mutual independence and linear dependence of the evolution on them. In Lemma~\ref{lem:phase} linearity comes from mixtures and from conservation of the norm.

Other works derive quantum theory from requirements on states and measurements, and there too classical theory is the only alternative. Hardy~\cite{Hardy} obtains quantum theory from five axioms, and classical probability theory if continuity is dropped from the fifth. Masanes and M\"uller~\cite{MasanesMuller} show that these are the only two general probabilistic theories that satisfy their five requirements. Their systems have finitely many, or for Hardy countably many, distinguishable states. Here the variables are continuous, and we start from the way in which systems interact.

\paragraph{Mixed systems and several constants.}
That a quantum system cannot act on a classical one without noise is known in several frameworks. Salcedo~\cite[Section~2]{SalcedoMixing} proves it for evolutions that are automorphisms of an algebra of observables. Dammeier and Werner~\cite[Section~5.4]{DammeierWerner} prove it for reversible evolutions of hybrid systems that are completely positive, Galley, Giacomini and Selby~\cite[Theorem~1]{GalleyGiacominiSelby} for finite-dimensional general probabilistic theories, and Gallagher~\cite[Theorem~22]{Gallagher} for reversible evolutions that are affine on mixtures of classical--quantum states. Camalet~\cite{Camalet} obtains it for hybrids with classical trajectories, under a condition of no signaling. Caro and Salcedo~\cite[Theorem~1]{CaroSalcedo} show that, for two parts described by positions and momenta, no Lie bracket on all the observables agrees with the classical one whenever one argument belongs to the first part, and with the quantum one whenever one argument belongs to the second. With noise such an action is possible: Di\'osi~\cite{DiosiHybrid} derives the Markovian equations, and Oppenheim et al.~\cite{OppenheimEtAl} prove a trade-off~\cite[Eq.~(23)]{OppenheimEtAl}: for a given back-reaction, less decoherence of the quantum system requires more diffusion of the classical one. A hybrid model based on van Hove's representation~\cite{ReginattoEtAl} is reversible. Its authors say that it escapes the theorems on general probabilistic theories and on algebras of observables, because it does not satisfy some of their assumptions~\cite[Section~4.2]{ReginattoEtAl}. There the statistics of the classical particle requires the state of the whole hybrid system~\cite[Section~4.1]{ReginattoEtAl}. When this state is a wave function, its classical part has a phase. Because of it, two preparations with the same distributions for all single combinations might evolve differently, which property \Same\ of Proposition~\ref{prop:same} forbids. We do not settle whether they can.

Sahoo~\cite{Sahoo} derives a single constant by requiring that the products of a composite system restrict to those of its parts. Under axioms on composition, Kapustin~\cite[Theorem~3.1]{Kapustin} finds three cases, one commutative and two with a constant common to all systems; his theorem reinterprets a result of Grgin and Petersen~\cite{GrginPetersen}. Di\'osi~\cite{DiosiTwo} finds that a symmetrized bracket with two constants loses positivity, and restores it with noise. In Theorem~\ref{thm:classification} two constants remain compatible with reversible evolution, at the price of unequal recoils. Fischbach, Greene and Hughes~\cite{FischbachGreeneHughes} relate several constants to a loss of conservation laws, and Battaglia~\cite{Battaglia} keeps constants of the motion by a generalized center of mass. This is close to the weighted momentum of Section~\ref{sec:momentum}. For closed, autonomous hybrid dynamics made of local steps and of classical control of the quantum system, Feng, Marletto and Vedral~\cite[Theorem~1]{FengMarlettoVedral} show that, if an additive quantity is conserved, the mean value of its part in each sector does not change.

\paragraph{Preparations.}
The characterization of quantum states by the twisted positivity of their characteristic function is due to Kastler~\cite{Kastler} and to Loupias and Miracle-Sole~\cite{LoupiasMiracleSole} (see~\cite[Theorem~7]{DiasPrata}); its hybrid form is~\cite[Theorem~4]{DammeierWerner}. Theorem~\ref{thm:preparations} derives this positivity from the distributions of single linear combinations. Salcedo~\cite{Salcedo} requires that a hybrid evolution depend only on the state, not on the way in which it was mixed, and shows that two hybrid models fail to do so. The property \Same\ of Proposition~\ref{prop:same} is close to this requirement.

\paragraph{The bound.}
DeWitt~\cite[pp.~132--133]{DeWittGeometry} argued that the uncertainty principle, ``when once inserted into physics at any point, immediately extends itself by induction to all of physics''. Albers, Kiefer and Reginatto~\cite[Section~V]{AlbersKieferReginatto} object that this argument transfers an uncertainty relation, not a quantum structure. Marletto and Vedral~\cite{MarlettoVedral} show for two coupled oscillators that if one is quantum the other must be, with a Hamiltonian and a unitary evolution assumed. Bartlett, Rudolph and Spekkens~\cite{BartlettRudolphSpekkens} show the converse side: classical mechanics with an uncertainty relation and maximal entropy imposed on what is known reproduces Gaussian quantum mechanics, where Hamiltonians are quadratic. Theorem~\ref{thm:criterion} gives a condition under which a bound does determine the law: the influence of the degree of freedom must return to it.

The value of $\kappa_\alpha$ follows from Landau and Pollak~\cite[Theorem~2]{LandauPollak}. It is stated in this form by Lin, Li, Wang and Wu~\cite[Eqs.~(9) and~(10)]{LinLiWangWu}; the absence of a bound for $\alpha\le1/2$ is in Busch, Heinonen and Lahti~\cite{BuschHeinonenLahti}. For a classical density on at least two degrees of freedom, and sufficiently rich Hamiltonian evolutions of all of them together, arbitrarily small widths of one can be deduced from approximation theorems for volume-preserving and Hamiltonian maps: Katok~\cite[Section~3, Basic Lemma]{Katok}, Berger and Turaev~\cite{BergerTuraev}, and Kazandjian, Pozzoli and Sigalotti~\cite[Theorem~3]{KazandjianPozzoliSigalotti}, who describe the closure of the orbit of a density. The protocol of Appendix~\ref{app:bound} is explicit, and applies to a return made of one-way influences.

\paragraph{Tests and other evolutions.}
Negative values of the Wigner function are a familiar sign of nonclassicality. That every state of one mode can be made negative by a unitary was argued by Denis, Davis, Mann and Martin~\cite[Section~3.5]{DenisEtAl}, on the basis of a conjecture. States that approach $2\sqrt2$ with the signs of position and momentum are given by Auberson, Mahoux, Roy and Singh~\cite[Section~IV]{AubersonEtAl}; Kiukas and Werner~\cite[Section~IV.B]{KiukasWerner} compute the spectrum that we use. Violations that start from thermal states were also known, with auxiliary systems prepared in pure states and with other measurements: Filip et al.~\cite{FilipEtAl} approach $2\sqrt2$. When every unitary is available, the values of Corollaries~\ref{cor:joint} and~\ref{cor:bell} can be approached from every density operator, by a theorem of Dirr and vom Ende~\cite[Theorem~3.10]{DirrVomEnde} on the mean values of a bounded operator along a unitary orbit; these values are approached on infinitely many orthogonal states. With a second quantum degree of freedom the same theorem gives $\kappa_\alpha$, through the operator $(P+\ii P')\otimes1$, where $P$ and $P'$ are the projections on the two intervals (Appendix~\ref{app:bound}). What we add is that the available interactions suffice for square-integrable preparations (Lemma~\ref{lem:uniform}).

Proposition~\ref{thm:linear} is essentially known. For linear maps that preserve all Wigner functions it is due to Dias, de Gosson and Prata~\cite[Theorem~1]{DiasDeGossonPrata}, for pure states with smooth, rapidly decreasing wave functions, and, for an arbitrary constant symplectic form, to Dias and Prata~\cite[Theorem~25]{DiasPrata}. In Theorem~\ref{thm:evolutions} the quantum case relies on the theorems of Wigner (see~\cite{BargmannWigner}), Bargmann~\cite{BargmannRay} and Stone~\cite{Stone}. When the group acts on all density operators, as in Proposition~\ref{prop:fieldevolutions}, the result is due, on a separable space, to Jordan, Pinsky and Sudarshan~\cite[Section~III]{JordanPinskySudarshan}; in Theorem~\ref{thm:evolutions} it is defined on the available preparations only. The classical case is close to the converse of Koopman's lemma~\cite{GoodrichGustafsonMisra}, as recalled in~\cite[Section~2]{AntoniouMajewskiSuchanecki}; for one-parameter groups, ter Elst and Lema\'nczyk~\cite{terElstLemanczyk} show, on a standard Borel probability space, that a strongly continuous unitary group comes from a flow if and only if it preserves the bounded functions, and the bounded functions in the domain of its generator form an algebra on which the generator is a derivation. What we add is that regular interactions already present in the system force the further evolutions considered in Theorem~\ref{thm:evolutions} to follow the same law.

We did not have access to~\cite{Battaglia},~\cite{FischbachGreeneHughes},~\cite{GoodrichGustafsonMisra},~\cite{GrginPetersen},~\cite{Kastler},~\cite{LoupiasMiracleSole} and~\cite{Mehta}; they are credited from their abstracts or from the later papers cited beside them.

\appendix
\section{From interactions to sinusoidal kicks}\label{app:phase}
This appendix proves the tools of Section~\ref{sec:profiles}: an interaction is a multiplication by a phase (Lemma~\ref{lem:phase}), kicks by a single plane wave are limits of finite sequences of operations (Lemma~\ref{lem:kicks}), and such limits, when they are continuous, keep probabilities nonnegative (Lemma~\ref{lem:limits}). The later appendices use all of them.

Throughout the appendices, $\hat f$ denotes a Fourier transform. A function $\varphi$ is \emph{positive definite} if $\sum c_a\bar c_b\varphi(r_a-r_b)\ge0$ for all finite families. The indices $r$ of $\theta_r$, $\that_r$, $\nu_r$ are omitted when a single interaction is considered.

\begin{proof}[Proof of Lemma~\ref{lem:phase}]
\emph{Unitarity.} For an equal mixture of $\omega$ and $\omega'$, $\int\abs{\chi}^2=\frac14\norm{\chi_\omega+\chi_{\omega'}}^2$. By \Mix\ and \Norm, $\Phi_t$ preserves $\re\langle\chi_\omega,\chi_{\omega'}\rangle$. Hence $\sum c_i\chi_{\omega_i}\mapsto\sum c_i\chi_{\Phi_t\omega_i}$, $c_i\in\R$, is well defined and isometric.

\emph{Density.} Let $h\in L^2$ satisfy $h(-k)=\overline{h(k)}$ and be orthogonal to all $\chi_\omega$, $\omega\in\cPt$. Let $\chi_G$ be the characteristic function of a Gaussian-smoothed preparation. Then $h$ is orthogonal to $\ee^{\ii k\cdot y}\chi_G(R^{\mathsf T}k)$ for all $y$ and $R$, so $h(k)\overline{\chi_G(R^{\mathsf T}k)}=0$ almost everywhere, for all $R$ in a countable dense subset of $\SL(2,\R)^N$. Now $\chi_G\neq0$ near $0$, and these $R$ bring every $k$ with nonzero components near $0$. So $h=0$. We extend to complex combinations; this preserves the norm, since $\langle\chi_\omega,\chi_{\omega'}\rangle$ is real, by $\chi(-k)=\overline{\chi(k)}$. Characteristic functions are bounded by $1$ and continuous in $t$; tested on functions in $L^1\cap L^2$, this gives weak, hence strong, continuity.

\emph{Form.} $\mathcal U_t$ commutes with multiplication by $\ee^{\ii k\cdot y}$ when $\ell\cdot y=0$, hence with every function of $k$ modulo $\R\ell$, in particular of $x$ and of the $k_i$, $i\notin S_r$. It commutes with the shears $k_j\mapsto k_j+\lambda_jx_j\ell_j$; for fixed $x$ with $x_j\neq0$ and rational $\lambda_j$ these are translations of $w_j$ with dense steps. So, for almost every fixed $x$, it is a multiplier in the $u_j$. Commutation with $\ee^{\ii\sum w_jy_j}$, $\sum y_j=0$, makes it a function of $u=\sum u_j$. Commutation with $\SL(2,\R)$ acting on the degrees of freedom that are not involved makes it constant in $k_i$, $i\notin S_r$, because this group is transitive on the nonzero vectors $k_i$ (Fubini). The rational steps are countably many, so one null set suffices. The generator of the group (Stone~\cite{Stone}) is affiliated with the algebra of these multipliers; it is $\theta$. Since $\chi(-k)=\overline{\chi(k)}$, $\theta$ is odd in $x$.
\end{proof}

The interaction translated by $y$ along $Q_r$ has phase function $\theta(u+y,x)$. By uniqueness in \eqref{eq:regular}, $\that(-\xi,x)=\overline{\that(\xi,x)}$ and $\that(\xi,-x)=-\that(\xi,x)$.

\begin{lemma}[pointwise formula]\label{lem:pointwise}
Let $r$ be regular. There are finite complex measures $M_{t,x}$, $x\in\R^{S_r}$, continuous in $x$ in total variation, with $M_{t,0}=\delta_0$, such that for every $\omega\in\cPt$ and \emph{every} $k$,
\begin{equation}\label{eq:pointwise}
 \chi_{\Phi_{r,t}\omega}(k)=\int\chi_\omega(k+w\ell_r)\,M_{t,x}(\dd w),\qquad x_j=k_j\wedge\ell_{rj}.
\end{equation}
\end{lemma}
\begin{proof}
The measure $\nu_x(\dd\xi)=\that(\xi,x)\nu(\dd\xi)$ is finite, and continuous in $x$ in total variation by dominated convergence. The measure $M_{t,x}=\sum_{m\ge0}(\ii t)^m\nu_x^{*m}/m!$ has transform $\ee^{\ii t\theta(\cdot,x)}$. Since $x$ does not change when $k\mapsto k+w\ell_r$, Lemma~\ref{lem:phase} gives \eqref{eq:pointwise} for almost every $k$. Both sides are continuous in $k$.
\end{proof}
We may therefore set some frequencies to zero. For $S\supset S_r$, the characteristic function restricted to $S$ is transformed by \eqref{eq:pointwise} even if it is not square-integrable; for $S\cap S_r=\varnothing$ it does not change. Once $\theta$ is known (Theorem~\ref{thm:classification}), this describes the action on reduced states. Let first $S\supset S_r$. If $X_S$ has a joint distribution and the interaction is classical, this distribution is transported by $X_j\mapsto X_j+tF_{rj}(Q_r)(-d_j,c_j)$, where $\ell_{rj}=(c_j,d_j)$. If the restriction to $S$ is given by classical variables and, given their values, a density operator, a quantum interaction conjugates this operator by $\ee^{-\ii tV_r(\hat Q_r)}$. An interaction that acts on no member of $S$ changes the restriction to $S$ by a translation at most. These rules extend to finite sequences in which each interaction is of one of these kinds: involving only members of $S$, involving none, or acting on none. Constant forces, if any, add translations. \emph{This is how finite sequences of operations act on the reduced states of every preparation in $\cPt$.}

\begin{lemma}[strong limits]\label{lem:kicks}
Let $r$ be regular. For $\nu_r$-almost every $\xi\neq0$ and $g=\re\that_r(\xi,\cdot/\xi)$ or $\im\that_r(\xi,\cdot/\xi)$, all the kicks \eqref{eq:kick} are strong limits, on $L^2(\R^{2N})$, of finite sequences of operations. The same holds for all $g\in\cG_r$, and for the restriction of $g$ to $x_j=0$, $j\notin S$, with wave vectors carried by $S$, for every nonempty $S\subset S_r$.
\end{lemma}
\begin{proof}
\ix{W}Let $\cW$ be the set of strong limits, on $L^2(\R^{2N})$, of finite sequences of operations. Its members are isometries and $L^2$ is separable, so it is stable under composition and under further strong limits. Let $\zeta\in\C$, let $\eta\ge0$ be smooth, even, decreasing in $\abs\cdot$, compactly supported, with $\eta(0)>0$, and set $\eta_R(\xi')=\eta(R(\xi'-\xi))$, $n_R=\int\eta_R\dd\nu$. Let $f_R$ be the real Schwartz function with transform $\hat f_R(\xi')=[\zeta\eta_R(\xi')+\bar\zeta\eta_R(-\xi')]/n_R$. The Riemann sums of $\int\theta(u+y,x)f_R(y)\dd y$ are phase functions of allowed operations, and converge locally uniformly. As $R\to\infty$, the integral tends to $2\re(\zeta\ee^{\ii\xi u}\that(\xi,x))$ at the Lebesgue points, relative to $\nu$, of $\xi'\mapsto\that(\xi',\cdot)$ with values in $C(B)$, for every ball $B$ centered at $0$ (the function $\eta_R$ is an average of indicators of intervals centered at $\xi$). The $\xi\neq0$ such that both $\xi$ and $-\xi$ are such points form the symmetric set used to define $\cG_r$; it contains $\nu_r$-almost every $\xi\neq0$. Conjugation by $-1$ on each degree of freedom involved changes $(u,x)$ into $(-u,-x)$; half sums and half differences separate $\re\that$ from $\im\that$. The multipliers have modulus $1$, so convergence is strong. A dilation brings the wave vector to $\xi\ell_r$, and we obtain the multiplier $\ee^{\ii\abs zg(x)\sin(u+\varphi)}$, which is \eqref{eq:kick} by $\ee^{\ii T\sin\vartheta}=\sum_mJ_m(T)\ee^{\ii m\vartheta}$. The maps in $\SL(2,\R)$ give every wave vector.

Kicks with the same wave vector commute and their profiles add; this gives $\cG_r$. For $S\subset S_r$, let $L_j\to0$ for $j\notin S$. Since $k\wedge L$ does not change when $k\mapsto k+mL$, for $\chi$ of compact support $g$ is evaluated on a fixed compact set, and the series of $L^2$ norms is dominated uniformly in $L$.
\end{proof}
A \emph{space of profiles} is a real space of continuous odd functions all of whose kicks \eqref{eq:kick} are in $\cW$: $\cG_r$, its restrictions, and the sum of two spaces of profiles with the same wave vectors.

\begin{lemma}\label{lem:limits}
Let $T\in\cW$ and $\omega\in\cPt$. If $T\chi_\omega$ has a continuous version equal to $1$ at $0$, then this version satisfies \Prob.
\end{lemma}
\begin{proof}
A subsequence converges almost everywhere. For fixed $r_1,\dots,r_m$ the matrices $\chi((r_a-r_b)k)$ are positive along the sequence, hence in the limit for almost every $k$, then for every $k$.
\end{proof}

\begin{lemma}[finite sequences of kicks]\label{lem:sequences}
Apply a fixed finite sequence of kicks to a Gaussian-smoothed preparation. The resulting characteristic function has a continuous version, bounded by $1$ and equal to $1$ at $0$, given by the iterated series \eqref{eq:kick}. When the $k\wedge L^{(s)}$ stay in a compact set and the $L^{(i)}\wedge L^{(i')}$ are bounded, these series can be truncated uniformly, whatever the lengths of the wave vectors.
\end{lemma}
\begin{proof}
Consider one kick. On a compact set $g(k\wedge L)$ is bounded. As $M\to\infty$ the sum of $\sup\abs{J_m}$ over $\abs m>M$ tends to $0$, and $\abs\chi\le1$, so the series converges locally uniformly. At $0$, $g=0$ leaves only $m=0$. By Lemma~\ref{lem:limits} the modulus is at most $1$. For a sequence, truncate the last kick, the inner ones being bounded by $1$. For each retained $m$, the argument of the previous kick, $(k+mL)\wedge L'=k\wedge L'+mL\wedge L'$, stays in a compact set. Repeat.
\end{proof}

\begin{lemma}[sections]\label{lem:sections}
Suppose that all operations in a sequence of finite sequences concern only degrees of freedom in $S$. Their action on $L^2$ is $T_m\otimes1$, and if $T_m\otimes1\to\tilde T$ strongly, then $\tilde T=T\otimes1$ with $T_m\to T$ strongly. For Gaussian-smoothed $\omega$, $z\mapsto\chi_\omega(\cdot,z)$, $z=k_{S^c}$, is continuous with values in $L^2(\R^{2S})$. One can therefore apply $T$ to each section, $z=0$ included, and obtain the $L^2$ limit of the characteristic functions, restricted to $S$, of preparations in $\cP$.
\end{lemma}
\begin{proof}
Test on products $f\otimes h$, and use $\abs{\chi_\omega(\cdot,z)}\le\ee^{-\eta\abs\cdot^2/2}$. For the identification at $z=0$, let $M$ be a finite sequence with action $T_m\otimes1$. Tested against a Schwartz function of $k_S$, both $\chi_{M\omega}(\cdot,z)$, which is continuous and bounded by $1$, and $T_m\chi_\omega(\cdot,z)$ are continuous in $z$. They agree for almost every $z$, hence for every $z$.
\end{proof}

\section{Classification into two laws}\label{app:classification}
This appendix proves Theorem~\ref{thm:classification}. The plan is the one given in Section~\ref{sec:coexist}: two interactions with a common degree of freedom have profiles that add, so they agree on its kind and its constant. Then come the choice of signs, the form of the potential, and the constant force, which requires a separate argument. That argument uses Theorem~\ref{thm:preparations}(ii), proved in Appendix~\ref{app:preparations} from the kicks alone, without what is shown here on constant forces.

We write $c\cdot x=\frac12\hx$, that is $c_j=\h_j/2$, in the profiles.

\begin{lemma}[pairs]\label{lem:pairs}
Let $\cG,\cG'$ be two spaces of profiles, for interactions $r$ and $r'$, and let $\varnothing\neq S\subset S_r\cap S_{r'}$. If their restrictions to $S$ are nonzero, they are both linear, or both equal to $\R\sin(c\cdot x_S)$ with the same $c$.
\end{lemma}
\begin{proof}
Kicks with the same wave vector add (Lemma~\ref{lem:kicks}). Apply Theorem~\ref{thm:profiles} to the sum of the two restricted spaces.
\end{proof}

\begin{lemma}[combining]\label{lem:combine}
Let $r,r'$ have sinusoidal profiles with coefficients $c$ and $c'$ that agree on $S_r\cap S_{r'}$ and are not all zero there. Then $\cW$ contains the kicks with profile $\sin(\bar c\cdot x)$ on $S_r\cup S_{r'}$, where $\bar c$ extends $c$ and $c'$.
\end{lemma}
\begin{proof}
Let $B(k,L)=\sum_j\bar c_j\,k_j\wedge L_j$. The generators of the kicks are bounded on $L^2$:
\[
 \chi\mapsto\tfrac12\sin B(k,L)\,\bigl[z\chi(k+L)-\bar z\chi(k-L)\bigr].
\] The commutator of those of $(L,z)$ and $(L',z')$ contains the wave vectors $L+L'$ and $L-L'$. Subtracting the commutator of $(L,\ii z)$ and $(L',\ii z')$ keeps only the first, with coefficient $\frac12zz'$ times
\[
 \begin{split}
 &\sin B(k,L)\sin\bigl(B(k,L')+B(L,L')\bigr)-\sin B(k,L')\sin\bigl(B(k,L)-B(L,L')\bigr)\\
 &\qquad=\sin B(L,L')\,\sin B(k,L+L').
 \end{split}
\]
Every wave vector $M$ with nonzero components on $S_r\cup S_{r'}$ can be written $L+L'$ with $\sin B(L,L')\neq0$, by a choice of $L_j$, $j\in S_r\cap S_{r'}$. Trotter's formula~\cite{Trotter} handles sums of bounded generators $A,A'$. For commutators and $t>0$, use
\[
 \bigl(\ee^{\tau A}\ee^{\tau A'}\ee^{-\tau A}\ee^{-\tau A'}\bigr)^n\to\ee^{t[A,A']},\qquad \tau=(t/n)^{1/2},
\]
in norm, since each factor is $1+\tau^2[A,A']+O(\tau^3)$; exchange $A$ and $A'$ for $t<0$.
\end{proof}
The two proofs use only that the kicks are in $\cW$. The lemmas therefore apply to any two spaces of profiles, in particular to profiles that have already been combined or restricted.

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
\emph{Kind and constant.} Two interactions that act on $j$ have nonzero profiles when restricted to $\{j\}$: same kind, same $\abs{c_j}$ (Lemma~\ref{lem:pairs}). If $j\in\cQ\cap S_r$, $r$ acts on $j$ (Lemma~\ref{lem:back}), so its profile is sinusoidal and everything it acts on is in $\cQ$. If $S_r\cap\cQ=\varnothing$, its profiles are linear.

\emph{Signs.} Link two quantum interactions $r,r'$ when $S_r\cap S_{r'}\cap\cQ\neq\varnothing$. Their coefficients agree there up to one sign for the whole of $S_r\cap S_{r'}$ (Lemma~\ref{lem:pairs}). Since $-c'$ serves as well as $c'$, we can combine them. Finitely many interactions suffice to link a component. Add them one at a time, each sharing a quantum degree of freedom with those already combined. At each step Lemma~\ref{lem:pairs} compares the new profile with the combined one on all that they share, so a single sign has to be adjusted. The component thus has a combined profile with coefficients $c^*$, and $c=\pm c^*$ on $S_r$ for each $r$. Reverse $p_j$ where $c^*_j<0$, and set $\h_j=2\abs{c^*_j}$.

\emph{Form of $\theta$.} For almost every $\xi\neq0$, $\that(\xi,x)=z(\xi)\sin(\xi\,c\cdot x)$ or $\that(\xi,x)=d(\xi)\cdot x$, with $z$ and $d$ measurable. The supremum over a compact set gives $\int\abs z\min(1,\abs\xi)\dd\nu<\infty$ and $\int\abs d\dd\nu<\infty$. Hence
\[
 V(u)-V(0)=-\frac{\ii}2\int z(\xi)(\ee^{\ii\xi u}-1)\,\nu(\dd\xi),\qquad F(u)=-\int d(\xi)\ee^{\ii\xi u}\,\nu(\dd\xi),
\]
both over $\xi\neq0$. The term $\xi=0$ is a constant force (Lemma~\ref{lem:constant}). The Weyl relation $\ee^{\ii\xi'\hat Q}D(k)\ee^{-\ii\xi'\hat Q}=\ee^{\ii\xi'\hx}D(k)$ gives the action of $\ee^{-\ii tV(\hat Q_r)}$.

\emph{Converse.} Let $\cQ^c$ be the complement of $\cQ$. A preparation as in the statement can be written
\[
 \chi(k_{\cQ^c},k_\cQ)=\int\ee^{\ii k_{\cQ^c}\cdot\tau(y)}\tr\bigl(\rho_yD(k_\cQ)\bigr)\,\lambda(\dd y),
\]
where $y$ is the initial value of the variables outside $\cQ$, $\tau$ a volume-preserving point transformation and $\rho_y$ a density operator. Classical interactions change $\tau$; quantum ones conjugate $\rho_y$ by $\ee^{-\ii tV(\ell_\cQ\cdot\hat X+\ell_{\cQ^c}\cdot\tau(y))}$. The distribution of $k\cdot X$ is a mixture of probability distributions, which gives \Prob. The maps in \Local\ also change $\tau$, or conjugate $\rho_y$ by unitary operators. All that matters of the preparation is the image under $\tau$ of the measure $\rho_y\lambda(\dd y)$, with values in the trace-class operators. The operations act linearly on it, and $\chi$ determines it, which gives \Mix. They form groups, continuous in $t$ by dominated convergence, and commute with the maps in \Local\ that leave $Q_r$ unchanged, because these maps change neither the argument of the potential or of the forces, nor the direction in which $X_j$ moves. This gives \Int. If $\int\abs\chi^2<\infty$, $\lambda$ has a density: for almost every $k_\cQ$ the image under $\tau$ of $\tr(\rho_yD(k_\cQ))\lambda(\dd y)$ has an $L^2$ density (Plancherel), hence so does this measure, since $\tau$ preserves the volume both ways; along a sequence $k_\cQ\to0$ it tends to $\lambda$ in total variation. Then $\int\abs\chi^2$ is, up to a constant, $\int\tr(\rho_y^2)\lambda(y)^2\dd y$, which is preserved.
\end{proof}

\begin{lemma}[constant force]\label{lem:constant}
The term $\xi=0$ of $\theta$, $b(x)=\nu(\{0\})\,\that(0,x)$, is linear.
\end{lemma}
\begin{proof}
It is the limit of the averages of $\theta(u+y,x)$ over $y$, so $\ee^{\ii tb(x)}\in\cW$. Conjugate this multiplier by the maps in \Local\ that send $\ell_j$ to $L_j$: for every $L$ with nonzero components, $\ee^{\ii tb(k\wedge L)}$ is in $\cW$ too. Reading it at $k=e(rv)$ with $\abs{L_j}\to\infty$ as in Theorem~\ref{thm:profiles}, $\ee^{\ii tb(rv)}$ is a characteristic function in $r$ of modulus $1$ for every $t$, hence $b(rv)=rb(v)$. It remains to prove additivity.

\emph{Classical interaction.} It acts on some $j\in S_r$, and the other members of $S_r$ influence $j$, so $S_r\subset\cC_0$. Let $\omega$ be Gaussian-smoothed. The finite sequences that converge to $\ee^{\ii tb}$ act on the section $k_i=0$, $i\notin S_r$, by multipliers $\ee^{\ii t\theta_m(u,x)}$. The resulting functions on this section are positive definite (Theorem~\ref{thm:preparations}(ii)) and converge in its $L^2$ (Lemma~\ref{lem:sections}). Their inverse transforms are positive measures, and so is the limit, in the sense of distributions. The continuous function $\chi(k)\ee^{\ii tb(k\wedge\ell)}$ is therefore positive definite in $k$. Put $k=\kappa/T$, $t=sT$, $T\to\infty$: $\ee^{\ii sb(\kappa\wedge\ell)}$ is positive definite with modulus $1$, so it is a character.

\emph{Quantum interaction,} with profile $g=\sin(c\cdot x)$. We place two weak kicks, with wave vectors $L+e(\delta_1)$ and $L+e(\delta_2)$, between the multipliers $\ee^{\ii tb(k\wedge L)}$ and $\ee^{-\ii tb(k\wedge L)}$, with the same $L$ in both, the second multiplier being applied first. These multipliers are continuous, of modulus $1$, and equal to $1$ at $0$, so Lemma~\ref{lem:sequences} and its proof still apply. As in the proof of Theorem~\ref{thm:profiles}, take $s=2$ and $\delta=\delta_1-\delta_2$. The limit is
\[
 \Phi_\varepsilon(r)=\sum_mJ_m\bigl(\varepsilon\abs{z_1}g(rv)\bigr)\,J_{-m}\bigl(\varepsilon\abs{z_2}g(rv+m\delta)\bigr)\,\ee^{\ii m\varphi}\,\ee^{\ii t[b(rv)-b(rv+m\delta)]},
\]
with $\varphi$ the difference of the phases of $z_1$ and $z_2$, and it is a characteristic function in $r$. Let $v=x_0$ with $c\cdot x_0=\pi$. At $r=1$, $g(rv)=0$: only $m=0$ remains, and $\Phi_\varepsilon(1)=J_0(0)^2=1$. A probability distribution whose characteristic function is $1$ at $r=1$ is carried by $2\pi\Z$, so $\Phi_\varepsilon$ is $1$-periodic for every $\varepsilon$, and so is its term of order $\varepsilon^2$. Varying $\varphi$ isolates in this term the function $g(rx_0)\,g(rx_0+\delta)\,\ee^{\ii t[b(rx_0)-b(rx_0+\delta)]}$, which is therefore $1$-periodic too. Since $g(y+x_0)=-g(y)$, wherever $g(rx_0)g(rx_0+\delta)\neq0$ and for all $t$,
\[
 b(rx_0+x_0)-b(rx_0)=b(rx_0+\delta+x_0)-b(rx_0+\delta).
\]
The left-hand side equals $b(x_0)$ by homogeneity, and $\delta$ is free: $b(y+x_0)=b(y)+b(x_0)$, first almost everywhere, then everywhere by continuity. By homogeneity $b(y+y')=b(y)+b(y')$ whenever $c\cdot y'\neq0$, then always.
\end{proof}
The proof of Lemma~\ref{lem:constant} uses Theorem~\ref{thm:preparations}(ii), whose own proof uses only the kinds and profiles of the interactions, not the term $\xi=0$.

\emph{Units.} Replacing $X_j$ by $(\h/\h_j)^{1/2}X_j$ makes all constants equal. What does not depend on units is that the constant of a degree of freedom is the same in all its interactions. Comparing the constants of two of them requires a common unit, for instance their momenta (Corollary~\ref{cor:momentum}).

\section{Density operators and joint distributions}\label{app:preparations}
This appendix proves Theorem~\ref{thm:preparations}. The idea is explained in Section~\ref{sec:preparations}: a negative weight, if there were one, could be moved far away and would appear in the distribution of a position. The last lemma, used in Appendices~\ref{app:bound} to~\ref{app:tests}, handles classical variables that drive a quantum component. As in Appendix~\ref{app:phase}, $\cW$ is the set of strong limits of finite sequences of operations.

\begin{lemma}[all unitaries]\label{lem:unitaries}
Let $K$ be a quantum component. Represent $L^2(\R^{2K})$ by Hilbert--Schmidt operators $A$, with $\chi(k)=\tr(AD(k))$ in the sense of Plancherel. Then $A\mapsto UAU^*$ is in $\cW$ for every unitary $U$.
\end{lemma}
\begin{proof}
Let $B(k,L)=\frac12\sum_K\h_jk_j\wedge L_j$. By Lemma~\ref{lem:combine} and restriction, $\cW$ contains the kicks with profile $\sin B(k,L)$, $L_j\neq0$ for $j\in K$. They are the conjugations by $\ee^{-\ii\tau\cos(L\cdot\hat X+\varphi)}$. Let $H$ be self-adjoint of finite rank with Schwartz vectors: $H=\int\kappa(L)D(L)\dd L$ with $\kappa$ Schwartz. In its Riemann sums take the points $L$ and $-L$ together, and none with a zero component. These sums are then finite sums of cosines as above, self-adjoint and bounded in terms of $\int\abs\kappa$, and they converge strongly because $D(L)$ is strongly continuous in $L$. Trotter's formula gives the exponential of each sum. If bounded self-adjoint operators converge strongly with a common bound, so do their exponentials, since these are limits of polynomials, uniformly for that bound. So $\ee^{\ii H}$ is reached. An arbitrary unitary is $U=\ee^{\ii H}$ with $H$ bounded and self-adjoint, and $H$ is the strong limit of $P_mHP_m$, with $P_m$ the projector on the first $m$ Hermite functions; so $U$ is reached too. If $U_i\to U$ strongly, $U_iAU_i^*\to UAU^*$ in Hilbert--Schmidt norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:preparations}\textup{(i)}]
Let first $\omega$ be Gaussian-smoothed. For each $z=k_{K^c}$, $\chi_\omega(\cdot,z)\in L^2$ gives an operator $A(z)$, continuous in $z$ in Hilbert--Schmidt norm. Let $A=A(0)$ and suppose $\langle\psi|A|\psi\rangle=-d<0$ with $\psi\in C_c^\infty$ of norm $1$. Let $\varphi_R$ be the translate by $R$ along $q_1$ of a fixed unit vector of $C_c^\infty$, and $f_R$ the translate of a smooth plateau of compact support, with $0\le f_R\le1$, $f_R=1$ on the support of $\varphi_R$ and $f_R=0$ on that of $\psi$. The unitary $U$ that exchanges $\psi$ and $\varphi_R$ satisfies
\[
 U^*f_R(\hat q_1)U=f_R(\hat q_1)+|\psi\rangle\langle\psi|-|\varphi_R\rangle\langle\varphi_R| .
\]
Write $U=1+E$, with $E$ of finite rank with Schwartz vectors. The new characteristic function differs from $\chi_\omega$ by $\tr[(EA(z)+A(z)E^*+EA(z)E^*)D(k_K)]$, which is continuous and vanishes at $0$. By Lemma~\ref{lem:limits},
\[
 \langle f_R(q_1)\rangle_\omega+\langle\psi|A|\psi\rangle-\langle\varphi_R|A|\varphi_R\rangle\ge0 .
\]
As $R\to\infty$ the first term tends to $0$ because $q_1$ has a probability distribution, and the last because $A$ is compact. So $-d\ge0$, a contradiction, and $A\ge0$.

\emph{Trace.} For $0<s<1$ and Hermite functions $h_m$, $\sum_ms^{\abs m}\langle h_m|A|h_m\rangle$ is the integral of $\chi_\omega$ against a Gaussian of mass $(2/(1+s))^{\abs K}$ (Mehler) that concentrates at $0$ as $s\to1$. Hence $\tr A=1$.

\emph{General case.} Let the smoothing parameter $\eta$ tend to $0$. The smoothed operators are nonnegative of trace $1$, hence bounded by $1$. Their quadratic forms converge on Schwartz functions and define a bounded nonnegative operator of trace at most $1$; Mehler's formula gives trace $1$. Testing against $\int\kappa(k)D(k)\dd k$, $\kappa$ Schwartz, identifies the characteristic function.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:preparations}\textup{(ii)}]
If $\cC_0$ is empty this is \Prob.

\emph{Blocks.} To each $m\in\cC_0$ that is not acted on, associate one that is acted on and that $m$ influences. This divides $\cC_0$ into blocks $Z_s=(X_{j_s},Y_s)$, $s=1,\dots,n$, where $j_s$ is acted on and $Y_s$ collects the variables associated with it.

\emph{Available maps.} We do not yet know how a whole interaction acts on points, since the proof of Lemma~\ref{lem:constant} uses the present theorem. We therefore start from kicks. Let $r$ act on $j_s$ and involve $m$. No interaction acts on $m$, so the profiles of $r$ do not depend on $x_m$. Restricted to $\{j_s,m\}$, a kick with linear profile is the flow of a sine wave in $(X_{j_s},X_m)$, for the bracket in $X_{j_s}$ alone, and it is in $\cW$ (Lemma~\ref{lem:kicks}). Two facts lead from sine waves to other functions. If Hamiltonians converge with their derivatives of order at most $2$, uniformly on compact sets, and their fields are bounded by a common constant, then their flows converge uniformly on compact sets (Gronwall). And products of short flows of two Hamiltonians converge in the same sense to the flows of their sum and of their bracket. Make $a(X_{j_s})b(X_m)$, $a,b\in C_c^\infty$, periodic with a large period and truncate its Fourier series: this gives finite sums of cosines to which the first fact applies, hence the flows of $a(X_{j_s})b(X_m)$. The bracket of $ab$ and $a'b'$ is $\{a,a'\}bb'$, and we have its flow too. The functions $\{a,a'\}$ span the functions in $C_c^\infty(\R^2)$ of zero integral. Indeed, if $\int f=0$, let $\varrho\in C_c^\infty(\R)$ have integral $1$ and put $h(p)=\int f(q,p)\dd q$. Then
\begin{equation}\label{eq:primitive}
\begin{gathered}
 f=\partial_qf_1+\partial_pf_2,\\
 f_1(q,p)=\int_{-\infty}^q\bigl(f(s,p)-\varrho(s)h(p)\bigr)\dd s,\qquad f_2(q,p)=\varrho(q)\int_{-\infty}^ph(s)\dd s,
\end{gathered}
\end{equation}
with $f_1,f_2\in C_c^\infty(\R^2)$, and each of the two terms is a bracket with a coordinate that is cut off outside the support. Before each new commutator, subtract from the first factor a bump of equal integral, placed outside the support of the second: the bracket does not change. By induction we get products of functions of the different variables in $Y_s$, whose sums are dense together with their derivatives. A last bump, spread over a radius $R$, corrects the integral of the factor in $X_{j_s}$ and changes its field only by $O(R^{-3})$. We thus obtain the flows of $h(X_{j_s})\psi(Y_s)$ with $h$ and $\psi$ in $C_c^\infty$, then those of $h_t(X_{j_s})\psi(Y_s)$ with $h_t$ smooth in $t$, by steps in $t$ on which $h_t$ is constant. (If $Y_s$ is empty, use $j_s$ alone.) All these maps preserve the volume and converge uniformly on compact sets. The functions transported by them converge weakly in $L^2$, hence strongly since the norm is preserved, and the limits are in $\cW$.

\emph{A transport map.} Let $D$ be a small disk of the plane and $D+a$ its translate along $q$, $a\in\R$ large. A neighborhood of area as close as we wish to $2\abs D$ contains $D$, $D+a$ and a thin corridor. We need an area-preserving diffeomorphism, supported there, that exchanges $D$ and $D+a$ by translation and ends a Hamiltonian flow. First shrink the two disks, move the small copies past each other along the corridor without turning them, and enlarge them again. This gives a smooth path of diffeomorphisms whose end point $F$ is a translation near each disk, but which does not preserve the area. The defect of $F$ is a form of zero integral, supported away from the two disks in a connected region, so it is the differential of a form supported there. Moser's method~\cite{Moser} then corrects $F$ without changing it on the disks. The correction ends a smooth path too, so there is a smooth path $(F_t)_{0\le t\le1}$ of diffeomorphisms, supported in a fixed rectangle, from the identity to the corrected map. Its defects $F_t^*(\dd q\wedge\dd p)-\dd q\wedge\dd p=f_t\,\dd q\wedge\dd p$ have zero integral and vanish at both ends. The functions given by \eqref{eq:primitive} for $f_t$ depend linearly on $f_t$; they are therefore smooth in $t$, supported in a fixed rectangle, and zero at both ends. Moser's method with these primitives corrects all the $F_t$ at once, smoothly in $t$, and changes neither end. This gives a path of area-preserving maps. Its field is Hamiltonian, with $h_t\in C_c^\infty$. Taking $\psi=1$ on a small box $E_s$ and zero outside a neighborhood, chosen thin once the path is fixed, we get $\Phi_s\colon Z_s\to Z_s$, which exchanges $A_s=D_s\times E_s$ and $A'_s=(D_s+a)\times E_s$ by translation, and is the identity elsewhere except on a bounded set $N_s$ of volume as small as we wish. Let $\Phi=\Phi_1\cdots\Phi_n$.

\emph{Computation.} Let $\omega$ be Gaussian-smoothed, fix $\kappa\neq0$ carried by the other variables, and set $\Xi=\kappa\cdot X$. (If there are no other variables or $\kappa=0$, omit $\Xi$.) The function $\chi_\omega(k_{\cC_0},v\kappa)$ is bounded by a Gaussian. Its inverse transform $w(X_{\cC_0},\Xi)$ is real, continuous, bounded and zero at infinity. Its sign and its integrability are unknown. We therefore call \emph{marginal} of $w$ the inverse transform of the restriction of $\chi_\omega$ to the corresponding subspace of frequencies. It has the same properties and is what appears below, not an integral of $w$. For a set $T$ of displaced blocks we use the marginal in $(Z_s)_{s\in T}$ and $\Xi_T=\Xi+\sum_{s\notin T}q_{j_s}$. Expand $\prod(1+\Delta_s)$, where $\Delta_sw=w\circ\Phi_s^{-1}-w$ has bounded support in $Z_s$, and write $\Delta_T=\prod_{s\in T}\Delta_s$, $Z_T=(Z_s)_{s\in T}$ and $w_T$ for the marginal in $(Z_T,\Xi_T)$.

The term of $T$ is computed in two steps. First invert the Fourier transform in the frequencies of $Z_T$ alone, all the others being kept. This gives a continuous function of $Z_T$ and of the other frequencies, bounded by a Gaussian in the latter. Apply $\Delta_T$, which makes its support in $Z_T$ bounded, and transform back. The result is continuous in all the frequencies, by dominated convergence, so it can be restricted to those that we read. For $T\neq\varnothing$ it vanishes at $0$ because volume is preserved. So the new characteristic function is a finite sum of continuous functions, equal to $1$ at $0$, and Lemma~\ref{lem:limits} applies. Let $0\le f\in C_c^\infty(\R)$ and read $f(\sum_sq_{j_s}+\Xi-na)$ in $\Phi\omega$: the result is nonnegative. By Fubini's theorem the contribution of $T$ is
\[
 \int(\Delta_Tw_T)(Z_T,\Xi_T)\,f\Bigl(\sum_{s\in T}q_{j_s}+\Xi_T-na\Bigr)\dd Z_T\dd\Xi_T .
\]
Here $Z_T$ stays in a bounded set and $f$ confines $\Xi_T$ to an interval of fixed length, so the integral converges absolutely although $w_T$ may not be integrable. The part in which some $Z_s$ is in $N_s$ is at most a constant times $\norm{w_T}_\infty\norm f_1\abs{N_s}$, and the constant does not depend on $a$. (If $\Xi_T$ is absent, there is no integral over it, and $\norm f_\infty$ replaces $\norm f_1$.) In the other parts the displaced blocks are near $0$ or near $a$, and $p$ of them contribute $a$ to the sum.
\begin{itemize}
\item $T$ is everything, $p=n$, all blocks start from $A_s$: this is $\int_{\prod A_s}w(X,\Xi)f(\sum q_{j_s}+\Xi)\dd X\dd \Xi$.
\item $T$ is everything, $p=n$ and at least one block starts from $A'_s$: $w$ is taken at distance at least $a-C$ on a bounded set, and the limit is zero.
\item $p<n$: $\Xi_T$ must equal $(n-p)a$ up to a bounded amount; the marginal in $(Z_s)_{s\in T}$ and $\Xi_T$ tends to $0$ at infinity, and the limit is zero.
\end{itemize}
Let $a\to\infty$ and the volumes of the $N_s$ tend to $0$: $\int_{\prod A_s}wf(\sum q_{j_s}+\Xi)\ge0$ for all small $A_s$ and all $f\ge0$. So $w\ge0$, and its mass is $1$: test it against Gaussians that increase to $1$. Finally let $\eta\to0$: $\chi_\omega(k_{\cC_0},v\kappa)$ is positive definite in $(k_{\cC_0},v)$, and Bochner's theorem applies.

\emph{Density.} Let $\omega\in\cPt$, $\lambda$ the distribution of $X_{\cC_0}$ and $\lambda_v=\mathbb E[\ee^{\ii v\Xi}|X_{\cC_0}]\lambda$, with transform $\chi_\omega(\cdot,v\kappa)$. By Fubini's theorem there is a $\kappa$ such that, for almost every $v$, the latter is in $L^2$, so that $\lambda_v$ has a density. Fix it. Since $\norm{\lambda_v-\lambda}\le\mathbb E\abs{\ee^{\ii v\Xi}-1}\to0$ as $v\to0$ along these values, $\lambda$ has a density too. (If there are no other variables, $\lambda$ has the transform $\chi_\omega\in L^2$.) (The joint distribution of $(X_{\cC_0},\Xi)$ need not have a density: $\Xi$ can be almost surely constant.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:preparations}\textup{(iii)}]
Write $\cC=\cC_K$. By combining and restricting, we have the kicks with profile $\sin B(k_K,L_K)$ and wave vector $(L_\cC,L_K)$ with all components nonzero. They are the conjugations by $\ee^{-\ii\tau\cos(L_K\cdot\hat X+L_\cC\cdot X_\cC+\varphi)}$. Let $H(X_\cC)=g(X_\cC)\frac\pi2|\psi-\varphi_R\rangle\langle\psi-\varphi_R|$ with $g\in C_c^\infty$ real. Both factors are integrals of exponentials with Schwartz coefficients, so $H=\int\kappa(L_\cC,L_K)\,\ee^{\ii L_\cC\cdot X_\cC}D(L_K)\dd L$ with $\kappa$ Schwartz, a bounded operator on functions of $X_\cC$ with values in the space of $K$. The proof of Lemma~\ref{lem:unitaries} applies to it without change, with these exponentials in place of $D(L)$. We thus reach $\ee^{\ii H(X_\cC)}$, which exchanges $\psi$ and $\varphi_R$ where $g=1$, does nothing where $g=0$, and interpolates in between. Let $\omega$ be Gaussian-smoothed and let $A(X_\cC)$ be the inverse transform of $\chi_\omega$ in $k_\cC$, continuous with Hilbert--Schmidt values. Here $\ee^{\ii H(X_\cC)}=1+E(X_\cC)$, with $E$ of finite rank, coefficients in $C_c^\infty$ and Schwartz vectors. The characteristic function changes by
\[
 \int\ee^{\ii k_\cC\cdot X_\cC}\tr\bigl[(EA+AE^*+EAE^*)(X_\cC,z)\,D(k_K)\bigr]\dd X_\cC ,
\]
with $z$ the ignored variables, which is continuous and vanishes at $0$; Lemma~\ref{lem:limits} applies. Read $f_R(\hat q_1)$ as in (i). As $R\to\infty$ everything tends to $0$ except $\int\sin^2(\pi g(X_\cC)/2)\langle\psi|A(X_\cC)|\psi\rangle\dd X_\cC$, which is therefore nonnegative. Since $g$ is arbitrary, $A(X_\cC)\ge0$ everywhere. Mehler's formula in $K$ and a wide Gaussian in $X_\cC$ give $\int\tr A(X_\cC)\dd X_\cC=1$, both limits being monotone.

\emph{Removing the smoothing.} Let $h_a$ be the Hermite functions of $K$, $m^{ab}_\eta(\dd X_\cC)=\langle h_a|A_\eta(X_\cC)|h_b\rangle\dd X_\cC$ and $\lambda_\eta=\tr A_\eta\dd X_\cC$. The transform of $\lambda_\eta$ is $\chi_\eta(k_\cC,0)\to\chi(k_\cC,0)$, so $\lambda_\eta\to\lambda$, the distribution of $X_\cC$ (L\'evy), and the $\lambda_\eta$ are tight. Moreover $\abs{m_\eta^{ab}}\le\lambda_\eta$, and the transform of $m^{ab}_\eta$, an integral of $\chi_\eta(k_\cC,\cdot)$ against a Schwartz symbol, converges. So $m^{ab}_\eta\to m^{ab}$ weakly, a nonnegative matrix of measures, with $\sum_{a\in F}m^{aa}\le\lambda$ for finite $F$. By Mehler's formula, $\sum s^{\abs a}m^{aa}(1)$ is the integral of $\chi(0,\cdot)$ against a Gaussian that concentrates at $0$ as $s\to1$, so $\sum m^{aa}$ has mass $1$ and equals $\lambda$. By Radon--Nikodym, $m^{ab}=\rho^{ab}(X_\cC)\lambda$, with $\rho(X_\cC)\ge0$ of trace $1$ for $\lambda$-almost every $X_\cC$ (positivity is tested on the countably many finite combinations of the $h_a$ whose coefficients have rational real and imaginary parts). Testing against Schwartz symbols, first compressed to finitely many $h_a$, identifies the characteristic function.
\end{proof}

\begin{lemma}[one sequence for all classical values]\label{lem:uniform}
Let $K$ be a quantum component, $X_\cC$, $\cC=\cC_K$, the classical variables of its interactions, with distribution $\lambda$, $\rho_{X_\cC}$ the state of $K$ given $X_\cC$, and $U$ a unitary of $K$. Let the preparation be in $\cPt$. There are finite sequences of operations that leave $X_\cC$ unchanged and act on $K$, for fixed $X_\cC$, by unitaries $U_m(X_\cC)$ with
\[
 \int\norm{U_m\rho U_m^*-U\rho U^*}_1\dd\lambda\to0 .
\]
If $U=U_S\otimes1$ concerns only $S\subset K$, the states reduced to $S$ converge in the same way.
\end{lemma}
\begin{proof}
We use only operations on $K\cup\cC$. Finite sequences of them act on ($X_\cC$, state of $K$) by Lemma~\ref{lem:pointwise} and Theorem~\ref{thm:preparations}(iii). The interactions may exert constant forces (Lemma~\ref{lem:constant}), also on $\cC$; each is compensated by a translation. For fixed $X_\cC$, $a=\ell_\cC\cdot X_\cC$ is a number. The averaged potentials $V_R(\cdot+a)$ of the proof of Lemma~\ref{lem:kicks}, minus their value at $u=0$, converge uniformly on compact sets of $u$: the difference $V_R(u+a)-V_R(a)$ is the averaged phase function at the midpoint $a+\frac u2$, for $x$ with $\frac12\hx=\frac u2$. The translations and the durations used are the same for all $a$. So $\ee^{-\ii tV_R(\hat u+a)}$ converges strongly up to a phase that depends on $a$ and does not matter. The same holds when the wave vectors carried by $\cC$ or by $K\setminus S$ tend to $0$. The proofs of Lemmas~\ref{lem:combine} and~\ref{lem:unitaries} can then be repeated for each fixed $X_\cC$. The kicks are now conjugations of trace-class operators by $\ee^{-\ii\tau\cos(L\cdot\hat X+a)}$, whose generators are commutators with bounded operators; the identity of Lemma~\ref{lem:combine} between generators holds on Hilbert--Schmidt operators, hence on trace-class ones, and the formulas for sums and commutators hold in norm there. The Riemann sums converge strongly with a common bound, hence so do their exponentials. Finally, if unitary operators converge strongly, up to phases, the operators that they conjugate converge in trace norm: this is clear at finite rank, and finite rank is dense. This gives convergence in trace norm for $\rho_{X_\cC}$, then on average over $\lambda$, the norms being bounded by $2$. The latter convergence is that of a distance. So we first approximate $U$ by a finite product of kicks, then this fixed product by a finite sequence of operations, the same for all $X_\cC$. For $U_S\otimes1$, approximate the unitary of $K$ and take the partial trace, which contracts the trace norm. (The sequence depends on the preparation; nothing is uniform in $X_\cC$.)
\end{proof}

\section{The bound, with and without a return}\label{app:bound}
This appendix proves Theorems~\ref{thm:criterion} and~\ref{thm:sd}. Section~\ref{sec:bound} describes the protocols; here we show that finite sequences of operations realize them. We treat overall widths first, then arbitrary initial preparations, and finally standard deviations.

\begin{lemma}[classical maps by finite sequences]\label{lem:classicalmaps}
Let $S\subset S_r$, $r$ classical, and let $g(x)=\sum_{j\in S}\alpha_jx_j$ be a profile of $r$ restricted to $S$. The flows of all $H\in C_c^\infty(\R^{2S})$ for the bracket $\sum\alpha_j\{\cdot,\cdot\}_j$, the kicks of $r$ and the maps in \Local\ are limits, uniform on compact sets, of maps $\Phi_m$ realized by finite sequences of operations, with $\abs{\Phi_m(X)}\le C(1+\abs X)$ and $C$ independent of $m$. So are their compositions, for several interactions.
\end{lemma}
\begin{proof}
\emph{Kicks.} Follow the proof of Lemma~\ref{lem:kicks} for $\theta=-\sum_jx_jF_j$, with $F$ and $d$ as in the proof of Theorem~\ref{thm:classification}. There $F$ is bounded and uniformly continuous on $\R$. For fixed $R$ the finite sums $\sum_if_R(y_i)\delta F(u+y_i)$, over the points of step $\delta$ with $\abs{y_i}\le1/\delta$, tend uniformly on $\R$ to a function $F_R$ as the step $\delta\to0$; choose $\delta(R)$ so that the error is at most $1/R$. $F_R$ is bounded by a constant times the average of $\abs d$ under $\eta_R\dd\nu/n_R$, which is bounded in $R$ at a Lebesgue point. As $R\to\infty$, $F_R$ tends uniformly on compact sets to the desired sine wave. The same holds when some wave vectors tend to $0$.

\emph{Flows.} Discretize the Fourier transform of $H$: $H_n=\sum_ab_a\cos(L_a\cdot X+\varphi_a)$ with $\sum\abs{b_a}(1+\abs{L_a})^2\le C_H$ for all $n$. The target fields are uniformly bounded and Lipschitz. In Trotter's formula with $m$ time steps each factor is a kick of amplitude $\abs{b_a}t/m$. Choose once and for all finitely many frequencies of $r$ whose profiles, restricted to $S$, span $g$. A kick of small amplitude uses the approximations of a kick of amplitude $1$, with all durations multiplied by this amplitude; the wave vectors outside $S$ are kept of length at most $1$. Each approximation is as a whole one shear, with a bounded force as above, and its displacement is linear in the wave vector. So the displacement of a factor is at most $C(\abs{b_at}/m)(1+\abs{L_a})$, with $C$ depending only on $r$ and $\alpha$. The sum over all factors is at most $CC_H\abs t$. Approximate each finite product on balls of increasing radius and take a diagonal sequence, with the same bound. If $\Phi_m\to\Phi$ and $\Psi_m\to\Psi$ uniformly on compact sets, $\Phi$ is continuous and $\abs{\Psi_m(X)}\le C(1+\abs X)$, then $\Phi_m\circ\Psi_m\to\Phi\circ\Psi$ in the same sense.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}\textup{(ii)}: record, relay, recenter]
Let the initial preparation be in $\cPt$, and let $j=j_0\to j_1\to\dots\to j_{p-1}\to j$ be a shortest cycle through $j$; its members are distinct. They are classical (Theorem~\ref{thm:classification}) and have a joint distribution (Theorem~\ref{thm:preparations}(ii)). By restriction, the interaction $j_s\to j_{s+1}$ gives on this pair the flows of all $H\in C_c^\infty(\R^4)$ for the bracket $\alpha\{\cdot,\cdot\}_{j_s}+\beta\{\cdot,\cdot\}_{j_{s+1}}$, $\beta\neq0$. Let $a>0$ be small and $R$ large. Divide $\abs{X_j}\le R$ into squares of side $a$, and let $c(X_j)$ be the center of the square, smoothed in thin walls. The \emph{good event} is: $X_j$ is outside the walls and $\abs{X_i}\le R$ for all $i$ in the cycle.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{\arabic{enumi}.}}
\item \emph{Record.} Take $H$ linear in $X_{j_1}$, cut off beyond all the values that $X_{j_1}$ takes on the good event: $X_{j_1}\mapsto X_{j_1}+\Lambda c(X_j)$. On the good event $\nabla c=0$, so $X_j$ does not move, even if $\alpha\neq0$. If $\Lambda a>4R$ the images of the squares are disjoint, and a smooth function $D_1$, constant on each, gives $D_1(X_{j_1})=c(X_j)$.
\item \emph{Relay.} In the same way $X_{j_2}\mapsto X_{j_2}+\Lambda_2D_1(X_{j_1})$ and $D_2(X_{j_2})=c(X_j)$, up to $j_{p-1}$.
\item \emph{Recenter.} $X_j\mapsto X_j-D_{p-1}(X_{j_{p-1}})=X_j-c(X_j)$, of norm at most $a$.
\end{enumerate}
In the variable $X_j$ every $H$ that depends on $X_j$ is multiplied by a function equal to $1$ for $\abs{X_j}\le2R$ and to $0$ for $\abs{X_j}\ge3R$, and $\abs{D_s}\le CR$ with $C$ independent of $a$, of the walls and of the $\Lambda$'s: even outside the good event, $X_j$ does not move if it is outside a disk of radius $CR$, and stays in it otherwise. The good event has probability as close to $1$ as we wish: $R$ large, then thin walls, the grid being translated so that the walls carry little probability. By Lemma~\ref{lem:classicalmaps} finite sequences realize these maps up to convergence in distribution; they use only variables in $\cC_0$, whose joint distribution is transported (Lemma~\ref{lem:pointwise}). Hence $b_j(\alpha)=0$.
\end{proof}
This does not contradict Gromov's non-squeezing theorem~\cite{Gromov}: that theorem concerns the image of a whole ball, whereas $w_\alpha$ ignores a mass $1-\alpha$, and a standard deviation can be small although a small mass stays at a bounded distance.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}\textup{(i)}]
Let $\kappa_\alpha\h_j$ be the infimum of $w_\alpha(q)w_\alpha(p)$ over all density operators with $[\hat q,\hat p]=\ii\h_j$; it is proportional to $\h_j$ by scaling. The lower bound is Theorem~\ref{thm:preparations}(i).

\emph{Value of $\kappa_\alpha$} (Landau and Pollak~\cite[Theorem~2]{LandauPollak}; see also \cite[Eqs.~(9) and~(10)]{LinLiWangWu}). Let $P=1_I(\hat q)$, $P'=1_J(\hat p)$ and $s=\norm{PP'}$. Then $s^2=\lambda_0(c)$ with $c=\abs I\abs J/(4\h_j)$, and $s^2\le\abs I\abs J/(2\pi\h_j)$ (Hilbert--Schmidt norm). If $q\in I$ and $p\in J$ each have probability greater than $\alpha$, then $2\alpha<\tr\rho(P+P')\le1+s$. Conversely, let $f$ be a unit vector with $PP'Pf=s^2f$ and $f'=P'f/s$. In the state proportional to $f+f'$ both probabilities equal $(1+s)/2$, which exceeds $\alpha$ as soon as $s>2\alpha-1$. Since $\lambda_0$ is continuous and strictly increasing, $\kappa_\alpha\h_j$ is the value of $\abs I\abs J$ for which $\lambda_0(c)=(2\alpha-1)^2$.

\emph{Upper bound, initial preparation in $\cPt$.} Let $i$ be quantum and involved with $j$ in one interaction. Let $\sigma=\sum s_m|e_m\rangle\langle e_m|$ be a finite-rank state of $j$, $(v_n)$ an orthonormal basis of the pair $\{j,i\}$ and $f_{mn}$ orthonormal vectors of $i$. The isometry $v_n\mapsto\sum_m\sqrt{s_m}\,e_m\otimes f_{mn}$ is a strong limit of unitaries, and gives $j$ exactly the state $\sigma$, whatever the initial state. By Lemma~\ref{lem:uniform} with $S=\{j,i\}$, finite sequences make the reduced states converge in trace norm on average over $X_\cC$, hence the distributions of $q_j$ and $p_j$ converge. Finite-rank states are dense, and $w_\alpha$ is upper semicontinuous for convergence in distribution since $I$ is open.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}\textup{(iii)}]
If $j$ is quantum, $b_j(\alpha)\ge\kappa_\alpha\h_j$. Let $j$ be classical. The degrees of freedom that influence $j$, directly or not, are not influenced by it. They are classical and have with $j$ a joint distribution with a density (Theorem~\ref{thm:preparations}(ii)). Their trajectory does not depend on $X_j$. Given their initial values $y$, $X_j$ undergoes an area-preserving map. Let $f(x|y)$ be the initial conditional density of $X_j$. For sets $A_y$ of area at most $\eta$ and every $T$, the average over $y$ of $P(X_j\in A_y|y)$ is at most $T\eta+P(f(X_j|y)>T)$, hence at most some $M(\eta)$ with $M(\eta)\to0$ as $\eta\to0$. If $P(q_j\in I)$ and $P(p_j\in J)$ exceed $\alpha$, then $2\alpha-1<P(X_j\in I\times J)\le M(\abs I\abs J)$, and $\abs I\abs J$ is bounded below by a constant that depends only on $\alpha$ and on the initial preparation.
\end{proof}

\paragraph{Further operations.}
Parts (i) and (ii) remain true when operations are added, as long as $\cP$ is stable under them and satisfies \Prob. Theorem~\ref{thm:preparations}(i) holds for every preparation in $\cP$, so the lower bound persists, and the former sequences already approach it; an infimum equal to zero stays zero. The same holds for Theorem~\ref{thm:sd}(i) and (ii). Quadratic couplings alone do not suffice (Section~\ref{sec:discussion}). But let $j$ be classical, let $i$ be classical or in no regular interaction, and let a symplectic coupling $M$ between $j$ and $i$, available with its inverse, neither preserve nor exchange their planes, and let a regular interaction involve and act on $j$ alone. After a rotation of $j$, both components of $M^{\mathsf T}(\ell,0)$ are nonzero. On $\cPt$, $M^{-1}\Phi_tM$ then acts as a regular interaction that involves and acts on both, with linear profiles. The proof of part (ii) uses only this action on $\cPt$ and a joint distribution of $X_j$ and $X_i$. The latter exists, with a density. Indeed $M$ preserves the norm, so $\cW$ now contains the kicks of $M^{-1}\Phi_tM$, whose profiles are linear and nonzero on $j$ and on $i$. The proof of Theorem~\ref{thm:preparations}(ii) uses nothing but such kicks. Repeat it with two blocks, $X_j$ and $X_i$, without associated variables. Then Lemma~\ref{lem:classicalmaps} applies, there is a return, and $b_j(\alpha)=0$ for initial preparations in $\cPt$. The next paragraph extends this to all of them. (On singular preparations $M^{-1}\Phi_tM$ need not commute with all the maps required in \Int, and we do not use it there.)

\paragraph{Arbitrary initial preparations.}
We now remove the condition $\omega\in\cPt$ in parts (i) and (ii), and in Theorem~\ref{thm:sd}(i) and (ii) when second moments are finite. Lower bounds hold for every preparation. For the upper bounds let $\omega_y$ be the translate of $\omega$ by $y\in\R^{2N}$ and $\bar\omega\in\cPt$ the mixture of the $\omega_y$ with Gaussian weight. \emph{For every sequence $M$ made of the maps in \Local, of interactions and of invertible linear couplings, $\chi_{M\bar\omega}$ is the average of the $\chi_{M\omega_y}$.} Indeed, after each interaction the output of the mixture and the mixture of the outputs have the same characteristic function, square-integrable, hence still the same after the next one (\Norm\ and Lemma~\ref{lem:phase}). Moreover $M$ preceded by the translation $y$ is a finite sequence. If further operations are allowed, these sequences still suffice, and the lower bounds hold for all.
\begin{itemize}
\item \emph{Widths, $j$ classical.} Let $I,J$ be small intervals and $M$ such that $P(q_j\notin I)+P(p_j\notin J)\le1-\alpha-\delta$, $\delta>0$, for $M\bar\omega$. This is an average over $y$, so at least one $y$ does as well.
\item \emph{Widths, $j$ quantum.} The state $f+f'$ above is pure. Let $e$ be a pure state with $w_\alpha(q)w_\alpha(p)\le\kappa_\alpha\h_j+\eta$, and $M$ such that $\langle e|\rho_j|e\rangle\ge1-\delta$ for $M\bar\omega$. At least one $y$ does as well; its state is within $2\sqrt\delta$ of $e$ in trace norm, and $w_\alpha$ is upper semicontinuous.
\item \emph{Standard deviations.} $\bar\omega$ has finite moments, and $\langle q_j^2+p_j^2\rangle$ after $M\bar\omega$ is the average over $y$ of its values after $M\omega_y$. At least one $y$ gives a value no larger, and $2\Delta q_j\Delta p_j\le\langle q_j^2+p_j^2\rangle$.
\end{itemize}
This does not say how a classical interaction acts on a point mass. Part (iii) does need $\omega\in\cPt$: a classical point mass has zero widths.

\subsection{Standard deviations}\label{app:sd}
Write $J_j=\frac12(q_j^2+p_j^2)$, and $\hat J_j$ for the corresponding operator. Condition \Mom\ holds on $\cPt$ for every classical regular interaction, and for $V_r$ Lipschitz. The Lipschitz condition is not necessary. For $V_r=\abs{\sin u}^{3/4}$ the integral of $\abs{V_r'}^2$ over an interval of length $1$ is bounded, and on each such interval $\sup\abs\psi^2\le2\int(\abs\psi^2+\abs{\psi'}^2)$, so $V_r'\psi$ is square-integrable whenever $\psi$ and $\psi'$ are. On the other hand, as soon as some preparation has finite second moments, \Mom\ fails for $V_r=\sum_n2^{-n/2}\cos(2^nu)$, which is continuous but not in $H^1_{\mathrm{loc}}$ (Lemma~\ref{lem:sobolev}): the coefficients $2^{n/2}$ of its derivative are not square-summable. For some potentials the value $\h_j/2$ itself is then lost: Section~\ref{app:nomoments} gives an example.

The next lemma is the property called passivity by Pusz and Woronowicz~\cite{PuszWoronowicz}; we include the short proof.
\begin{lemma}[passivity]\label{lem:passive}
Consider one degree of freedom. \textup{(i)} No area-preserving map lowers $\langle J\rangle$ below $s^2$ from the round Gaussian of variance $s^2$. \textup{(ii)} No unitary does so from the round Gaussian state of variance $s^2\ge\h/2$, whose covariance matrix is $s^2\,\mathrm{Id}$.
\end{lemma}
\begin{proof}
(i) The density decreases with $J$. Among sets of equal area, $\{J\le t\}$ has the largest mass, so $P(J(\Phi X)\le t)\le P(J(X)\le t)$; integrate over $t$. (ii) The weights $p_m=(1-z)z^m$, $z=(s^2-\h/2)/(s^2+\h/2)$, decrease. For a projector $P$ of rank $n$, $\tr(U\rho U^*P)=\sum p_md_m$ with $0\le d_m\le1$ and $\sum d_m=n$ is at most $\sum_{m<n}p_m$. Take $P=1_{\hat J\le t}$ and integrate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sd}\textup{(ii)} and \textup{(iii)}]
(ii) Use the same sequence. Outside the good event $\abs{X_j}$ is unchanged or at most $CR$, so $2\langle J_j\rangle\le a^2+CR^2P(\text{bad})+\mathbb E[\abs{X_j}^2;\abs{X_j}>R]$, and $R^2P(\abs{X_i}>R)\to0$. Dominated convergence applies, by the bound in Lemma~\ref{lem:classicalmaps}. For general initial preparations use the paragraph above.

(iii) By translations and $\SL(2,\R)$, the infimum of $\Delta q_j\Delta p_j$ is that of $\langle J_j\rangle$. If $j$ is classical, apply Lemma~\ref{lem:passive}(i) given the initial values of the degrees of freedom that influence $j$. If $j$ is quantum, no other quantum degree of freedom is involved with it. The initial preparation is a joint distribution of all the variables that are not quantum, times a density operator, and finite sequences keep the form described in the converse part of Theorem~\ref{thm:classification}. Given the initial values of all these variables, the state of $j$ is therefore $U\rho U^*$, with $\rho$ the initial Gaussian state; the state of $j$ is a mixture of these. Apply Lemma~\ref{lem:passive}(ii).
\end{proof}

\paragraph{Quantum case: drawing the translations at random.}
The lower bound in Theorem~\ref{thm:sd}(i) is Robertson's inequality. For the value $\h_j/2$, let $r$ satisfy \Mom\ and involve $j$ and $i$, both quantum. An initial preparation with finite second moments that is not in $\cPt$ is first smoothed, as in the paragraph above on arbitrary initial preparations: the mixture is in $\cPt$, its second moments are finite, and we may argue on it. Take coordinates with $\ell_{rj}\cdot X_j=q_j$ for the degrees of freedom involved, let $K'\supset\{i,j\}$ be those that are quantum, and set
\[
 \norm\psi_{\mathcal D}^2=\norm\psi^2+\sum_{K'}\bigl(\norm{\hat q\psi}^2+\norm{\hat p\psi}^2\bigr).
\]
A state $\sum\lambda_m|\psi_m\rangle\langle\psi_m|$ has finite second moments if and only if $\sum\lambda_m\norm{\psi_m}_{\mathcal D}^2<\infty$. Classical variables $X_\cC$ that are involved add to $\hat Q_r$ a number $a=\ell_\cC\cdot X_\cC$, and $\abs{X_\cC}$ is square-integrable. We add $\abs{X_\cC}^2\norm\psi^2$ to the norm, so that one norm serves for all the kicks of a sequence, whose wave vectors on $\cC$ stay bounded. The constants $C$ below do not depend on $X_\cC$. The convergence is for each fixed $X_\cC$; it then holds on average, by dominated convergence. By Theorem~\ref{thm:preparations}(iii), the preparation gives for each value of the classical variables a state on $K'$, a partial trace of the state of the component.

\begin{lemma}\label{lem:sobolev}
Assume \Mom, and that some preparation has finite second moments. Then $V\in H^1_{\mathrm{loc}}(\R)$ and $\int_y^{y+1}\abs{V'}^2\le C(1+y^2)$.
\end{lemma}
\begin{proof}
Smooth the initial preparation; its moments stay finite, and $Q_r$ has a continuous density $f>0$. Let $t_0$ be the duration in \Mom. We smooth the preparation in two steps, first in all directions, then along $Q_r$ alone. The result is a Gaussian mixture over $y$ of the translates, along $Q_r$, of one preparation in $\cPt$. The translation can be made on a quantum degree of freedom. Fix the classical variables at a value for which what follows holds, as it does for almost every value. Let $\rho$ be the state there and $\psi=\rho^{1/2}h$ with $h$ a Hermite function, chosen so that $\psi\neq0$; since $\rho=\sum_h|\rho^{1/2}h\rangle\langle\rho^{1/2}h|$, these vectors carry the second moments. By Fubini's theorem, on almost every line in the direction of $Q_r$ and for almost every $y$, $\psi(\cdot-y)$ and $\ee^{-\ii t_0V}\psi(\cdot-y)$ are locally $H^1$. Fix such a line on which $\psi$ does not vanish on an interval $I$. For almost every $y$, $\ee^{-\ii t_0V}$ is locally $H^1$ on $I+y$, hence so is $V$, which is continuous; these intervals cover $\R$. The interaction changes $\hat p_j$ into $\hat p_j-\h_jt_0V'(\hat Q_r)$, up to sign, and \Mom\ gives $\int\abs{V'}^2f<\infty$. Let $A(y)=\int\abs{V'(u+y)}^2f(u)\dd u\ge\min_{[0,1]}f\cdot\int_y^{y+1}\abs{V'}^2$. If $A(y)/(1+y^2)$ were unbounded, choose $A(y_m)\ge4^m(1+y_m^2)$ and draw the translation $y_m$ with weight proportional to $2^{-m}/(1+y_m^2)$: the moments are finite before and infinite after.
\end{proof}

\begin{lemma}\label{lem:random}
Make the assumptions of Lemma~\ref{lem:sobolev}. Let $f$ be a real Schwartz function, $V_f=\int V(\cdot+y)f(y)\dd y$ and $U=\ee^{-\ii tV_f(\hat Q_r)}$. Draw $y_1,\dots,y_n$ independently with density $\varpi(y)=c/(1+y^2)$, and let $V_n=\frac1n\sum(f/\varpi)(y_i)V(\cdot+y_i)$. Then conjugation by $U_n=\ee^{-\ii tV_n(\hat Q_r)}$ is realized by a finite sequence of operations, constant forces being compensated by translations, $\mathbb E\norm{U_n\psi}_{\mathcal D}^2\le C\norm\psi_{\mathcal D}^2$ and $\mathbb E\norm{(U_n-U)\psi}_{\mathcal D}^2\to0$.
\end{lemma}
\begin{proof}
By regularity $\abs{V(u)}\le C(1+\abs u)$, since $\abs{\ee^{\ii\xi u}-1}\le2(1+\abs u)\min(1,\abs\xi)$. The variance of a mean and Lemma~\ref{lem:sobolev} give
\[
 \mathbb E\abs{V_n-V_f}^2+\mathbb E\abs{V_n'-V_f'}^2\le\frac1n\int\frac{f^2}\varpi(y)\,[V^2+V'^2](u+y)\dd y ,
\]
and, for almost every $u$, $\int(f^2/\varpi)(y)V'(u+y)^2\dd y\le C(1+u^2)$. Now $\hat p_jU_n\psi=U_n(\hat p_j-\h_jtV_n')\psi$ and $\abs{V_f'}^2\le C(1+u^2)$, which gives the first bound. For the difference, $(U_n-U)\hat p_j\psi\to0$ in mean square because $\abs{U_n-U}\le\min(2,\abs t\abs{V_n-V_f})$; the same holds for $(U_n-U)V_f'\psi$ and $(U_n-U)\hat q_j\psi$. The term $U_n(V_n'-V_f')\psi$ is controlled by the variance.
\end{proof}
For products, draw afresh for each interaction:
\[
 \mathbb E\norm{(U_n^2U_n^1-U^2U^1)\psi}_{\mathcal D}^2\le2C\,\mathbb E\norm{(U_n^1-U^1)\psi}_{\mathcal D}^2+2\,\mathbb E\norm{(U_n^2-U^2)U^1\psi}_{\mathcal D}^2\to0 .
\]
It remains to sum over the state. Write it, for each value of the classical variables, as $\sum_h|\rho^{1/2}h\rangle\langle\rho^{1/2}h|$, and let $e_n^2$ be the sum over $h$ of $\norm{(U_n-U)\rho^{1/2}h}_{\mathcal D}^2$, integrated over the classical variables. The bounds above dominate the mean of each term by a multiple of $\norm{\rho^{1/2}h}_{\mathcal D}^2$, whose sum is finite, so $\mathbb E\,e_n^2\to0$. Some draw thus has $e_n^2\le2\,\mathbb E\,e_n^2$, for all the vectors at once, and by the triangle inequality it changes $\langle\hat J_j\rangle^{1/2}$ by at most $e_n$.

\begin{proof}[Proof of Theorem~\ref{thm:sd}\textup{(i)}]
Fix the state and the desired exchange, then approximate in three steps. Only the interaction $r$ and its conjugates are used. 

\noindent(1) \emph{The exchange by a finite product of kicks.} Follow the proof of Lemma~\ref{lem:unitaries} in the space $\mathcal D$ with its norm. There $\norm{D(L)}_{\mathcal D}\le C(1+\abs L)$, and $D(L)$ is strongly continuous in $L$, since $\hat q_jD(L)$ and $\hat p_jD(L)$ differ from $D(L)\hat q_j$ and $D(L)\hat p_j$ by multiples of $\abs L\,D(L)$. So the Riemann sums of $H=\int\kappa(L)D(L)\dd L$, $\kappa$ Schwartz, converge strongly in $\mathcal D$ with a bound in terms of $\int\abs{\kappa(L)}(1+\abs L)\dd L$. Their exponentials converge as well, by the power series. For each of these finite sums Trotter's formula holds in the operator norm of $\mathcal D$. Wave-vector components that must be zero are limits of nonzero ones, by the same strong continuity.

\noindent(2) \emph{Each kick by $\ee^{-\ii tV_R}$, with $V_R=V_{f_R}$.} Replace $V_R$ by $V_R-V_R(0)$, which multiplies the unitary operator by a phase and does not change what it does to a state. $V_R'$ is bounded by a constant times an average of $\abs{\xi'z(\xi')}$ over a compact window away from $\xi'=0$, hence bounded in $R$. As $\xi$ is a Lebesgue point of $z$, it is one of $\xi'z(\xi')$ too, so $V_R-V_R(0)$ and $V_R'$ both converge uniformly on compact sets. This gives strong convergence in $\mathcal D$, with uniformly bounded operators.

\noindent(3) \emph{The averages by draws.} This finite product being fixed, hence $R$ too, draw the translations at random: by Lemma~\ref{lem:random} and the estimate that follows it, the mean of $e_n^2$ tends to $0$ for the given state, and we choose one realization. No uniform bound is required of realizations.

Let $h_m$ be the Hermite basis of $j$ and $h_n$ the product Hermite basis of all of $K'\setminus\{j\}$, numbered by one index $n$. Let $U$ exchange $h_m\otimes h_n$, $(m,n)\in F$ finite, $m\ge1$, with $h_0\otimes h_{l_{mn}}$, where the $l_{mn}$ are distinct and large enough; $U=\ee^{\ii H}$ with $H=\frac\pi2\sum|e-f\rangle\langle e-f|$. With $p_{mn}$ the initial weights, we have after $U$
\[
 \langle\hat J_j\rangle-\tfrac12\h_j=\h_j\Bigl[\sum_{(m,n)\notin F}m\,p_{mn}+\sum_Fm\,p_{0,l_{mn}}\Bigr],
\]
which is as small as we wish.
\end{proof}

\subsection{Without condition \texorpdfstring{\Mom}{(Moments)}}\label{app:nomoments}
Condition \Mom\ enters only in the exact value $\h_j/2$. Can it simply be dropped? The following example shows that it cannot. Its potential is continuous but oscillates fast at small scales, and, for the mixed Gaussian states used below, any finite sequence that changes the first degree of freedom by more than a map in \Local\ leaves it with infinite second moments. To end with finite ones, a sequence must leave this degree of freedom as it was, up to a map in \Local, and then no spread is removed.

\begin{proposition}[an example without \Mom]\label{prop:nomoments}
There is a bounded continuous function $V$ with the following property. Let two quantum degrees of freedom with $\h_1=\h_2=1$ have a single interaction, up to the maps in \Local: the regular interaction through $q_1+q_2$ with potential $V$. Let the initial preparation be a product of two round Gaussian states of variance $s^2$, $s^2\ge\frac12$. Then $b_1^{\sd}=s^2$, although influence returns to $1$.
\end{proposition}
When $s^2>\frac12$, the bound of standard deviations is thus larger than $\h_1/2$ and depends on the initial preparation. Overall widths behave differently: $b_1(\alpha)=\kappa_\alpha$ by Theorem~\ref{thm:criterion}(i). Finite sequences do bring the product of the widths close to the quantum value. But if $s^2>\frac12$, the degree of freedom $1$ then ends with infinite second moments. Indeed, the proof shows that every sequence after which they are finite leaves $1$ in a Gaussian state with $\Delta q_1\,\Delta p_1\ge s^2$; its widths are proportional to its standard deviations, so their product is at least $2s^2$ times that of a pure round Gaussian state, hence at least $2s^2\kappa_\alpha$. This is one example. It does not say for which potentials the value $\h_j/2$ is reached.

\begin{proof}
\emph{Idea.} Displace the first degree of freedom by $w$. If the second moments are finite, the sequence changes by an amount of order $\abs w$. A potential that oscillates fast enough can change by much more, up to the order $\abs w^{3/4}$, unless the contributions of its different uses cancel. We show that they must cancel at every frequency, and that the sequence then does nothing to the first degree of freedom.

\emph{The potential.} For $n\ge1$ let $R_n=2^{n^2}$, $a_n=R_n^{-3/4}/n$ and
\[
 V(u)=\sum_{n\ge1}a_n\sum_{k=1}^n\cos(\lambda_{nk}u),\qquad \lambda_{nk}=R_n+k\,R_n^{7/8}+k^{3/2}.
\]
The series converges absolutely, and $\that(\xi,x)=\ii\sin(\xi(x_1+x_2)/2)$, with $\nu$ the sum of the masses $a_n$ at the points $\pm\lambda_{nk}$. So the interaction is regular, and by the converse part of Theorem~\ref{thm:classification} the system exists. We use three properties.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item $\abs{V(u+y)-V(u)}\le C\abs y^{3/4}$. Indeed the term $n$ contributes at most $CR_n^{-3/4}\min(1,R_n\abs y)$, and these bounds have the required sum over $n$.
\item Two frequencies of the block $n$ differ by at least $R_n^{7/8}$; all of them are equal to $R_n(1+o(1))$ as $n\to\infty$, uniformly in $k\le n$, and $R_{n+1}/R_n\to\infty$.
\item For every real $v\neq0$, $\frac1n\sum_{k=1}^n\ee^{\ii v\lambda_{nk}}\to0$ as $n\to\infty$. By van der Corput's inequality it is enough that, for each fixed integer $l\ge1$, the average over $k\le n-l$ of $\ee^{\ii v(\lambda_{n,k+l}-\lambda_{nk})}$ tends to $0$. The term $lR_n^{7/8}$ gives a factor of modulus $1$. What remains is the average of $\ee^{\ii v((k+l)^{3/2}-k^{3/2})}$, whose phase grows like $\frac32vl\,k^{1/2}$; comparison with an integral shows that it is $O(n^{-1/2})$.
\end{enumerate}

\emph{Finite sequences.} Move all the maps in \Local\ to the end. Up to a phase, every finite sequence is $GU$, with $G$ in \Local\ and
\[
 U=U_m\cdots U_1,\qquad U_i=\ee^{-\ii t_iV(L_i\cdot\hat X+c_i)},
\]
where both components of $L_i\in\R^4$ are nonzero. Let $L'\in\R^2$ be the first component of $L\in\R^4$. Since $V$ is even we may change $(L_i,c_i)$ into $(-L_i,-c_i)$, and we choose the signs so that the first nonzero coordinate of $L'_i$ is positive. Hence $L'_i\neq-L'_{i'}$ for all $i,i'$.

\emph{What finite second moments give.} Suppose that $q_1,p_1$ have finite second moments after the sequence. They also have them before $G$. If $s^2=\frac12$ there is nothing to prove, since $b_1^{\sd}\ge\frac12$. If $s^2>\frac12$ the initial state gives a positive weight to every product $\psi$ of two Hermite functions, so $\psi$ and $U\psi$ are both in the domains of $\hat q_1$ and $\hat p_1$. For $w\in\R^2$ let $T_w$ be the unitary such that $T_w\hat X_1T_w^*=\hat X_1+w$, and $U^w=T_wUT_w^*$. Then
\begin{equation}\label{eq:lipschitz}
 \norm{(U^w-U)\psi}\le\norm{(T_w^*-1)\psi}+\norm{(T_w-1)U\psi}\le C_\psi\abs w .
\end{equation}

\emph{First order in the change of the potential.} In $U^w$ the argument of $V$ in the factor $i$ is shifted by $L'_i\cdot w$. By (a) each factor changes by $O(\abs w^{3/4})$ in norm. Expanding the product,
\[
 U^w-U=\Lambda(w)+O(\abs w^{3/2}),\qquad
 \Lambda(w)=-\frac\ii2\sum_{n,k}a_n\sum_{\pm}\sum_L\bigl(\ee^{\pm\ii\lambda_{nk}L'\cdot w}-1\bigr)F_L(\pm\lambda_{nk}),
\]
where the last sum is over the distinct vectors among the $L_i$ and, with $D(k)=\ee^{\ii k\cdot\hat X}$,
\[
 F_L(\lambda)=\sum_{i\,:\,L_i=L}t_i\,\ee^{\ii\lambda c_i}\,(U_m\cdots U_{i+1})\,D(\lambda L)\,(U_i\cdots U_1).
\]
The error is in operator norm. As $\Lambda$ is bounded, \eqref{eq:lipschitz} gives $\norm{\Lambda(w)\psi}\le C_\psi\abs w$ for all $w$, with another constant.

\emph{One frequency at a time.} Fix $\ell$ among the $L'_i$. Seen as a function of $w$, $\Lambda$ contains the frequencies $0$ and $\pm\lambda_{n'k'}L'_i$. By (b) and the choice of signs there is $c>0$ such that, for $n$ large, all of them except $\lambda_{nk}\ell$ itself are at distance greater than $\rho_n=cR_n^{7/8}$ from $\lambda_{nk}\ell$. Let $\phi$ be a Schwartz function on $\R^2$ of integral $1$ whose Fourier transform is supported in the unit disk. Integrating $\Lambda(w)\psi$ against $\rho_n^2\,\phi(\rho_nw)\,\ee^{-\ii\lambda_{nk}\ell\cdot w}$ keeps only the terms of frequency $\lambda_{nk}\ell$, and the result has norm at most $C'_\psi/\rho_n$. Dividing by $a_n/2$,
\begin{equation}\label{eq:onefrequency}
 \Bigl\lVert\sum_{L\,:\,L'=\ell}F_L(\lambda_{nk})\psi\Bigr\rVert\le C''_\psi\,n\,R_n^{3/4-7/8}\to0,\qquad\text{uniformly in }k\le n .
\end{equation}

\emph{One vector at a time.} Several $L$ can have the same first component $\ell$. To separate them, set $G_L(\lambda)=D(-\lambda L)F_L(\lambda)$. As $V$ is an absolutely convergent sum of exponentials, each $U_i$ is an absolutely convergent sum of multiples of operators $D(\cdot)$. Conjugating these by $D(-\lambda L)$ multiplies them by exponentials in $\lambda$, so
\[
 G_L(\lambda)=\sum_v\ee^{\ii v\lambda}\,g_v,\qquad\sum_v\norm{g_v}<\infty,
\]
a sum over countably many real $v$. Fix $L$ with $L'=\ell$ and multiply the sum in \eqref{eq:onefrequency} by $D(-\lambda L)$, $\lambda=\lambda_{nk}$. The term of $L$ becomes $G_L(\lambda)\psi$. That of another vector $M$ is, up to a phase, $D(\lambda(M-L))\,G_M(\lambda)\psi$. The vectors $G_M(\lambda)\psi$ stay in a compact set and $D(\lambda(M-L))$ tends weakly to $0$ as $\lambda\to\infty$, so this term tends weakly to $0$. Hence $G_L(\lambda_{nk})\psi\to0$ weakly as $n\to\infty$, uniformly in $k\le n$. Multiply by $\ee^{-\ii v\lambda_{nk}}$ and average over $k$: by (c) the average tends to $g_v\psi$. So $g_v\psi=0$ for every $v$ and every $\psi$. The $\psi$ form a basis, so $g_v=0$. Therefore every $F_L$ vanishes, and $\Lambda=0$.

\emph{Conclusion.} We now have $\norm{U^w-U}\le C\abs w^{3/2}$. Dividing a translation into $m'$ equal steps and using that each step preserves the norm,
\[
 \norm{U^w-U}\le m'\,\norm{U^{w/m'}-U}\le C\abs w^{3/2}\,m'^{-1/2}\to0\qquad(m'\to\infty).
\]
So $U$ commutes with every $T_w$, and it leaves the state of the first degree of freedom unchanged. Only $G$ acts on it. It turns the covariance matrix $s^2\,\mathrm{Id}$ into $s^2RR^{\mathsf T}$ with $\det R=1$, whence $\Delta q_1\,\Delta p_1\ge s^2$. The empty sequence gives equality.
\end{proof}
The interaction violates \Mom, as it must by Theorem~\ref{thm:sd}(i). The argument allows infinite second moments at intermediate steps, and says nothing about systems with further operations.

\section{Linear maps and further evolutions}\label{app:evolutions}
This appendix proves Proposition~\ref{thm:linear} and Theorem~\ref{thm:evolutions}. In each case the interactions already present supply enough preparations to test the new evolution, and positivity does the rest.

\begin{proof}[Proof of Proposition~\ref{thm:linear}]
Let $B=\frac12\sigma_\h$. The kicks with profile $\sin B$, conjugated by $M$, have profile $\sin B'$ with $B'(k,L)=B(M^{\mathsf T}k,M^{\mathsf T}L)$, for every $L$ such that no component of $L$ or of $M^{\mathsf T}L$ is zero. Since $B'(k+L,L)=B'(k,L)$, kicks with the same wave vector commute and add, so all the kicks with $\sin B+s\sin B'$ in place of $g(k\wedge L)$, $s\in\R$, are in $\cW$. Read one of them at $k=r\kappa/\lambda$ with the wave vector $\lambda L$ and a random phase, and let $\lambda\to\infty$. The forms $B$ and $B'$ do not change, and $k\to0$. As in the proof of Theorem~\ref{thm:profiles}, $J_0(T[\sin(ar)+s\sin(a'r)])$ is a characteristic function, where $a=B(\kappa,L)$ and $a'=B'(\kappa,L)$. Small $T$ gives a function of negative type, $(\sin ar+s\sin a'r)^2$. Suppose that $a,a'\neq0$ and $\abs a\neq\abs{a'}$; changing the sign of $s$ we may take $a,a'>0$. The coefficient of $\cos((a-a')r)$ is $s$, minus $\frac12$ if $2a=\abs{a-a'}$, minus $s^2/2$ if $2a'=\abs{a-a'}$. It is positive for a suitable $s$, which is impossible. So $BB'(B^2-B'^2)=0$, an identity between polynomials, and $B'=\pm B$.
\end{proof}
The conclusion is known when $M$ preserves all Wigner functions \cite[Theorem~1]{DiasDeGossonPrata}, \cite[Theorem~25]{DiasPrata}. A coupling $M$ that is symplectic in the usual sense, before or after the reversals of Theorem~\ref{thm:classification}, only links quantum degrees of freedom with equal constants, even when they belong to different components. Indeed, conjugate by $M$ a kick on $j$ alone, with profile $\sin(\frac12\h_jx_j)$. The result has the profile $\sin(\frac12\h_j\sum_ik_i\wedge L_i)$, where $L$ is the image of the initial wave vector on $j$. For almost every such vector, $L$ has a nonzero component on each $i$ that $M$ links to $j$, that is, for which the corresponding block of $M$ is not zero. After conjugation by the maps in \Local, these components are arbitrary nonzero vectors. Restrict it to such an $i$ and add the profiles that $i$ already has: Theorem~\ref{thm:profiles} gives $\h_i=\h_j$. Nothing similar holds in the classical case: $X\mapsto2X$ preserves \Prob.

\begin{proof}[Proof of Theorem~\ref{thm:evolutions}\textup{(i)}]
Write $K=I$. As in Lemma~\ref{lem:phase}, whose proof uses here only mixtures, the norm and continuity in $t$, $T=T_t$ is unitary on Hilbert--Schmidt operators. It maps states to states (Theorem~\ref{thm:preparations}(i)). Let $\rho$ be a Gaussian-smoothed state in $\cPt(K)$. By Theorem~\ref{thm:preparations}(iii) and Lemma~\ref{lem:uniform}, $U\rho U^*$ is, for every unitary $U$ of $K$, a limit in trace norm of elements of $\cPt(K)$. Let $p_0$ be its largest eigenvalue and $\psi$ a unit vector. Unitaries $U_n$ send the first eigenvector to $\psi$ and push the others to infinity: $U_n\rho U_n^*\to p_0|\psi\rangle\langle\psi|$ weakly. $T$ is weakly continuous and $T(U_n\rho U_n^*)\ge0$ has trace at most $1$, so $T(|\psi\rangle\langle\psi|)\ge0$. Let $(\psi_m)$ be an orthonormal basis with $\psi_0=\psi$ and $\sum p_m|\psi_m\rangle\langle\psi_m|=U\rho U^*$. Then $\sum p_m\tr T(|\psi_m\rangle\langle\psi_m|)\le1$, while each trace is at least the Hilbert--Schmidt norm, which is $1$. So there is equality when $p_m>0$, in particular for $\psi$. An operator $\ge0$ of trace $1$ and norm $1$ is a projector of rank $1$. $T$ preserves scalar products, hence transition probabilities, and Wigner's theorem applies (see Bargmann~\cite{BargmannWigner}); $T_t=T_{t/2}^2$ excludes the antiunitary case. $T_t$ is strongly continuous (Lemma~\ref{lem:phase}), so $t\mapsto\abs{\langle\varphi|U_t\psi\rangle}^2$ is continuous, and the theorems of Bargmann~\cite{BargmannRay} and Stone~\cite{Stone} conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:evolutions}\textup{(ii)}]
As in (i), $T=T_t$ extends to a unitary operator on $L^2(\R^{2I})$, with inverse $T_{-t}$. $T$ and $T^{-1}$ map densities of preparations to nonnegative densities of mass $1$ (Theorem~\ref{thm:preparations}(ii)).

\emph{Positivity.} Let $f_0$ be the density of a Gaussian-smoothed preparation: smooth and positive everywhere. In the plane of each $j$, a regular interaction that acts on $j$ and involves only degrees of freedom in $I$ gives, the other wave vectors tending to $0$, kicks carried by $\{j\}$. The shears $q\mapsto q+sf(p)$, then $p\mapsto p+sh(q)$, with $f,h$ smooth, periodic of large period, and zero exactly on a repeated interval, are in $\cW$; a translation provides the mean of $f$ or $h$, which no kick gives. The images of $f_0$ are $L^2$ limits of restrictions of preparations in $\cP$ (Lemma~\ref{lem:sections} with $S=I$, since these sequences involve only $I$). A point of the repeated box does not move; every other point goes to infinity as $s\to\infty$. So the images of $f_0$ tend weakly to $f_01_{\text{repeated box}}$, then, as the period tends to infinity, to $f_01_B$ for any box $B$. $T$ is weakly continuous, so $T(f_01_B)\ge0$. Positive combinations of the $f_01_B$ are dense in $L^2_+$, hence $T\ge0$ and $T^{-1}\ge0$.

\emph{Form.} $T$ is an order isomorphism of $L^2$, so it preserves disjointness of supports. If $Tf_0$ vanished on a set of positive measure, $T^{-1}$ would send a nonzero function carried by this set to a function disjoint from $f_0>0$, which is impossible. So $Tf_0>0$ almost everywhere, and $f\mapsto T(f_0f)/Tf_0$ is a unitary order isomorphism from $L^2(f_0^2\dd X)$ to $L^2((Tf_0)^2\dd X)$ that fixes $1$. It maps indicators to indicators. Transport in this way all the partitions into dyadic cubes at once. Outside one null set the images are nested consistently, so each point of the target determines a decreasing sequence of cubes, hence a point, the one common to their closures; call it $\tau(X)$. It can fall on a face of a cube only for $X$ in a null set. Indeed, such an $X$ belongs, for every $\varepsilon>0$, to the images of dyadic cubes of side less than $\varepsilon$ that touch the hyperplane of this face; the total measure of these images for $(Tf_0)^2\dd X$ is that of the cubes for $f_0^2\dd X$, which tends to $0$ with $\varepsilon$, and there are countably many such hyperplanes. So the inverse image under $\tau$ of each dyadic cube, hence of each measurable set, is its transported set. The same holds for $T^{-1}$, and the composition of the two maps leaves every dyadic cube invariant, so it is the identity almost everywhere. This gives a bijection $\tau$ modulo null sets. So $Tf=\beta\cdot f\circ\tau$ with $\beta>0$. As $\tau$ carries $(Tf_0)^2\dd X$ to $f_0^2\dd X$ and both functions are positive, $\tau$ carries null sets to null sets both ways. Let $J$ be the density of the image of the volume under $\tau$. Isometry gives $J\cdot(\beta\circ\tau^{-1})^2=1$. Conservation of the mass gives $\int f_0\gamma=\int f_0$ with $\gamma=J\cdot\beta\circ\tau^{-1}=J^{1/2}$.

\emph{$\gamma=1$.} Every translate of $f_R(X)=f_0(R^{-1}X)$, $R\in\SL(2,\R)^I$, is the density of a preparation, so its image has mass $1$: $\check f_R*(\gamma-1)=0$ with $\check f_R(X)=f_R(-X)$. Since $f_0$ is bounded below on every ball, $\gamma$ has bounded mass on unit balls. For a Gaussian $h$, $\upsilon=h*(\gamma-1)$ is bounded and $\check f_R*\upsilon=0$. The transforms of the $f_R$ have no common zero, because some $R$ brings $R^{\mathsf T}k$ near $0$, where the transform of $f_0$ is nonzero. By Wiener's Tauberian theorem $\upsilon=0$ for every $h$, so $\gamma=1$ and $J=\beta=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:evolutions}\textup{(iii)}]
\emph{We recover \textup{(i)} and \textup{(ii)} without assuming that the interaction acts on $\cPt(I)$.} By Lemma~\ref{lem:phase} the multiplier $\ee^{\ii t\theta(u,x)}$ concerns only the degrees of freedom in $I$: $\mathcal U_t=T_t\otimes1$ with $(T_t)$ a strongly continuous unitary group on $L^2(\R^{2I})$. Let $\omega$ be Gaussian-smoothed and $M$ a finite sequence: carried by $I$ in case (ii); in case (i), a sequence of Lemma~\ref{lem:uniform}, carried by $I\cup\cC$ with $\cC=\cC_I$ and leaving $X_\cC$ unchanged. \emph{Then $T_t$ maps the restriction to $I$ of $\chi_{M\omega}$ to that of $\chi_{\Phi_tM\omega}$.} In case (ii) this is Lemma~\ref{lem:sections} with $S=I$. In case (i) that lemma with $S=I\cup\cC$ gives the equality for almost every $k_\cC$. The restriction of $\chi_{M\omega}$ to $I\cup\cC$ is $k_\cC\mapsto\int\ee^{\ii k_\cC\cdot X_\cC}\rho^M_{X_\cC}\dd\lambda$, with $\rho^M_{X_\cC}$ a state of $I$. It is continuous in $k_\cC$ in trace norm, so its image under $T_t$ is continuous in Hilbert--Schmidt norm. The function $\chi_{\Phi_tM\omega}$, continuous and bounded, is continuous against every Schwartz function of $k_I$. The equality therefore holds at $k_\cC=0$. The proofs of (i) and (ii) apply $T$ and $T^{-1}$ only to such restrictions and to their limits, and use only that the image comes from a preparation in $\cP$. They give $T_t\rho=U_t\rho U_t^*$, or $T_t$ composition with a map $\tau_t$.

It remains to find the form. The multiplier does not concern the degrees of freedom of $I$ that the interaction does not involve. In case (i), $T_t$ thus commutes with left multiplication by every bounded operator $1\otimes A$ on them; hence so does $U_t$, which is of the form $U'_t\otimes1$. In case (ii), $T_t$ commutes with multiplication by every bounded function of these variables, so $\tau_t$ does not change them. From now on we consider only the degrees of freedom that are involved.

\emph{Case \textup{(i)}.} In the representation in which $\hat u_j=\ell_j\cdot\hat X_j$ are multiplications, the kernel $\rho(u,u')$ is multiplied by $\ee^{\ii t\theta(\sum(u_j+u'_j)/2,\,((u'_j-u_j)/\h_j)_j)}$, so $T_t$ commutes with $\rho\mapsto f(\hat u)\rho$ for bounded $f$. As $T_t\rho=U_t\rho U_t^*$, $U_t$ commutes with $f(\hat u)$, hence is a multiplication, and $\hat H=h(\hat u)$ with $h$ real measurable (Stone). $T_t$ commutes with the translations by $v$ with $\sum v_j=0$. As $\hat H$ is unique up to a constant, $h(u+v)-h(u)=c(v)$ for almost every $u$. Averaging $\arctan(h(u+v)-h(u))$ over $u$ with a fixed density gives $\arctan c(v)$, so $c$ is measurable; it is additive, hence linear. For some $\beta$, $h-\beta\cdot u$ is thus invariant under each of these $v$, for almost every $u$. By Fubini's theorem it is constant on almost every plane $\sum u_j=\text{const}$: $h(u)=V(\sum u_j)+\beta\cdot u$.

\emph{Case \textup{(ii)}.} $T_t$ commutes with multiplication by every bounded function of the $u_j=\ell_j\cdot X_j$ (a translation of $k_j$ along $\ell_j$, which changes neither $x$ nor the form of the multiplier), so $\tau_t$ preserves each $u_j$. It commutes with the translations by $y$, $\ell\cdot y=0$, so, by the same use of Fubini's theorem, the other displacements depend only on $Q_r$. For each rational $t$ and almost every $u$, $\ee^{\ii t\theta(u,x)}=\ee^{\ii d_t(u)\cdot x}$ for almost every $x$. A continuous character determines its slope, so $d_{s+t}=d_s+d_t$ and $d_t=td_1$ for rational $t$ and almost every $u$. Hence $t(\theta(u,x)-d_1(u)\cdot x)\in2\pi\Z$ for all $t=1/n$, so $\theta(u,x)=d_1(u)\cdot x$ almost everywhere, and $F_{rj}=-(d_1)_j$.
\end{proof}
\emph{Scope.} Nothing is said about a classical system in which some degree of freedom is not acted on, or only by an interaction that also involves degrees of freedom outside it; nor about a system all of whose interactions are irregular; nor about an irregular interaction that links a quantum component to other degrees of freedom.

\section{Momentum, joint distributions, and Bell correlations}\label{app:tests}
This appendix proves the three corollaries of Sections~\ref{sec:tests} and~\ref{sec:momentum}. The first two move the initial mixture into well-chosen states; the third reads the conservation of momentum on the phase function.

\begin{proof}[Proof of Corollary~\ref{cor:joint}]
(i) Theorem~\ref{thm:preparations}(ii). (ii) With $\Pi$ the parity operator, $W_j(0)=\tr(\rho_j\Pi)/(\pi\h_j)$ and $\norm\Pi=1$, which gives the lower bound. Let $(e_n)$ be an eigenbasis of $\rho_j$. The isometry $e_n\mapsto h_{2n+1}$, with $h_{2n+1}$ the odd Hermite functions, is a strong limit of unitaries, and the resulting state has $\tr\rho\Pi=-1$. Lemma~\ref{lem:uniform} with $S=\{j\}$ gives these unitaries by finite sequences, with convergence in trace norm, so $W_j(0)\to-1/(\pi\h_j)$. When $W_j(0)<0$, a joint distribution would have the same characteristic function as $W_j$, hence the density $W_j$ almost everywhere. As $\rho_j$ is of trace class, $W_j$ is continuous: contradiction.
\end{proof}
The infimum is not attained in general. For an isolated quantum degree of freedom that starts in a thermal state, every finite sequence keeps full rank, and the even part has positive weight.

\begin{proof}[Proof of Corollary~\ref{cor:bell}]
(i) If the interaction acts on a classical degree of freedom, $i$ and $j$ are both in $\cC_0$ and Theorem~\ref{thm:preparations}(ii) gives them a joint distribution. If it acts only on quantum ones, use Theorem~\ref{thm:preparations}(iii). Then $\abs{\mathcal B}\le2$ (Clauser, Horne, Shimony and Holt~\cite{CHSH}).

(ii) The pair is described by a density operator (Theorem~\ref{thm:preparations}(i)), whence Tsirelson's bound~\cite{Cirelson}. The spectral computation that follows is essentially that of Kiukas and Werner~\cite[Section~IV.B]{KiukasWerner}. $A$ and $A'$ change parity and commute with the dilations $q\mapsto\lambda q$, $p\mapsto p/\lambda$, $\lambda>0$. Decompose $L^2(\R)=\int\C^2\dd s$ into even and odd parts and into the functions $\abs q^{-1/2+\ii s}$. There $A$ is $\sigma_x$ and $A'$ is off-diagonal with phase $\ii m(s)$,
\[
 m(s)=\frac1\pi\,\mathrm{p.v.}\!\int\frac{\ee^{w/2-\ii sw}}{\sinh w}\dd w=\frac1{\cosh\pi s}-\ii\tanh\pi s ,\qquad m(0)=1 .
\]
Near $s=0$, $A$ and $A'$ therefore almost anticommute, and the Bell operator of the fiber $(s,s')$ has an eigenvalue close to $2\sqrt2$. Its spectral subspace above $2\sqrt2-\varepsilon$ is infinite-dimensional. Let $(e_n)$ be an eigenbasis of the initial state of the pair and $(\psi_n)$ an orthonormal basis of this subspace. The isometry $e_n\mapsto\psi_n$ is a strong limit of unitaries, which finite sequences approach (Lemma~\ref{lem:uniform}, $S=\{i,j\}$). $\mathcal B$ passes to the limit since $A,\dots,B'$ are bounded.
\end{proof}
The correlations are prepared jointly; nothing is said about signals at a distance. If one of $i,j$ is classical and the other quantum, $\abs{\mathcal B}\le2$ as well, because given the classical values both signs of the classical one are fixed.

\begin{proof}[Proof of Corollary~\ref{cor:momentum}]
Here $\ell_1=(1,0)$ and $\ell_2=(-1,0)$. The distribution of $p_1+p_2$ is read at $k_1=k_2=(0,s)$, where $x=(-s,s)$. We claim that it is preserved for every preparation in $\cPt$ and every $t$ if and only if
\[
 \theta(u,(-s,s))=0\qquad\text{for all }u,s .
\]
The condition is sufficient by \eqref{eq:pointwise}. For the converse fix $x$: $\ee^{\ii t\theta(\cdot,x)}-1$ is the transform of a finite measure $m_x$. By \eqref{eq:pointwise} the interaction changes the characteristic function at $k$ by $\int\chi_\omega(k+w\ell)m_x(\dd w)$, which is zero here. Translating $\omega$ multiplies the integrand by $\ee^{\ii w\ell\cdot y}$ with $y$ free, so $\chi_\omega(k+w\ell)m_x(\dd w)=0$. Maps in $\SL(2,\R)$ make $\chi_\omega\neq0$ near any given point, hence $m_x=0$.

\emph{Classical.} The condition reads $s(F_1-F_2)=0$, that is $p_1\mapsto p_1+tF_1$ and $p_2\mapsto p_2-tF_1$. \emph{Quantum.} Let $\epsilon_j=\pm1$ be the signs before the reversals, $b=\frac12(\epsilon_2\h_2-\epsilon_1\h_1)$ and $\beta_1x_1+\beta_2x_2$ the term of $\theta$ that comes from constant forces. The condition reads $V(u+sb)-V(u-sb)+as=0$ with $a=\beta_2-\beta_1$. So $b=0$ and $a=0$, or $V$ is affine; the latter never happens for a regular interaction. \emph{Mixed.} The same with $b=\pm\frac12\h_j\neq0$ would make $V$ affine, which is excluded.
\end{proof}
\emph{Recoil.} For a quantum interaction, without any assumption of conservation and up to a constant force, $\theta$ depends on $x$ only through $\hx$. Once its constant forces are compensated by translations, the interaction thus preserves, on $\cPt$, the distribution of every $k\cdot X$ with $\sum\h_jk_j\wedge\ell_j=0$. If it involves $q_1-q_2$, both quantum, it preserves $p_1/\h_1+p_2/\h_2$, where each constant has its sign from before the reversals. Comparing two constants amounts to comparing two recoils. In the classical case the two forces are free.

\section{What changes when the setting changes}\label{app:complements}\label{sec:complements}
The four propositions of this appendix are not used in the proofs of the main results. They show what happens when the setting is modified: when conservation of the norm is replaced by another assumption, when forces are polynomial, when only one kick is used, and when interactions are noisy.

The first concerns \Norm, which is mathematical in form. For periodic interactions, and under a condition on the characteristic functions, it can be replaced by an assumption that is closer to experiment: two preparations that no measurement of a single combination distinguishes are still not distinguished after the interaction. In the second, $V$ is the usual potential, in units of energy; in Theorem~\ref{thm:classification} the function $V_r$ is that potential divided by $\h$.

\begin{proposition}[norm or common evolution]\label{prop:same}
Assume \Prob, \Local\ and \Mix, continuous mixtures of translations included. Let \Same\ be the property that two preparations with the same characteristic function have the same characteristic function after the interaction.
\begin{enumerate}
\item \Norm\ implies \Same\ on $\cPt$.
\item Let $\Phi_t$, $t\in\R$, be a group of transformations with the symmetries of \Int, periodic in the sense that $\Phi_t$ commutes with the translations $y$ such that $\ell\cdot y\in2\pi\Z$, with characteristic functions continuous in the phase, and with \Same. Suppose \Four: for every preparation and every $\zeta\in C_c^\infty(\R^{2N})$, $\zeta\chi_\omega$ is the Fourier transform of an integrable function. Then it satisfies \Norm.
\end{enumerate}
\end{proposition}
\begin{proposition}[polynomial forces]\label{prop:polynomial}
Assume \Prob, \Local, \Int, \Mix\ and \Norm. Consider one degree of freedom and interactions, not necessarily regular, that involve $q$ alone, with $\theta(u,x)$ a polynomial of degree $2$ or $3$ in $u$ whose coefficients are continuous in $x$. There is one $\h\ge0$, common to all of them, such that
\[
 \theta(u,x)=\frac{V(u+\frac12\h x)-V(u-\frac12\h x)}{\h}\quad(\h>0),\qquad \theta(u,x)=x\,V'(u)\quad(\h=0),
\]
with $V$ a polynomial of degree $3$ or $4$.
\end{proposition}
\begin{proposition}[a single kick]\label{prop:single}
Let $g\colon\R\to\R$ be continuous, and differentiable at its zeros. The function $x\mapsto J_0(Tg(x))$ is the characteristic function of a probability distribution for every $T>0$ if and only if $g(x)=c\sin(\mu x)/\mu$ with $\mu>0$, or $g(x)=cx$.
\end{proposition}
\begin{proposition}[noise]\label{prop:noise}
Let $0<m_0\le s^2$, $\varsigma>0$, $\gamma>0$, and let $\delta\colon\R\to\R$ be smooth, $2\pi$-periodic and not constant. Two classical degrees of freedom start from a round Gaussian of variance $s^2$. Set $Q=(q_1+q_2)/\sqrt2$. Besides the maps in \Local, let there be an interaction, with its conjugates, that makes independent jumps at rate $\gamma$: given the current values of $X_1,X_2$, draw independently $v\sim\mathcal N(Q,\varsigma^2)$ and $\eta\sim\mathcal N(0,m_0^2/\varsigma^2)$, and add $(\delta(v)+\eta)/\sqrt2$ to both $p_1$ and $p_2$. Then $\Delta q_j\,\Delta p_j\ge m_0$ after every finite sequence, although influence returns: $1\to2\to1$.
\end{proposition}
This classical model satisfies \Prob\ and \Mix. It has neither \Norm\ nor negative durations, so Theorem~\ref{thm:sd} fails when both are dropped. The overall widths keep a bound as well, $w_\alpha(q_j)\,w_\alpha(p_j)\ge2m_0\kappa_\alpha$, because the proof shows that every reachable preparation is also a quantum state with constant $2m_0$. A jump has no phase function; that influence returns means here that the law of the jump of each momentum depends on the position of the other degree of freedom.

We prove these propositions in turn.
\begin{proof}[Proof of Proposition~\ref{prop:same}]
(i) By the parallelogram identity, applied to equal mixtures, \Mix\ and \Norm\ give $\norm{\chi_{\Phi_t\omega}-\chi_{\Phi_t\omega'}}=\norm{\chi_\omega-\chi_{\omega'}}$ in $L^2$ for $\omega,\omega'\in\cPt$. If the right-hand side is zero, so is the left-hand side, and characteristic functions are continuous. (ii) Let $h_\omega(\phi,k)$ be the characteristic function after the interaction translated by the phase $\phi$, for a fixed duration $t$, and $h_{\omega,m}(k)$ its Fourier coefficients in $\phi$.

\emph{One harmonic at a time.} Let $\omega,\omega_0,k,m$ satisfy $\chi_{\omega_0}(k+m\ell)\neq0$, and let $\zeta\in C_c^\infty(\R^{2N})$ be carried near $\pm(k+m\ell)$, Hermitian, with $\zeta(k+m\ell)=1$. Then $\zeta$ and $\zeta\chi_\omega/\chi_{\omega_0}$ are the transforms of two real integrable functions $\rho_1,\rho_2$ (Wiener). $\rho_1*\omega$ and $\rho_2*\omega_0$ have the same characteristic function. Moving the negative parts to the other side, with equal masses, gives two random translations; by \Same\ the characteristic functions agree after the interaction. A translation by $y$ multiplies $h$ by $\ee^{\ii k\cdot y}$ and shifts $\phi$ by $\ell\cdot y$. The harmonic $m$ gives $h_{\omega,m}(k)\chi_{\omega_0}(k+m\ell)=h_{\omega_0,m}(k)\chi_\omega(k+m\ell)$, hence $h_{\omega,m}(k)=c_m(k)\chi_\omega(k+m\ell)$. By the symmetries in \Int, $c_m$ depends only on $x=k\wedge\ell$ when no $x_j$, $j\in S_r$, and no $k_i$, $i\notin S_r$, is zero. The other $k$ form a null set, stable under translation by $\ell$, which plays no role below.

\emph{Contraction.} Draw $\phi$ with a weight of mass $1$, a nonnegative trigonometric polynomial $f$ of degree $M$, $n$ times in succession. On $k+\Z\ell$ the result is $P(S)^n$, with $S$ the shift and $P(S)=\sum_m\hat f(-m)c_mS^m$. Each coefficient of $P^n$ has modulus at most $1$: if the initial preparation is translated by $y$, the result at $k$ is $\ee^{\ii k\cdot y}\sum_m[S^m]P^n\,\chi_\omega(k+m\ell)\ee^{\ii m\ell\cdot y}$, of modulus at most $1$, so $\abs{[S^m]P^n}\abs{\chi_\omega(k+m\ell)}\le1$; and a map in $\SL(2,\R)$ brings this point near $0$, where $\chi_\omega$ is close to $1$. By Parseval $\int\abs P^{2n}\le2nM+1$, so $\norm P_\infty\le1$. With Fej\'er weights, and a weak limit, the $c_m$ are the Fourier coefficients of a function $A_t(x,\cdot)$ with $\abs{A_t}\le1$. Let $\omega\in\cPt$. For almost every $k$, $(\chi_\omega(k+m\ell))_m\in\ell^2$, so the $h_{\omega,m}(k)$ are summable, and as $h$ is continuous in $\phi$ by assumption their sum is $h$ for every phase. On almost every progression $k+\Z\ell$ the interaction is thus the multiplier $A_t$, which contracts $\ell^2$. Integrate over a set of representatives of these progressions.

\emph{Conclusion.} So $\int\abs\chi^2$ does not increase during $t$. It does not increase during $-t$ either, applied to $\Phi_t\omega$, and $\Phi_{-t}\Phi_t\omega=\omega$. So it is preserved.
\end{proof}
\emph{Without \Same\ and \Norm\ the conclusion fails.} Consider one degree of freedom with a conserved hidden constant $\h\in\{\h_1,\h_2\}$, $0<\h_1<\h_2$, and mixtures of labeled quantum states with constant $\h$. On the branch $\h$ the interaction has the potential $V=\h^{-1}\cos q$, so $\theta_\h(u,x)=-\frac2\h\sin(\frac\h2x)\sin u$. \Prob, reversibility, mixtures and symmetries are kept. The two round Gaussian preparations of variance $s^2\ge\h_2/2$ with labels $\h_1$ and $\h_2$ have the same characteristic function, whose partial transform does not vanish, and $\ee^{\ii t\theta_{\h_1}}\neq\ee^{\ii t\theta_{\h_2}}$ for $t\neq0$: they separate. So \Same\ fails, and \Norm\ too, although \Four\ holds. (On each branch, a Gaussian times the characteristic function is the transform of a probability density, the Husimi function, and $\zeta$ divided by this Gaussian is still in $C_c^\infty$.)

\begin{proof}[Proof of Proposition~\ref{prop:polynomial}]
Write $\mu=\h/2$. Let $\mathcal A$ be the real space of the phase functions $\theta$ obtained by compositions. It is stable under $\theta(u+y,x)$ and $\theta(\lambda u,\lambda x)$, $\lambda\neq0$. \emph{Pure rule.} If $c(x)\in\mathcal A$ does not depend on $u$, $\ee^{\ii tc}$ is a characteristic function (as in Lemma~\ref{lem:constant}) of modulus $1$, so $c$ is linear. \emph{Leading coefficient.} With $\theta(u+u_*,x)$, a duration $\tau/u_*^d$ and $u_*\to\infty$, $\ee^{\ii\tau c_d(x)}\in\cW$, so $c_d$ is linear. \emph{Degree $1$.} $\theta=uc_1+c_0$ with $c_1=bx$, an allowed local map; so $c_0$ is linear.

\emph{Degree $2$.} Normalize $\theta=u^2x+uc_1+c_0$. Then $\theta(u+y,x)-\theta(u,x)=2yux+y^2x+yc_1(x)$, so $c_1$ is linear, and a translation absorbs it. For all $\lambda\neq0$, $c_0(\lambda x)=\lambda^3c_0(x)+d(\lambda)x$. Comparing $\lambda\lambda'$ and $\lambda'\lambda$ gives $d(\lambda)=D(\lambda-\lambda^3)$, whence $c_0=Cx^3+C'x$. The linear term is a constant force, removed by a translation.

\emph{$C\ge0$.} Let $G$ be Gaussian-smoothed and $\psi(u,x)=\int\chi_G(we_1,x)\ee^{-\ii wu}\dd w/2\pi$, where $w$ is the frequency of $q$ and $x$ that of $-p$; $\psi(0,0)>0$. Stretch $q$ by a factor $s$. The final characteristic function at $w=0$ is the limit as $\varepsilon\to0$ of its Gaussian averages in $w$, that is of the integral in $u$ cut off by $\ee^{-\varepsilon u^2}$. (For $\varepsilon>0$ the two are equal for almost every $x$ by Lemma~\ref{lem:phase}, hence for every $x$, since both are continuous in $x$.) After a duration $t>0$, $s$ times the characteristic function of $-p$ is, in this sense and for $x\neq0$,
\begin{multline*}
 \int\psi\bigl(\tfrac us,\tfrac xs\bigr)\ee^{\ii t(u^2x+Cx^3)}\dd u\\
 =\Bigl(\frac\pi{t\abs x}\Bigr)^{1/2}\ee^{\ii\frac\pi4\sgn x+\ii tCx^3}\,\frac1{2\pi}\int\chi_G\bigl(we_1,\tfrac xs\bigr)\ee^{-\ii w^2/(4s^2tx)}\dd w .
\end{multline*}
Since $\chi_G$ is bounded by a Gaussian in $w$, the expression is dominated by $C_0\abs x^{-1/2}$ and tends, as $s\to\infty$, to $\psi(0,0)(\pi/t\abs x)^{1/2}\ee^{\ii\frac\pi4\sgn x+\ii tCx^3}$, in the sense of distributions. The limit is thus the transform of a positive measure, of infinite mass. Let $C\neq0$; for $C=0$ there is nothing to prove. The density of this measure is the limit of the inverse transforms cut off at $\abs x\le R$, which converge uniformly on compact sets by integration by parts. It involves Airy functions:
\[
 \int_0^\infty r^{-1/2}\cos\bigl(zr+\tfrac{r^3}{12}\pm\tfrac\pi4\bigr)\dd r=2\pi^{3/2}\mathrm{Ai}(z)^2\ (+),\qquad 2\pi^{3/2}\mathrm{Ai}(z)\mathrm{Bi}(z)\ (-).
\]
(Rotate the contour, $r=\ee^{\ii\pi/6}\varrho$, so that all differentiations are allowed. Integrating the derivative of $r^{1/2}\ee^{\ii(zr+r^3/12\pm\pi/4)}$ gives $f'''-4zf'-2f=0$, the equation of products of Airy functions; the values of $f,f',f''$ at $0$ are Gamma integrals.) With $\varsigma=(12t\abs C)^{1/3}$, the density at $y$ is, up to a positive factor,
\[
 \mathrm{Ai}(-y/\varsigma)^2\ \text{ if }C>0,\qquad \mathrm{Ai}(y/\varsigma)\mathrm{Bi}(y/\varsigma)\ \text{ if }C<0 .
\]
Between the first zeros of $\mathrm{Ai}$, about $-2.338$, and of $\mathrm{Bi}$, about $-1.174$, the product is negative, which excludes $C<0$. So $C=\mu^2/3$.

\emph{One constant.} The difference of two such $\theta$ is a multiple of $x^3$ plus a linear term, and the pure rule applies.

\emph{Degree $3$.} If the only interactions have degree $3$, their finite differences in $u$ have degree $2$ and define $\mu$. Let $cx$ be the leading coefficient, $\theta^0=c(u^3x+\mu^2ux^3)$ and $\theta-\theta^0=u^2A+uB+D$. Since $\theta^0(\lambda u,\lambda x)=\lambda^4\theta^0$, the function $(\theta-\theta^0)(u,x)-\lambda^{-4}(\theta-\theta^0)(\lambda u,\lambda x)\in\mathcal A$ has degree at most $2$, hence the form $a_\lambda(u^2x+\mu^2x^3/3)+b_\lambda ux+e_\lambda x$. With $\lambda=-1$ and oddness, $A=\alpha x$ and $D=\alpha\mu^2x^3/3+ex$. General $\lambda$ gives $B(\lambda x)=\lambda^3B(x)$ plus a multiple of $x$, so $B=\beta x+\beta'x^3$. A finite difference of $\theta$ in $u$ contains an extra $\beta'yx^3$, so $\beta'=0$.
\end{proof}
In higher degree the argument leaves a term $Cx^{d+1}$ free, for even $d\ge4$. If the degree of freedom also has a regular interaction, Theorem~\ref{thm:evolutions} decides between the two laws and fixes the constant.

\begin{proof}[Proof of Proposition~\ref{prop:single}]
Write $s_\mu(x)=\sin(\mu x)/\mu$ and $s_0(x)=x$.

\emph{Sufficiency.} $J_0(Tcx)$ is the transform of an arcsine distribution, or of a point mass if $c=0$, and
\[
 J_0\bigl(\tfrac{Tc}\mu\sin\mu x\bigr)=\sum_mJ_m\bigl(\tfrac{Tc}{2\mu}\bigr)^2\ee^{2\ii\mu mx}.
\]

\emph{Necessity.} Let $P_T$ be the distribution and $\varphi_T=J_0(Tg)$. It is real, so $P_T$ is symmetric; $\varphi_T(0)=1$ for all $T$ gives $g(0)=0$; $\abs g$ is even. Let $c=g'(0)$.

\emph{(a) Growth.} From $1-\varphi_T(x)=2\int\sin^2(xp/2)\dd P_T$ and Minkowski's inequality, $\sqrt{1-\varphi_T}$ is subadditive; $T\to0$ gives $\abs{g(x+y)}\le\abs{g(x)}+\abs{g(y)}$. So $\abs{g(x)}\le n\abs{g(x/n)}\to\abs c\abs x$. If $c=0$, $g=0$. Otherwise change $T$ and the sign so that $c=1$.

\emph{(b) Small $T$.} $1-\varphi_T(x)\sim T^2x^2/4$ at $0$, so $\int p^2\dd P_T=T^2/2$ and $m_T=(4/T^2)p^2P_T$ has mass $2$. A vague limit $m$ of $m_T$ gives
\[
 \psi(x):=g(x)^2=\int\frac{1-\cos wx}{w^2}\,m(\dd w),\qquad m(\R)=2,
\]
the mass because $\psi(x)\sim x^2$; at $w=0$ the integrand is read as $x^2/2$. So $\psi\in C^2$, $\psi''=\int\cos(wx)\dd m$, $\psi'=\int\sin(wx)/w\,\dd m$, and Cauchy--Schwarz applied to $\sin wx=2\sin\frac{wx}2\cos\frac{wx}2$ gives $\psi'^2\le\psi(\psi''+2)$. Where $g>0$, $g$ is $C^2$ and
\begin{equation}\label{eq:small}
 -gg''\le1-g'^2 .
\end{equation}
If $m=2\delta_0$, then $g^2=x^2$ and $g=x$. Otherwise let $v$ satisfy $m(0<\abs w\le v)>0$. For $0<x<2\pi/v$, $\psi''(x)<2$, so $g'^2=\psi'^2/4\psi\le(\psi''+2)/4<1$, and $\abs{g(jx)}<j\abs{g(x)}$ for $j\ge2$, because $\abs{\sin j\vartheta}<j\abs{\sin\vartheta}$ when $\sin\vartheta\neq0$. Let $0<\delta\le2\pi/v$ with $g>0$ and $g'>0$ on $(0,\delta)$; there is such a $\delta$ because $g'=\psi'/2g\to1$ at $0^+$, as $\psi''(0)=2$.

\emph{(c) Large $T$.} \emph{If $x_*\in(0,\delta)$ and $g''(x_*)<0$, then at $x_*$}
\begin{equation}\label{eq:large}
 g\abs{g''}\ge1-g'^2 .
\end{equation}
Let $G=g(x_*)$, $\kappa=g'(x_*)\in(0,1)$, $H=-g''(x_*)>0$ and $M=2G-\abs{g(2x_*)}>0$. By (a), $jG-\abs{g(jx_*)}\ge M$ for all $j\ge2$. Let $a$ be an even triangle function of small support, $a(0)>0$, $\hat a\ge0$. For $R>0$ and $j\ge0$ put
\[
 A_j(R)=\int_0^\infty\frac TR\ee^{-T/R}\int a(h)J_0\bigl(Tg(jx_*+h)\bigr)\ee^{-\ii T(jG+\kappa h)}\dd h\dd T .
\]
The integral in $h$ is $\int\ee^{\ii j(px_*-TG)}\hat a(p-T\kappa)\dd P_T(p)$, so the $A_j(R)$ are the Fourier coefficients of a positive measure on the circle. With $J_0(v)=\frac1{2\pi}\int_{-\pi}^\pi\ee^{\ii v\cos\vartheta}\dd\vartheta$ the integral in $T$ gives
\[
 A_j(R)=\frac R{2\pi}\int a(h)\int_{-\pi}^\pi\bigl(1+\ii R[jG+\kappa h-g(jx_*+h)\cos\vartheta]\bigr)^{-2}\dd\vartheta\dd h .
\]
\emph{$j\ge2$.} $\abs g$ is $1$-Lipschitz, so the bracket is at least $M/2$ for small support, and $A_j(R)=O(1/R)$. \emph{$j=1$.} The bracket is $\frac12(Hh^2+G\vartheta^2)+o(h^2+\vartheta^2)$ and at least $c_0(h^2+\vartheta^2)$ on the domain. Rescaling $h$ and $\vartheta$ by $\sqrt R$, the integrand is dominated by an integrable function, and $A_1(R)\to(a(0)/\sqrt{GH})\int_0^\infty(1+\ii s)^{-2}\dd s=-\ii a(0)/\sqrt{GH}$. \emph{$j=0$.} For $\re z>0$ and $b$ real, $\int_0^\infty T\ee^{-zT}J_0(bT)\dd T=z(z+\ii b)^{-3/2}(z-\ii b)^{-3/2}$. With $y=Rh$ and $b_R=Rg(y/R)\to y$,
\[
 A_0(R)=\int a(y/R)(1+\ii\kappa y)(1+\ii\kappa y+\ii b_R)^{-3/2}(1+\ii\kappa y-\ii b_R)^{-3/2}\dd y .
\]
Since $\abs{g(h)/h}>\kappa+\epsilon$ on a small support, the integrand is dominated by $C/(1+y^2)$. Up to the factor $a(0)$, the limit has the primitive $y(1+2\ii\kappa y+(1-\kappa^2)y^2)^{-1/2}$, so $A_0(R)\to2a(0)/\sqrt{1-\kappa^2}$. A weak limit of these positive measures has only the coefficients $A_0,A_{\pm1}$, so $2\abs{A_1}\le A_0$, which is \eqref{eq:large}.

\emph{(d) Conclusion.} $g'\to1$ at $0^+$ and $g'<1$ on $(0,\delta)$, so $g''<0$ on some open interval $I\subset(0,\delta)$. There \eqref{eq:small} and \eqref{eq:large} give equality in Cauchy--Schwarz: for each $x\in I$ there is $\lambda(x)$ with $\sin(wx/2)/w=\lambda(x)\cos(wx/2)$ for $m$-almost every $w$, read as $x/2$ at $w=0$. For $x$ in a countable dense subset of $I$ and $w,w'$ in a set of full measure, $w^{-1}\sin\frac{wx}2\cos\frac{w'x}2=w'^{-1}\sin\frac{w'x}2\cos\frac{wx}2$, hence for all real $x$ by analyticity. The term in $x^3$ gives $w^2=w'^2$. So $m$ is carried by $\{\pm2\mu\}$ with $\mu>0$ and mass $2$: $g^2=s_\mu^2$ everywhere. At a zero $x_0$ of $s_\mu$, $\abs{g(x)}\sim\abs{x-x_0}$ and $g$ is differentiable, so it changes sign there, as $s_\mu$ does. As $g'(0)=1$, $g=s_\mu$.
\end{proof}
Geometrically, $\abs{g(x-y)}$ is the distance between two points of a helix in Hilbert space (Schoenberg~\cite[Theorems~1 and~2]{Schoenberg}). Small and large $T$ together force the chord and the tangents at its ends to be coplanar; the helix is then a line or a circle.

\begin{proof}[Proof of Proposition~\ref{prop:noise}]
Set $P=(p_1+p_2)/\sqrt2$. The pair $(Q,P)$ and the difference mode are two planes obtained by an orthogonal symplectic change of basis, used only for the computation. A jump is $P\mapsto P+\delta(v)+\eta$, and the difference mode is fixed. Consider quantum mechanics with constant $2m_0$, in the representation of $\hat Q$, and set $c=(u+u')/2$, $y=u-u'$. Let $K_v(u)=f(u-v)^{1/2}\ee^{\ii\delta(v)u/2m_0}$ with $f$ the density of $\mathcal N(0,\varsigma^2)$, so $\int\abs{K_v}^2\dd v=1$. The map $\rho(u,u')\mapsto\rho(u,u')\int K_v(u)\overline{K_v(u')}\dd v$, identity on the other mode, is completely positive and trace preserving. Since $(u-v)^2+(u'-v)^2=2(c-v)^2+y^2/2$, the factor is
\[
 M(c,y)=\ee^{-y^2/8\varsigma^2}\int f(c-v)\ee^{\ii\delta(v)y/2m_0}\dd v .
\]
In the Wigner representation, multiplying by $M$ adds to $P$, for fixed $Q=c$, a random number with characteristic function
\[
 \tau\mapsto M(c,2m_0\tau)=\ee^{-\tau^2m_0^2/2\varsigma^2}\,\mathbb E[\ee^{\ii\tau\delta(v)}],\qquad v\sim\mathcal N(c,\varsigma^2),
\]
which is the classical jump. The two evolutions of the characteristic function coincide, Poisson jumps included; the maps in \Local\ are common; the initial preparation is also a quantum state since $m_0\le s^2$. Every reachable preparation is thus a density operator with constant $2m_0$, and Robertson's inequality applies to each degree of freedom. \emph{Return.} The mean force $\mathbb E[\delta(v)]$ is not constant in $Q$, since Gaussian averaging keeps a nonzero harmonic. \emph{Norm.} $\abs{M(c,y)}<1$ for $y\neq0$. The interaction of duration $t>0$ multiplies $\rho(u,u')$ by $\ee^{\gamma t(M-1)}$, of modulus less than $1$ for $y\neq0$, so $\int\abs\chi^2$ strictly decreases.
\end{proof}

\section{Fields}\label{app:fields}
This appendix proves the results of Section~\ref{sec:fields}. The law and the bounds follow from Theorems~\ref{thm:profiles} to \ref{thm:sd}: a finite part of a field is a system of $N$ degrees of freedom with quadratic couplings, and these statements concern finitely many test functions at a time. For the states and the evolutions of the whole field, and for the vacuum, we add known results on representations, cited where they are used. Below, $E$ denotes a finite-dimensional subspace of $\cV$ on which $\sigma$ is non-degenerate; every finite subset of $\cV$ is contained in one, and two of them are contained in a third.

\emph{Example.} For a free field, take smooth test functions of compact support in spacetime, modulo those on which the field vanishes, and $\sigma(f,h)=\int f\,Gh$ with $G$ the retarded minus the advanced propagator. For light, take conserved sources, modulo those whose field vanishes up to a gauge.

\begin{lemma}\label{lem:transvections}
The sequences of quadratic evolutions $\tau_{f,s}$, $f\in E$, form $\Sp(E)$, acting as the identity on the orthogonal of $E$; values of $s$ of one sign suffice. Hence $b(\alpha)$ and $b^{\sd}$ do not depend on the pair.
\end{lemma}
\begin{proof}
$\Sp(E)$ is generated by its transvections. If $\sigma(f,h)=1$, $\tau_{f,1}\tau_{h,1}$ has determinant $1$ and trace $1$ in the plane of $f,h$, so its sixth power is the identity, and $\tau_{f,1}^{-1}$ is a product of quadratic evolutions with $s>0$. The same holds for the other sign. Two pairs lie in one $E$, and $\Sp(E)$ is transitive on pairs.
\end{proof}

\begin{lemma}[reduction]\label{lem:reduction}
Let $f_0\in E$, $\dim E=2N$, and take a symplectic basis whose first vector is $f_0$, so that $E\cong\R^{2N}$ and $\sigma$ becomes $\sum_jk_j\wedge L_j$. The preparations in $\cP$, read on $E$, that is, observed through the $\phi(f)$, $f\in E$, alone, with the sources and quadratic evolutions of $E$, the interaction and its conjugates under $\Sp(E)$, satisfy \Prob, \Local, \Int, \Mix\ and \Norm. The interaction involves only the first degree of freedom. Its conjugate under $R\in\Sp(E)$ involves $\phi(L)$, $L=Rf_0$, an arbitrary nonzero vector. Its phase function is $\theta(u,x)$ with $x=\sigma(h,f_0)$, that of the conjugate is the same function with $x=\sigma(h,L)$, and $\theta$ does not depend on $E$.
\end{lemma}
\begin{proof}
The set of preparations is still $\cP$. Only what is observed and the operations are restricted to $E$, and two preparations that agree on $E$ are not identified. Translations are the sources of $E$, and $\SL(2,\R)^N\subset\Sp(E)$, whose members are all available (Lemma~\ref{lem:transvections}). An interaction conjugated by an allowed operation is an interaction with the same properties. Lemma~\ref{lem:phase} gives $\theta(u,x_1)$ with $x_1=\sigma(h,f_0)$; conjugate. For the last claim compare $E\subset E'$. Let $\omega$ be smoothed by Gaussian sources of $E'$; its characteristic function is square-integrable on $E'$ and on $E$. Formula~\eqref{eq:pointwise} on $E'$, read at $h\in E$, says that $\Phi_t$ acts there through the measures $M_{t,x}$ of $\theta_{E'}$; on $E$, through those of $\theta_E$. These preparations, their translates and their images under $\Sp(E)$ span a dense subspace of $L^2(E)$ (Lemma~\ref{lem:phase}). So $\ee^{\ii t\theta_E}=\ee^{\ii t\theta_{E'}}$ almost everywhere for each rational $t$, hence $\theta_E-\theta_{E'}\in2\pi n\Z$ for all $n\ge1$, and $\theta_E=\theta_{E'}$ almost everywhere, then everywhere by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
(i) Apply Lemma~\ref{lem:reduction} and Theorem~\ref{thm:classification} on $E$. The first degree of freedom is acted on. If it is quantum, $\that(\xi,x)=z(\xi)\sin(\xi\h x/2)$ for almost every $\xi\neq0$, with one $\h>0$, read on $\theta$ and thus independent of $E$; otherwise $\theta(u,x)=-xF(u)$ and $\h=0$. The conjugate that involves $L$ has phase function $\theta(u,\sigma(h,L))$, that of $V(\phi(L))$ for the commutator $\ii\h\sigma$. For two interactions with test functions $f_0,f_1$, take $E$ containing both: some of their conjugates involve the same degree of freedom, hence have the same kind and the same constant. If $\h>0$, every preparation is on $E$ the characteristic function of a density operator (Corollary~\ref{cor:fieldstates}, whose proof uses only $\theta$), hence square-integrable.

(ii) Let $f_0\in E$ with $\dim E\ge4$, $(f,h)$ its first plane and $f_2$ a vector of the second. A conjugate of the interaction involves $\phi(f+f_2)$ and has phase function $\theta(u,x_1+x_2)$: it involves and acts on the first two degrees of freedom, so influence returns. If $\h>0$, Theorem~\ref{thm:preparations}(i) applies to every preparation in $\cP$, whatever modes a sequence uses, so $b(\alpha)\ge\kappa_\alpha\h$; by Theorem~\ref{thm:criterion}(i) finite sequences in $E$ approach this value. If $\h=0$, use Theorem~\ref{thm:criterion}(ii). The two paragraphs on further operations and arbitrary initial preparations, before Section~\ref{app:sd}, allow quadratic evolutions and any initial preparation: draw at random sources of $E$ only and read everything on $E$. The pair is arbitrary by Lemma~\ref{lem:transvections}.

(iii) Use Theorem~\ref{thm:sd}(i) and (ii) in the same way, on the $E$ of the statement for the value $\h/2$; if an interaction, for some duration, keeps the second moments on $E$ finite for every preparation for which they are finite, a conjugate under $\Sp(E)$ does so for the same duration.
\end{proof}
If $\dim\cV=2$, (i) remains true but the bound is no criterion: a single classical mode with a square-integrable initial preparation keeps a positive bound (Theorem~\ref{thm:criterion}(iii)).

\begin{proof}[Proof of Theorem~\ref{thm:particle}]
For $R$ symplectic, $R\tau_{f,s}R^{-1}=\tau_{Rf,s}$. The quadratic evolutions of $\cV_{\mathrm m}$ and of $\cV_{\mathrm f}$ map $f_{\mathrm m}+f_{\mathrm f}$ to any $h_{\mathrm m}+h_{\mathrm f}$ with both components nonzero, by transitivity on nonzero vectors. Aiming at $(s/s_0)^{1/2}(h_{\mathrm m}+h_{\mathrm f})$ gives $\tau_{h_{\mathrm m}+h_{\mathrm f},s}$ for $s$ of the sign of $s_0$, then for the other sign by Lemma~\ref{lem:transvections}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fieldstates}]
Let $\h>0$. On each $E\ni f_0$ some conjugate involves and acts on all degrees of freedom, which thus form one quantum component. By Theorem~\ref{thm:preparations}(i), $\chi_\omega$ is the characteristic function of a density operator. For a finite sum $A=\sum c_iD(f_i)$ the $f_i$ lie in one $E$, so $\omega(A^*A)\ge0$. The form extends to the Weyl algebra (Slawny~\cite{Slawny}), and $s\mapsto\chi_\omega(sf)$ is continuous, so the GNS representation is regular. If $\h=0$, apply Theorem~\ref{thm:preparations}(ii) on each $E$; these distributions are consistent (Kolmogorov).
\end{proof}
When $\dim\cV\ge4$ the bound determines the constant in the commutation relations, but it selects no state, and in particular no vacuum.

\begin{proof}[Proof of Proposition~\ref{prop:fieldevolutions}]
On a separable space this is due to Jordan, Pinsky and Sudarshan~\cite[Section~III]{JordanPinskySudarshan}; we give a short proof. $T_t$ extends to a positive linear bijection of the trace-class operators that preserves the trace: set $T_t(A)=(\tr A)\,T_t(A/\tr A)$ for $A\ge0$, $A\neq0$, and extend by linearity. If $A=A_+-A_-$ is self-adjoint, $\norm{T_tA}_1\le\tr A_++\tr A_-=\norm A_1$, and the same holds for $T_{-t}$, so $T_t$ preserves the trace norm of self-adjoint operators. It maps pure states to pure states, since these are the extreme points. For two of them, $\norm{P-P'}_1=2(1-\tr PP')^{1/2}$, so transition probabilities are preserved, and Wigner's theorem applies (see~\cite{BargmannWigner}). $T_t=T_{t/2}^2$ excludes the antiunitary case. Finally $t\mapsto\tr(P'\,T_tP)$ is continuous by assumption, and the theorems of Bargmann~\cite{BargmannRay} and Stone~\cite{Stone} conclude.
\end{proof}
Irreducibility matters when density operators are replaced by the normal states of $\pi(\mathfrak W)''$. Suppose that $\pi$ carries a classical label $y\in\R$, so that this algebra is $L^\infty(\R)\otimes B(\mathcal H_0)$. Let $\mathcal J$ transpose $A(y)$ for $y<0$ only and let $\beta_t$ translate $y$. Then $\mathcal J\beta_t\mathcal J$ is a continuous group that respects mixtures, and it transposes where $y$ and $y+t$ have opposite signs.

\paragraph{What escapes Theorem~\ref{thm:particle}.}
(i) \emph{One-way influence}: the field acts on the charge and receives nothing; quantum charge, classical field. (ii) \emph{Quadratic evolutions alone}: they act in the same way for all constants. (iii) \emph{Noise}, as in the hybrid models of~\cite{DiosiHybrid,OppenheimEtAl}. Take a charge with constant $\h$, a classical field, and the noisy mixed evolution
\[
 \chi(h)\mapsto\chi(\tau_{f,s}h)\,\ee^{-N(h)/2},\qquad N(h)=\abs s\Bigl(\mu\,\sigma(h,f)^2+\tfrac{\h^2}{4\mu}\sigma_{\mathrm m}(h,f)^2\Bigr),
\]
with $\sigma_{\mathrm m}$ the part of $\sigma$ that concerns the charge and $\mu>0$ a constant that fixes the units. This model is consistent. Its states are the characteristic functions $\chi$, equal to $1$ at $0$ and continuous on finite-dimensional subspaces as everywhere in this article, for which the matrices $\chi(f_b-f_a)\,\ee^{\ii\h\sigma_{\mathrm m}(f_a,f_b)/2}$ are positive. The difference
\[
 \Delta(h,h')=\tfrac\h2\bigl[\sigma_{\mathrm m}(h,h')-\sigma_{\mathrm m}(\tau_{f,s}h,\tau_{f,s}h')\bigr]
\]
equals, up to sign, $\frac\h2s\,(\sigma(h,f)\sigma_{\mathrm m}(h',f)-\sigma(h',f)\sigma_{\mathrm m}(h,f))$. The form $N+\ii\Delta$ is nonnegative: in the variables $\mu^{1/2}\sigma(\cdot,f)$ and $\frac\h2\mu^{-1/2}\sigma_{\mathrm m}(\cdot,f)$ it is $\abs s$ times a matrix with eigenvalues $0$ and $2$. So the matrices $\ee^{-N(f_b-f_a)/2\pm\ii\Delta(f_a,f_b)}$ are positive, and so is the entrywise product (Schur). The charge keeps its bound and the field stays classical. Theorem~\ref{thm:particle} excludes a noiseless mixture, not every mixture.

\paragraph{The vacuum.}
Consider a free quantum field, $\h>0$, in Minkowski spacetime in its vacuum, where its mean is zero, and a bounded region $O$ whose causal complement contains an open set. No pair of test functions supported in $O$ with $\sigma(f,h)\neq0$ is at the minimum: $\Delta\phi(f)\,\Delta\phi(h)>\frac\h2\abs{\sigma(f,h)}$. For a linear scalar field this follows from the fact, proved by Ruep~\cite[Lemmas~10 and~15]{Ruep}, that the restriction of the vacuum to such a pair is a mixed state. In general, suppose equality, and let $\Omega$ be the vacuum vector. Then $(\phi(f)+\ii c\,\phi(h))\Omega=0$ for some real $c\neq0$. Every bounded operator $A$ localized in the causal complement of $O$ commutes with the unitary operators $\ee^{\ii s\phi(f)}$ and $\ee^{\ii s\phi(h)}$, hence preserves the domains of the two fields and commutes with them. So $(\phi(f)+\ii c\,\phi(h))A\Omega=0$ too, and $\langle(\phi(f)-\ii c\,\phi(h))\Omega,A\Omega\rangle=0$. The vectors $A\Omega$ are dense (Reeh and Schlieder~\cite{ReehSchlieder}), so $(\phi(f)-\ii c\,\phi(h))\Omega=0$, hence $\phi(f)\Omega=\phi(h)\Omega=0$. This contradicts $\sigma(f,h)\neq0$. This is one reason not to assume that the initial preparation is at the minimum.

\clearpage
\section{Terms and notation}\label{app:index}
Each entry gives the page of the definition.

\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{7.7cm}r@{}}
\toprule
\multicolumn{3}{@{}l}{\textbf{Terms}}\\
acts on $j$ & changes $X_j$ by more than a constant force & \pageref{ix:acts}\\
classical, quantum & the two kinds of degree of freedom; $\cQ$ is the set of quantum ones & \pageref{ix:quantum}\\
degree of freedom & a position--momentum pair $X_j=(q_j,p_j)$ & \pageref{ix:dof}\\
directed cycle & a sequence of influences $j\to\dots\to j$ & \pageref{ix:cycle}\\
Gaussian-smoothed & after a random Gaussian translation & \pageref{ix:smooth}\\
influence, $i\to j$ & some interaction involves $i$ and acts on $j$ & \pageref{ix:infl}\\
interaction & a reversible group $\Phi_{r,t}$ that depends on one linear combination $Q_r$ & \pageref{ix:int}\\
involves $j$ & $X_j$ appears in $Q_r$ & \pageref{ix:involves}\\
linear source & translation of a field & \pageref{ix:linear}\\
operations & the maps in \Local\ and the interactions & \pageref{ix:ops}\\
overall width & infimum of the lengths of intervals with probability above $\alpha$ & \pageref{ix:width1}, \pageref{ix:width}\\
preparation & the distributions of all $k\cdot X$, one at a time & \pageref{ix:prep}\\
profile & strength of a kick by a plane wave, as a function of $x$ & \pageref{ix:profile}\\
quadratic evolution & linear map generated by $\frac12\phi(f)^2$ & \pageref{ix:quad}\\
quantum component & quantum degrees of freedom linked by interactions & \pageref{ix:comp}\\
regular & built from plane waves of finite total strength & \pageref{def:regular}\\
return of influence & a directed cycle through $j$ & \pageref{ix:return}\\
sinusoidal kick & the limit operation \eqref{eq:kick} & \pageref{ix:kick}\\
singular preparation & one with $\int\abs{\chi_\omega}^2=\infty$ & \pageref{ix:singular}\\
uncertainty bound & $b_j(\alpha)>0$ over all sequences of operations & \pageref{ix:b1}, \pageref{ix:b}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Assumptions}}\\
\Prob, \Local, \Int & genuine probabilities; local maps; form of interactions & \pageref{ix:prob}, \pageref{ix:local}, \pageref{ix:int}\\
\Mix, \Norm, \Reg & mixtures; conserved $L^2$ norm; regularity & \pageref{ix:mix}, \pageref{ix:norm}, \pageref{def:regular}\\
\Mom & finite second moments stay finite & \pageref{ix:mom}\\
\Field & linear sources and quadratic evolutions of a field & \pageref{ix:field}\\
\Same, \Four & alternatives to \Norm\ in Appendix~\ref{app:complements} & \pageref{prop:same}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Notation}}\\
$\chi_\omega(k)$ & characteristic function of the preparation $\omega$ & \pageref{ix:chi}\\
$k\wedge L$ & $ad-bc$ for $k=(a,b)$, $L=(c,d)$ & \pageref{ix:wedge}\\
$\cP$, $\cPt$ & all preparations; those with $\int\abs{\chi_\omega}^2<\infty$ & \pageref{ix:P}, \pageref{ix:P2}\\
$Q_r,\ \ell_{rj},\ S_r$ & combination, coefficients, and degrees of freedom of $r$ & \pageref{ix:int}\\
$\theta_r(u,x)$ & phase function; $u$ stands for $Q_r$, $x_j=k_j\wedge\ell_{rj}$ & \pageref{ix:theta}\\
$\cG_r$ & space of the profiles of $r$ & \pageref{ix:G}\\
$K$, $\cC_K$ & quantum component; classical degrees of freedom that drive it & \pageref{thm:preparations}\\
$\cC_0$ & classical degrees of freedom acted on, or that influence one that is & \pageref{thm:preparations}\\
$V_r$, $F_{rj}$ & potential, in units of frequency; force & \pageref{eq:quantum}, \pageref{eq:classical}\\
$\h_j$ & constant of the quantum degree of freedom $j$ & \pageref{thm:classification}\\
$w_\alpha$, $b_j(\alpha)$, $b_j^{\sd}$ & width; infimum of the product of widths; same with $\Delta q_j\,\Delta p_j$ & \pageref{ix:width1}, \pageref{ix:width}, \pageref{ix:b}, \pageref{ix:bsd}\\
$\kappa_\alpha$ & $b_j(\alpha)/\h_j$ in the quantum case, with a return & \pageref{eq:kappa}\\
$\cW$ & strong limits of finite sequences of operations & \pageref{ix:W}\\
$\cV,\ \sigma,\ \phi(f)$ & test functions, their alternating form, smeared field & \pageref{ix:V}\\
\bottomrule
\end{tabular}
\end{center}

\section*{Use of AI tools}
The results, the proofs and the text were produced with an AI system (Claude Opus~5.6, Anthropic) under the direction and responsibility of the author. A second AI system (ChatGPT, OpenAI) was used to check proofs, and proposed several of the statements and arguments. No part of the article has been formalized in a proof assistant. The article has not been reviewed by a human specialist.

\end{document}